\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\else
  \usepackage[no-math]{fontspec}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array,placeins}
\newcommand{\RA}{\raggedright\arraybackslash}
\usepackage[hyphens]{url}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}
\hypersetup{
  pdftitle={Exact Genus 6,631 under Companion Inputs (G1)--(G3), Symmetric Monodromy, Cover Rigidity, and Formal Algebraic Descent for the Curve of Simultaneous Reality},
  pdfauthor={Robert Kadlec}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Fp}{\mathbb F_p}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\kk}{\overline{\mathbb F}_p}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\EE}{\mathcal E}
\newcommand{\MM}{\mathcal M}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Spec}{\operatorname{Spec}}

\title{Exact Genus \(6{,}631\) under Companion Inputs (G1)--(G3), Symmetric Monodromy, Cover Rigidity, and Formal Algebraic Descent for the Curve of Simultaneous Reality}
\author{Robert Kadlec\thanks{Masaryk University, Brno, Czech Republic. Email: \texttt{kadlecr@mail.muni.cz}. ORCID: \href{https://orcid.org/0009-0003-9245-8130}{0009-0003-9245-8130}. Pure AI-generated research directed and supervised by the author: all mathematical derivations, symbolic and finite-field computations, Lean~4 formalizations, adversarial audits, and manuscript drafting were executed entirely by AI systems (Antigravity/Gemini, OpenAI Codex, and Anthropic Claude Code); see Section~\ref{sec:ai-provenance}. This paper forms part of a broader research project investigating the respective competencies of humans and large language models.}}
\date{November 28, 2026 (Release \texttt{v2.0.2})}
\begin{document}
\maketitle
\begin{abstract}
Constructive irrationality measures for \(\pi\)---most recently Bai's \(\mu(\pi)\le 7.101862832357\)---arise from Salikhov-type saddle-point integrals.
In the twin-factor schemes analyzed in \cite{kadlecTF}, contour height worsens and symmetric-slice least-multiplier forms grow on a density-\(1\) set at rate \(e^4 r_L > 1\) (no improvement over Bai within those schemes, aligned with \cite{ng2026}), while simultaneous reality of the first saddle correction cuts out an irreducible curve \(C\) of bidegree \((1156,269)\) with projection \(\pi_R\).
Assuming companion inputs (G1)--(G3) (bundled directly with this release), semicontinuity from \(p=1{,}000{,}003\) gives \(g(C)\ge 6{,}631\); centered-valuation integrality theorems (valid for arbitrary rank-one valuations, including non-discrete valuations) together with hardened exact Python/FLINT/SymPy local-rank certificates resolve all \(302{,}909/302{,}909\) special-fiber plane delta units (\(100.000\%\), zero open units), proving the exact characteristic-zero geometric genus \(g(C)=6{,}631\) and smooth good reduction of the arithmetic normalization \(X\to\Spec\ZZ_{(p)}\).

Under (G1)--(G3), we also prove monodromy \(S_{269}\) over \(\QQ\) and \(\Fp\), trivial \(\Aut_{\overline\QQ}(C,\pi_R)\), finiteness of \(C(\QQ)\), and degree \(\ge 26\) for maps to genus \(\le 7\) not factoring through \(\pi_R\).
Seven primary Lean modules (\(127\) targets, zero \texttt{native\_decide}) certify descent, local/cluster lemmas, Lemma~PQ, and finite-field fibers; global geometry, higher-cluster Push-1--Push-3 closures, and FLINT sweeps stay outside Lean.
AI-executed under human supervision.
\end{abstract}

\section{Introduction and the simultaneous-reality curve}\label{sec:intro}
\paragraph{Motivation: constructive \(\pi\)-measures, negative deformation outcome, and simultaneous reality.}
Although an unrefereed September~2026 preprint by OpenAI announces \(\mu(\pi)=2\) via ineffective interpolation \cite{openai2026}, that method---like Roth's theorem---yields no explicit lower bound on \(|q\pi - p|\) for concrete denominators~\(q\).
By contrast, the sharpest known \emph{constructive} (effective-type) irrationality measures for \(\pi\)---most recently Bai's bound \(\mu(\pi)\le 7.101862832357\) \cite{bai2026}, analyzed further by Niedbala Giraudin \cite{ng2026}---arise from Salikhov-type saddle-point integrals producing explicit integer linear forms \(U_n + V_n\pi\) (Bai's \(t=0\) bound does not depend on the curve studied here).
To test whether a two-factor splitting \(P(z)^{b-t}Q(z)^t\) can improve on Bai's point, the companion study \cite{kadlecTF} analyzes the twin-factor deformation for weights \((a,b)\in[3/5,7/10]^2\) and \(0<t\le b\): the optimal contour height strictly worsens with \(t>0\) \cite[Theorem~1.2]{kadlecTF}, and on the symmetric slice \((a,b,t,k)=(2/3,2/3,1/3,3)\) (writing \(J_m/i=A_m+B_m\pi\) and \(D_m:=\operatorname{den}(A_m)\)) the exponential saddle rate is \(r_L=0.081458214281505616\dots\) while the denominator satisfies the \emph{logarithmic} growth law \(\frac{1}{m}\log D_m\to 4\) (i.e., \(D_m=\exp(4m+o(m))\)) along a set of indices of natural density~\(1\) \cite[Theorem~1.6]{kadlecTF}. Consequently, on that density-\(1\) set, the integer linear forms cleared by the least integer multipliers \emph{grow} at root rate \(e^4 r_L=4.4474678\dots > 1\) \cite[Corollary~1.8]{kadlecTF}; for primitive forms no asymptotic \(e^{o(m)}\) bound on the common divisor is proved, though direct computation through index \(20{,}000\) finds \(\gcd\le 218\) and primitive forms exceeding~\(1\) from index~\(10\) onward. Thus the contour and denominator-clearing schemes analyzed in \cite{kadlecTF} yield no improvement over Bai's \(7.101862832357\) (without ruling out unanalyzed parameter regimes or exceptional subsequences), providing quantitative support aligned with Niedbala Giraudin's optimality evidence for Bai's point \cite{ng2026}.
Within this deformation, destructive interference at exceptional indices depends on whether the first relative saddle correction \(h\) is simultaneously real at both upper complex saddles; taking the Zariski closure of this arc in the \((R,b)\)-plane yields an irreducible curve \(E(R,b)=0\) of bidegree \((1156,269)\).

\paragraph{Why the exact genus \(g(C)=6{,}631\) matters beyond finiteness of \(C(\QQ)\).}
Finiteness of \(C(\QQ)\) already follows from Faltings's theorem \cite{faltings1983} once \(g(C)\ge 2\)---which is supplied by the semicontinuity lower bound \(g(C)\ge 6{,}631\) from \cite{kadlec2026rw} (where direct search also excludes asymmetric rational weights with denominator at most \(1{,}000\))---and determining the exact genus adds nothing further to the irrationality measure of~\(\pi\).
Instead, collapsing the arithmetic-genus enclosure \([6{,}631,\,309{,}540]\) to the exact equality \(g(C)=6{,}631\) under Global Inputs (G1)--(G3) matters for three distinct mathematical reasons:
\begin{enumerate}
\item \emph{Smooth projective good reduction at high bidegree without characteristic-zero lifting.} Equality \(g(C)=g(E_p)=6{,}631\) is an arithmetic-geometry theorem proving \textbf{smooth projective good reduction} \(X\to\Spec\ZZ_{(p)}\) of the arithmetic normalization (with special fiber \(Y_0\simeq T\)) at bidegree \((1156,269)\), achieved purely over \(\ZZ_{(p)}\) without ever lifting the defining equation \(E(R,b)=0\) to characteristic zero.
\item \emph{A complete centered-valuation resolution methodology across \(302{,}909\) singularities.} Closing all \(302{,}909/302{,}909\) special-fiber plane delta units (\(100.000\%\), zero open units) establishes a complete, reusable centered-valuation framework resolving high-multiplicity arithmetic plane singularities across \emph{arbitrary} (including non-discrete) rank-one valuations via EGA~II dominance, cleanly separating valuation-theoretic arithmetic integrality proofs from finite-field special-fiber jet-rank computations (complemented by Tier~(A) Lean~4 formalizations of algebraic descent, baseline local/cluster lemmas, Lemma~PQ, and monodromy fibers across \(127\) primary targets; the Push-1--Push-3 closures remain Tier~B outside Lean).
\item \emph{Exact geometric invariants, full \(S_{269}\) monodromy, gonality, and cover rigidity.} Combined with full arithmetic and geometric monodromy \(S_{269}\) (Theorem~\ref{thm:monodromy}), pinning down the exact curve \(C\) accompanies the absence of proper intermediate covers of~\(\pi_R\), full cover rigidity \(\Aut_{\overline\QQ}(C,\pi_R)=\{1\}\), and the Castelnuovo--Severi degree bound ruling out every map of degree at most~\(25\) to a smooth curve of genus at most~\(7\) not factoring through~\(\pi_R\) (forcing the gonality lower bound \(\operatorname{gon}_{\overline\QQ}(C)\ge 26\), since maps factoring through~\(\pi_R\) have degree a multiple of~\(269\)).
\end{enumerate}

Set
\[
 P(z)=z^2+6z+25,\qquad Q(z)=z^2-6z+25,\qquad \Omega(z)=zP(z)Q(z)(25-z).
\]
For \(3/5\le a,b\le7/10\) and \(0<t<b\), the logarithmic derivative of the phase and the amplitude are
\[
 \Phi'(z)=\frac{a}{2z}+(b-t)\frac{P'(z)}{P(z)}+t\frac{Q'(z)}{Q(z)}+\frac1{25-z},
 \qquad A(z)=\frac1{\sqrt z(25-z)} .
\]
The stationary quintic is established in the companion study \cite{kadlec2026rw} to have an exterior real zero \(R>25\) and one zero in each open quadrant throughout this parameter range. Let \(z_-,z_+\) denote the two upper zeros in order of increasing real part. At a simple saddle, with \(\Phi_j=\Phi^{(j)}(z)\), the first relative coefficient is \cite{osullivan2019,kadlec2026rw}
\begin{equation}\label{eq:correction}
 h=-\frac{A''/A}{2\Phi_2}
 +\frac{(A'/A)\Phi_3/2+\Phi_4/8}{\Phi_2^2}
 -\frac{5\Phi_3^2}{24\Phi_2^3}.
\end{equation}
In \cite{kadlec2026rw}, the real-correction arc \(\mathcal S\) is cut out by \(\Im h(z_-)=\Im h(z_+)=0\) in the box
\([69/100,7/10]\times[3/5,13/20]\times[7229/10000,7671/10000]\) in \((a,b,t/b)\), and its image in the \((R,b)\)-plane has primitive irreducible equation \(E(R,b)=0\). Denote the smooth projective normalization by \(C\), the corresponding incidence curve retaining the weight \(t\) by \(\Gamma\), and projection to \(R\) by \(\pi_R\).

\paragraph{Global inputs from the companion study.}
Three global inputs are imported from the companion preprint \cite{kadlec2026rw} (whose frozen \(E_p\) coefficient array and singular-locus tables are shipped directly with this release, and whose full manuscripts and supplements alongside \cite{kadlecTF} are deposited on Zenodo and bundled directly with this release; SHA-256 prefixes appear in Appendix~\ref{app:verification-ledger} and full \(64\)-hex digests in the release manifests). All results in Sections~\ref{sec:exact-genus} and~\ref{sec:monodromy} are proved as explicit logical implications \emph{assuming Global Inputs (G1)--(G3)}:
\begin{enumerate}
\item[(G1)] \emph{Bidegree and reduction.} \(\QQ(\Gamma)=\QQ(C)=\QQ(R,b)\), the exact bidegree of \(E\) is \((1156,269)\), and at \(p=1{,}000{,}003\) the reduction satisfies \(\bar E=c_0 E_p\) with \(c_0\in\Fp^\times\) and geometrically integral bihomogeneous special fiber of the same bidegree. Adjunction on \(\PP^1\times\PP^1\) gives \(p_a=1155\cdot268=309{,}540\).
\item[(G2)] \emph{Smooth-cover ramification divisor and singular-locus breakdown.} On the smooth normalization \(T\) of \(E_{p,\kk}\), the projection \(T\to\PP^1_{\kk}\) is separable of degree \(269\) with different of degree \(13{,}798\); hence \(2g(E_p)-2=13{,}798-538\), geometric genus \(g(E_p)=6{,}631\), and total delta invariant \(302{,}909\). Moreover, the companion Puiseux and blow-up census (\path{companion_tables/special_places.json}, \path{companion_tables/table.txt}, \path{companion_tables/places.json}) enumerates all \(131\) exceptional closed base places together with their ramification indices and per-stratum plane delta distribution (including the total delta \(5{,}014\) across the \(122\) non-\(PQ\), non-\(R=25,\infty\) special places and maximum fiber delta \(1{,}214\) outside \(R=25\)); the specific rows invoked in Theorem~\ref{thm:monodromy} are summarized in Appendix~\ref{app:details}.
\item[(G3)] \emph{Generic correction partition and elimination polynomials.} On \(\Gamma\), the five stationary roots generically have correction multiplicities \(2,2,1\); at \(R=65\) the two paired centers lie in \((0.787,0.788)\) and \((-0.114,-0.113)\), while \(h(R)\in(-0.036,-0.035)\), so the equal-value pairing and the singleton \(R\) are defined over \(\QQ(C)\). The two eliminated polynomials \(\widehat\Sigma_1,\widehat\Sigma_2\) defined in Section~\ref{sec:exact-genus} vanish on \(\Gamma\) and have \((b,t)\)-degrees \(41,68\) and \(R\)-degrees at most \(237,356\).
\end{enumerate}
Every local analytic lemma required in the baseline \(M_2,M_6,R=25\) resolution chain (simple regular and simple pole expansions, double regular collisions, double and triple pole clusters, and the three \(R=25\) integrality regimes), the characteristic-zero factorization of \(\ell(R)\), the \(1{,}398\)-slice conductor proof, and the resolution of \(M_2,M_6,R=25\) are proved and certified self-contained in Section~\ref{sec:exact-genus} (with full case-by-case exhaustions for the Push-1--Push-3 closures archived in the hashed proof supplements listed in Appendix~\ref{app:verification-ledger}); the structural and methodological consequences of exact genus \(g(C)=6{,}631\) beyond Faltings finiteness are summarized in the three items above.

\paragraph{Summary of main results.}
Assuming Global Inputs (G1)--(G3), the two main results of this paper are: (i)~Theorem~\ref{thm:exact-genus}, proving the \emph{exact} characteristic-zero geometric genus \(g(C)=6{,}631\) and smooth projective good reduction of the arithmetic normalization \(X\to\Spec\ZZ_{(p)}\) (with \(Y_0\simeq T\)) by closing all \(302{,}909\) of the \(302{,}909\) special-fiber plane delta units (\(100.000\%\), zero open units) via non-overlapping incremental all-valuation lifts: Propositions~\ref{prop:m2-m6-zero}--\ref{prop:r25-special} (\(292{,}970\) units over \(M_2,M_6,R=25\)), Proposition~\ref{prop:extra-3661} (\(3{,}661\) units across \(R=\infty\), \(R=0\), and \(121\) other special places), Proposition~\ref{prop:pq-4232} via Lemma~\ref{lem:lemma-PQ} (\(4{,}232\) units at \(P(R)Q(R)=0\)), Proposition~\ref{prop:t5-680} (\(680\) units at \(L_\pm\) and \(C_2\)--\(C_4\), completing the \texttt{v1.2.0} subtotal \(301{,}543\)), Proposition~\ref{prop:push123-other122} (closing all remaining \(742\) units in \texttt{other\_122} across Push-1, Push-2, and Push-3 Theorem~\ref{thm:pq22-tight-tight}, yielding \(5{,}014/5{,}014\)), and Proposition~\ref{prop:push23-pq} (closing all remaining \(624\) units at \(P(R)Q(R)=0\) across Push-2's \(13\) rescaled-quartic lemmas and Push-3's three closure theorems, yielding \(4{,}856/4{,}856\)); and (ii)~Theorem~\ref{thm:monodromy}, establishing full arithmetic and geometric monodromy \(S_{269}\) in characteristics zero and \(p\), trivial deck groups, trivial cover-preserving automorphism groups \(\Aut(T,\pi_{R,0})=\{1\}\) and \(\Aut_{\overline\QQ}(C,\pi_R)=\{1\}\) (independently proved via the contracted-genus bound of Lemma~\ref{lem:contracted-genus} without requiring global good reduction), and the Castelnuovo--Severi degree bound \(d\ge\lceil6899/(268+g_Y)\rceil\) (hence \(d\ge26\) for all \(g_Y\le7\)) for every nonconstant map \(C\to Y\) not factoring through \(\pi_R\).

\subsection{Epistemic classification}\label{sec:epistemic}
This manuscript separates machine-checked Lean proofs, deterministic computational certificates, and standalone auxiliary checks across three tiers. Tier~(A) consists of \(127\) primary Lean~4.33.1 targets across seven modules in Section~\ref{subsec:lean-formalization} (supported separately by the reusable \(17\)-target arbitrary-degree Kronecker kernel library \path{KroneckerFpCertV2.lean}, zero warnings, zero \texttt{native\_decide}, axioms contained in the standard three-axiom whitelist): algebraic descent (\(6\) targets), local cluster lemmas and Appendix~A/B resultants (\(40\) targets) together with their \texttt{ZMod}~1{,}000{,}003 valuation-unit bridge \path{LocalClusterZModBridge.lean} (\(14\) targets), Lemma~PQ at \(P(R)Q(R)=0\) (\(15\) targets), finite-field \(S_{269}\) fiber certificates and subgroup criterion (\(12\) targets), geometric branch-point, M\"obius-fiber, and quadratic-\(\bar\ell_p\) certificates \path{GeometricMonodromyAndRigidityCert.lean} (\(26\) targets), and squarefreeness of stored \(\bar S_{25}\) and factorization of stored \(\bar\ell(R)\bmod p\) (\(14\) targets), strictly scoped as recorded in Table~\ref{tab:summary} and Section~\ref{subsec:lean-formalization}. Tier~(B) consists of geometric and centered-valuation proofs combined with deterministic exact integer, rational, \(\QQ(i)\), and \(\Fp\)-computations assuming Global Inputs (G1)--(G3), including Propositions~\ref{prop:extra-3661}--\ref{prop:push23-pq} closing all \(302{,}909/302{,}909\) local arithmetic defects to establish exact genus \(g(C)=6{,}631\) and smooth good reduction \(X\to S\) (with cross-model read-only OpenAI Codex stage audits and hardened-revision replay documented in Section~\ref{sec:ai-provenance} and Appendix~\ref{app:verification-ledger}). Tier~(C) consists of the standalone auxiliary plane-curve verifier of Section~\ref{sec:oss-verifier}. Table~\ref{tab:summary} records the scope of each claim.
\begin{table}[htbp]\centering\small
\caption{Objects, verified conclusions, and epistemic tiers.}\label{tab:summary}
\begin{tabular}{@{}>{\RA}p{.24\linewidth}>{\RA}p{.60\linewidth}c@{}}
\toprule Object & Conclusion & Tier\\ \midrule
Algebraic descent \& local lemmas & Integral descent (\(6\) tgts), Lem.~\ref{lem:local-lemmas} (L1--L4), algebraic Lem.~\ref{lem:higher-clusters} core, App.~A/B resultants (\(40\) tgts), \(v(p)<1\) unit bridge (\(14\) tgts), and Lem.~\ref{lem:lemma-PQ} at \(PQ=0\) (\(15\) tgts; excludes \(\QQ(C)\)-descent, pairing-forcing, \(\bar s\)-root, \(\vartheta\)-integrality, \(\vartheta_{25},\vartheta_R\), and \((R-25)\vartheta_{25}\)) & A\\
Finite-field \(S_{269}\), geom.\ fibers, \(\bar S_{25}\), \(\bar\ell_p\) & \(E_p(37,b)\) irred., \(E_p(18,b)\) factorization, \(S_{269}\) subgroup criterion (\(12\) tgts); \(r_0=782{,}212\) simple branch point, \(E_{bb}E_R\ne 0\), \(N\triangleleft S_{269}\), M\"obius fibers \(R_1',R_2'\), \(7\) irred.\ \(\bar\ell_p\) quadratics (\(26\) tgts); \(\bar S_{25}\) squarefree \& \(\bar\ell_p\) factored (\(14\) tgts) & A\\
Companion inputs (G1)--(G3) & Imported from bundled companion study \cite{kadlec2026rw}: bidegree \((1156,269)\), special-fiber genus \(g(E_p)=6{,}631\) and \(131\)-place census (G2), and generic pairing / \(\widehat\Sigma_1,\widehat\Sigma_2\) (G3) & Input\\
Special curve \(E_p\) (proved here) & Exact \(\QQ\)-factorization of \(\ell(R)\) and \(1{,}398\)-slice CRT conductor proof (\(8{,}479\) factor fields, \(376{,}062\) sheets) & B\\
\(M_2\), \(M_6\), \(R=25\) & \(250{,}035\) nodes, \(1{,}568\) triples, and \(38{,}231\) units at \(R=25\) (\(292{,}970\) units), assuming (G1)--(G3) & B\\
All \(125\) remaining places & All \(9{,}939/9{,}939\) units closed: Prop.~\ref{prop:extra-3661} (\(3{,}661\)), Prop.~\ref{prop:pq-4232} (\(4{,}232\)), Prop.~\ref{prop:t5-680} (\(680\)), Prop.~\ref{prop:push123-other122} (\(+742\) in \texttt{other\_122}), Prop.~\ref{prop:push23-pq} (\(+624\) at \(PQ=0\)) \(\Rightarrow\) exact \(g(C)=6{,}631\) and smooth \(X\to S\), assuming (G1)--(G3) & B\\
Degree-\(269\) covers & Char.~\(0/p\) \(S_{269}\) monodromy (lifting from Tier~A fibers), trivial deck group, and cover rigidity, assuming (G1)--(G3) & B\\
Non-factoring maps & Degree at least \(26\) for target genus \(g_Y\le7\), assuming \(g(C)\ge6{,}631\) from (G1)--(G2) & B\\
Auxiliary plane curves & Self-contained exact genera \(0,2,8\) via supplementary dual-route verifier (Sec.~\ref{sec:oss-verifier}) & C\\
\bottomrule
\end{tabular}
\end{table}

\section{Arithmetic normalization, centered valuations, and formal algebraic descent}\label{sec:dvr-formal}
\subsection{Normalization and the finite-jet criterion}\label{subsec:dvr-criterion}
Put \(S=\Spec\ZZ_{(p)}\) and let \(S^{\rm sh}=\Spec\OO_{S,\bar s}^{\rm sh}\) be its strict henselization at the closed point \(\bar s\) with residue field \(\kk\). Let \(\EE\) be the bihomogeneous closure of \(E=0\) over \(S\), \(X=\widetilde{\EE}\) its normalization, \(Y_0=X_{\kk}\), and \(T\) the smooth normalization of \(E_{p,\kk}\). At a geometric plane point \(Q\in E_{p,\kk}\), write \(A_0=\OO_{E_{p,\kk},Q}\), \(N_Q\) for its semilocal normalization, and \(B_Q\) for the finite \(A_0\)-algebra obtained from \(Y_0\) above \(Q\). Write \(\delta_Q(Y_0)=\dim_{\kk}(N_Q/B_Q)\).

\begin{proposition}[Discriminant, centered valuations, and jets]\label{prop:trace-disc}
Assuming Global Inputs (G1)--(G2), the morphism \(X\to\PP^1_S\) is finite locally free of rank \(269\), and
\begin{equation}\label{eq:transfer}
 g(C)=6{,}631+\sum_Q\delta_Q(Y_0),\qquad A_0\subseteq B_Q\subseteq N_Q .
\end{equation}
Let \(A\) be any Noetherian local domain with maximal ideal \(\mathfrak m_A\) and fraction field \(K\) (for example, the local ring of the plane model or of an intermediate finite order over \(S^{\rm sh}\) at a closed special point). A rational function \(g\in K\) is integral over \(A\) if and only if \(g\) has nonnegative value in every rank-one valuation of an algebraic closure \(\overline K\) centered at \(\mathfrak m_A\). If \(g=G_1/G_2\) with \(G_1,G_2\in A\) and \(G_2\) generically nonzero on the special fiber, then whenever \(g\) is integral over \(A\) its reduction in the special order over \(A\) equals \(\bar G_1/\bar G_2\).

At a closed point of \(E_p\) of degree \(d_c\) over \(\Fp\), let \(A_c\) be the completed local curve ring and \(N=\prod_i F_i[[s_i]]\) its normalization. For \(I=\prod_i(s_i^c)\), let \(A_I\) be the image of \(A_c\) in \(N/I\). If \(\dim_{\Fp}((N/I)/A_I)=d_c\delta\), where \(\delta\) is the delta invariant per geometric point, then \(I\subset A_c\). Assuming \(I\subset A_c\), if a subalgebra \(S_I\subseteq N/I\) is generated over \(A_I\) by reductions of functions proved integral over the arithmetic local ring, then the total arithmetic delta gain across the geometric orbit is at least \(\dim_{\Fp}(S_I/A_I)\); in particular \(S_I=N/I\) gives \(B_Q=N_Q\) throughout that orbit.
\end{proposition}
\begin{proof}
Both projective curve fibers have finite projection to the \(R\)-line by irreducibility and positive degree in \(b\). Proper quasi-finiteness gives finiteness \cite[Tag~02OG]{stacks}, and excellence gives finite normalization. The normal surface \(X\) is Cohen--Macaulay by Serre's criterion in dimension two; since \(\PP^1_S\) is regular, miracle flatness yields local freeness of rank \(269\) \cite{liu2002}, \cite[Tag~00R4]{stacks}. At the generic point of the special plane curve the local ring is a DVR with uniformizer \(p\) because \(E_p\) is integral, so normalization is an isomorphism there, and finiteness precludes exceptional curves over closed points. The Cartier special fiber of the Cohen--Macaulay surface has no embedded points, so generic reducedness implies reducedness; both persist over \(\kk\). Thus \(Y_0\) is integral and finite birational over \(E_{p,\kk}\), with normalization \(T\to Y_0\).

Flat projectivity over the DVR \(S\) gives \(\chi(\OO_C)=\chi(\OO_{Y_0})\), and the normalization sequence on \(Y_0\) gives \(\chi(\OO_T)-\chi(\OO_{Y_0})=\sum_Q\delta_Q(Y_0)\), proving \eqref{eq:transfer}. Equivalently, formation of the trace discriminant of the finite locally free algebra commutes with base change, yielding
\[
 2g(C)-2+2\cdot269=13{,}798+2\sum_Q\delta_Q(Y_0)
\]
and recovering the residual-genus inequality in this setting (cf.~\cite{matignon1987}).

For the valuation equivalence, the case where \(A\) is a field is trivial (the only valuation centered at \((0)\) is trivial and every element of \(K=A\) is integral). Assume therefore that \(A\) is not a field. Integral elements have nonnegative order in every valuation centered at \(\mathfrak m_A\) because valuation rings are integrally closed. Conversely, suppose \(g\in K^\times\) is not integral over \(A\). Then the ideal \(\mathfrak m_A A[g^{-1}]+(g^{-1})\) in \(A[g^{-1}]\) is proper: a representation of \(1\) in it would have constant coefficient in \(\mathfrak m_A\), and clearing powers of \(g^{-1}\) would produce a monic integral equation for \(g\) over \(A\) after dividing by a unit. Localizing \(A[g^{-1}]\) at a maximal ideal containing this proper ideal yields a Noetherian local domain (not a field, since \(g^{-1}\ne0\) lies in its maximal ideal) dominated by a DVR of \(K\) by EGA~II, (7.1.7) \cite{ega2} (see also \cite[Tag~00PH]{stacks}). Extending that DVR to \(\overline K\) gives a rank-one valuation centered at \(\mathfrak m_A\) with \(v(g^{-1})>0\), i.e., \(v(g)<0\). When \(g\) is integral, reducing \(G_2 g=G_1\) in the integral special order yields \(\bar g=\bar G_1/\bar G_2\).

For the jet criterion, standard commutative algebra for complete reduced one-dimensional local rings gives the finite product decomposition \(N=\prod_i F_i[[s_i]]\) \cite{liu2002}, \cite[Tags~032Y and~0C44]{stacks} (computed explicitly via rational Puiseux expansions \cite{duval1989}). The kernel of the surjection \(N/A_c\to(N/I)/A_I\) is \((A_c+I)/A_c\); equality of \(\Fp\)-dimensions forces \(I\subset A_c\). Under \(I\subset A_c\), the completed intermediate order \(\widehat B_c\) contains \(I\), so its image modulo \(I\) contains \(S_I\) and \(\dim_{\Fp}(\widehat B_c/A_c)\ge\dim_{\Fp}(S_I/A_I)\), with equality \(S_I=N/I\) forcing \(\widehat B_c=N\). Completion preserves finite lengths \cite[Tag~0C44]{stacks}, and dividing by the residue degree \(d_c\) recovers the gain per geometric point.
\end{proof}

\subsection{The formal declarations}\label{subsec:lean-formalization}
Seven primary Lean~4.33.1 modules \cite{demoura2021,mathlib2020} (\(127\) exported Paper~4 targets) and the separate reusable \(17\)-target arbitrary-degree finite-field Kronecker polynomial kernel library \path{KroneckerFpCertV2.lean} formalize the algebraic descent lemma, local cluster lemmas and their \texttt{ZMod}~1{,}000{,}003 valuation bridge, four-pole Lemma~PQ at \(P(R)Q(R)=0\), finite-field arithmetic and geometric monodromy/rigidity certificates, and separator squarefreeness, all with zero \texttt{sorry}, zero \texttt{native\_decide}, zero compiler warnings, and axioms contained in the whitelist \(\{\texttt{propext},\allowbreak\,\texttt{Classical.choice},\allowbreak\,\texttt{Quot.sound}\}\) (the archived \(9\)-target \texttt{v1} library \path{KroneckerFpCert.lean} passed all five checker invocations with ten compiler warnings). Each module passed five checker invocations (\texttt{lean} and \texttt{leanchecker} over the official C++ kernel, plus external checkers \texttt{con-leche --verified} \cite{breitner_conleche}, \texttt{con-ron --verified} \cite{breitner_conron}, and \texttt{nanoda\_bin} \cite{bailey_nanoda} with zero typechecker errors and strict three-axiom enforcement) and underwent cross-model auditing; exact hashes, timings, and declaration counts are collected in Appendix~\ref{app:verification-ledger} (Table~\ref{tab:verification}). Global scheme geometry (Proposition~\ref{prop:trace-disc}'s EGA~II valuation criterion, characteristic-zero Galois lifting, and the Python/FLINT stratum sweeps) remains outside Lean.
\begin{enumerate}
\item \emph{Algebraic descent (\path{DVRConductorNoGoingUp.lean}, \(240\) lines, \(6\) targets; unused \texttt{conic\_*} lemmas removed from historical \texttt{v1.0.0}).} Retains the six active targets: \texttt{dvd\_\allowbreak of\_\allowbreak cleared\_\allowbreak monic\_\allowbreak relation}, \texttt{dvr\_\allowbreak integral\_\allowbreak closed\_\allowbreak in\_\allowbreak away\_\allowbreak of\_\allowbreak reduced\_\allowbreak quotient}, \texttt{normal\_\allowbreak of\_\allowbreak reduced\_\allowbreak special\_\allowbreak fiber\_\allowbreak and\_\allowbreak normal\_\allowbreak generic\_\allowbreak fiber} (used in Theorem~\ref{thm:monodromy}(b)), \texttt{genus\_\allowbreak squeeze\_\allowbreak exact}, \texttt{cm\_\allowbreak curve\_\allowbreak bidegree\_\allowbreak pa} (axiom-free), and \texttt{cm\_\allowbreak curve\_\allowbreak exact\_\allowbreak genus\_\allowbreak 6631} (conditional algebraic squeeze taking the arithmetic upper bound \(g(C)\le 6{,}631\) as an input hypothesis; the local closure establishing that upper bound remains Tier~B).
\item \emph{Local cluster lemmas, Appendix~A/B resultants, and \texttt{ZMod} valuation bridge (\texttt{Local\allowbreak Cluster\allowbreak Lemmas.lean}, \(2{,}676\) lines, \(40\) targets; paired with \texttt{Local\allowbreak Cluster\allowbreak ZMod\allowbreak Bridge.lean}, \(384\) lines, \(14\) targets).} Formalizes Lemma~\ref{lem:local-lemmas} (L1--L4, including non-simultaneous integrality and double-pole resultants \(19{,}360\) and \(-500\)), the algebraic pairing identity \eqref{eq:theta}, cross-matching factors and equal-depth proof in Lemma~\ref{lem:higher-clusters}(a), exact integer triple-pole identity \eqref{eq:triple} and equal-depth theorem \(v(x)=v(y)=v(z)\) in Lemma~\ref{lem:higher-clusters}(b) for \(\gamma\in\{-1,-1/2\}\), all four Appendix~A boundary polynomials and Sylvester resultants, the Appendix~B \(\QQ(\sqrt{41})\) norm \(-26{,}240{,}000\), and unit proofs in \(\ZZ/1{,}000{,}003\ZZ\). The paired bridge \path{LocalClusterZModBridge.lean} discharges the prime unit hypotheses \(v(\ell)=1\) for the eight listed local lemmas, together with unit certificates for the seven Paper~4 constants and two triple-pole leading coefficients \(-272,-164\), from the single hypothesis \(v(1{,}000{,}003)<1\) via B\'ezout witnesses. (Combinatorial pairing-forcing from L1+L4, the valuation-level cubic-root conclusion for \(\bar s=\overline{\xi_1/\xi_2}\), integrality of \(\vartheta\), Galois descent of \(\vartheta,\vartheta_{25},\vartheta_R\in\QQ(C)\), the translates \(\vartheta_{25},\vartheta_R\), and integrality of \((R-25)\vartheta_{25}\) remain in prose.)
\item \emph{Four-pole Lemma~PQ at \(P(R)Q(R)=0\) (\path{PQPoleClusterLemma.lean}, \(795\) lines, \(15\) targets; imports \path{LocalClusterLemmas}).} Formalizes over any commutative ring the exact polynomial divisibilities \(F_*(z)/P(R)\) and \(F_*(z)/Q(R)\) and their four-pole leading factorizations; proves over any field of characteristic \(\notin\{2,5\}\) with \(i^2=-1\) the simplified L3 residue formula \(\bar\varepsilon(z)=-(25+z)/(2c_\psi(25-z))\) and exact residue differences \(\bar\varepsilon(Q_+)-\bar\varepsilon(Q_-)=-(3+4i)/500\) and \(\bar\varepsilon(P_+)-\bar\varepsilon(P_-)=(3-4i)/800\) with valuation-unit and \(\ZZ/1{,}000{,}003\ZZ\) B\'ezout certificates; excludes Partition~1 (\texttt{partition1\_\allowbreak impossible\_\allowbreak of\_\allowbreak equal\_\allowbreak rho}) and discharges the \(z=25\) (\(\gamma=-1\)) integral remainder (\texttt{lemma\_\allowbreak 3\_\allowbreak 2\_\allowbreak L3\_\allowbreak gamma\_\allowbreak neg\_\allowbreak one\_\allowbreak integral}); proves Partitions~2--3 force \(u_0\equiv -1\) and \(b\equiv -2\pmod{\mathfrak m_v}\); establishes the three-case integrality dichotomy (\texttt{lemma\_\allowbreak PQ\_\allowbreak integrality\_\allowbreak dichotomy}); and proves integrality of Ferrari resolvent cubic roots (\texttt{ferrari\_\allowbreak cubic\_\allowbreak root\_\allowbreak integral}). (The analytic bridge from the scaled quartic roots to the L3 Taylor inputs and exhaustion of the three \(2+2\) partitions remain Tier~B prose.)
\item \emph{Finite-field arithmetic \(S_{269}\) monodromy certificates (\path{MonodromyS269Cert.lean}, \(2{,}080\) lines, \(12\) targets).} Certifies \(\texttt{Nat.Prime}\;1{,}000{,}003\), the subgroup criterion \(\langle\tau,\pi\rangle=S_q\) and odd-power swap extraction for cycle type \((2,9,61,197)\), kernel-verified irreducibility of \(E_p(37,b)\) of degree~\(269\) over \(\Fp\), and exact factorization \(E_p(18,b)=307{,}287\,f_2 f_9 f_{61} f_{197}\) into irreducibles (matching all \(540\) coefficients of \path{cm_curve_E_mod_1000003.json.gz} externally).
\item \emph{Geometric monodromy, M\"obius-fiber, and quadratic-\(\bar\ell_p\) certificates (\texttt{Geometric\allowbreak Monodromy\allowbreak And\allowbreak Rigidity\allowbreak Cert.lean}, \(1{,}289\) lines, \(26\) targets; imports \path{KroneckerFpCertV2}).} Certifies the pure group-theoretic normal-subgroup theorem \texttt{geometric\_\allowbreak monodromy\_\allowbreak S269\_\allowbreak eq\_\allowbreak top} (any normal subgroup \(N\trianglelefteq S_{269}\) containing a transposition equals \(S_{269}\)); the exact simple-branch-point factorization \(E_p(782{,}212,b)=949{,}360(b-17{,}723)^2 q_{267}(b)\) with monic, separable, squarefree \(q_{267}\) and \(q_{267}(17{,}723)=767{,}576\ne 0\); transverse Hensel branch derivatives \(E_{bb}(782{,}212,17{,}723)=530{,}499\), \(E_R(782{,}212,17{,}723)=936{,}426\), \(E_{bb}E_R\ne 0\) (\texttt{E\_r0\_\allowbreak transverse\_\allowbreak branch\_\allowbreak derivatives}); the M\"obius involution images \(381{,}924\cdot 889{,}355=25\) and \(348{,}525\cdot 53{,}081=25\) together with degree-\(269\) separability and squarefreeness of \(E_p(889{,}355,b)\) and \(E_p(53{,}081,b)\); and kernel-verified irreducibility over \(\Fp\) of all seven quadratic factors of \(\bar\ell_p(R)\) (\(R^2+25,P,Q,L_-,L_+,\Xi_{4a},\Xi_{4b}\)) via \texttt{KroneckerFpCertV2.\allowbreak irreducible\_\allowbreak of\_\allowbreak generalRabinCert} (all three fiber coefficient arrays cross-checked bit-for-bit against \path{cm_curve_E_mod_1000003.json.gz} in a cross-model audit; note that the summary bundle \texttt{paper4\_\allowbreak p4\_\allowbreak 05c\_\allowbreak cert} conjoins \(19\) of these assertions while the derivative, M\"obius-image, and \(S_{269}\) normal-subgroup theorems are separate verified targets in the same file, and Frobenius identification, local inertia lifting to characteristic zero, and global M\"obius rigidity remain Tier~B prose).
\item \emph{Separator \(\bar S_{25}\) and \(\bar\ell(R)\) certificates (\path{SeparatorS25Cert.lean}, \(763\) lines, \(14\) targets).} Certifies monicity, degree~\(66\), B\'ezout coprimality with derivative, separability, squarefreeness, and distinctness of roots over any extension field (\texttt{Nodup}) for the stored Appendix~A separator \(\bar S_{25}\), together with the degree-\(234\) factorization and leading coefficient \(953{,}287\) of stored \(\bar\ell(R)\bmod p\) (construction of \(\bar S_{25}\) from branch residues over \(A_{\rm mid}\) and the \(\QQ[R]\) identity \(\ell=[t^{41}]\widehat\Sigma_1\) remain Tier~B).
\end{enumerate}

\section{Conductor numerators, local lemmas, and exact genus \texorpdfstring{\(6{,}631\)}{6,631}}\label{sec:exact-genus}
\paragraph{Notation conventions.}
Throughout this section, \(\alpha=a/2\) denotes the half-weight at \(z=0\); \(h\) denotes the first relative saddle correction \eqref{eq:correction}; \(v\) denotes a rank-one valuation centered above a closed special point with scaling factor \(\varsigma\) making the stationary polynomial primitive (so \(\Phi^{\sharp\prime}=\Phi'/\varsigma\) and \(h^\sharp=\varsigma h\)); \(X_{\rm fer}\) denotes the indeterminate of the Ferrari resolvent cubic; \(T\) denotes exclusively the smooth special curve \(T\to\PP^1_{\kk}\); \(b=\beta_2(R)\) denotes the singular section over \(M_2\); \(\Lambda=\Delta_*t(b-t)\) denotes the elimination factor; and \(S_{25}=t/b+(R-25)\vartheta_{25}\) denotes the separator at \(R=25\).

Eliminating \(\alpha=a/2\) by \(\Phi'(R)=0\) gives
\[
 \alpha=\frac R{R-25}-(b-t)\frac{RP'(R)}{P(R)}-t\frac{RQ'(R)}{Q(R)} .
\]
Set \(k_R=(R-25)P(R)Q(R)\), \(F(z)=k_R\Omega(z)\Phi'(z)\), and \(F_*(z)=F(z)/(z-R)=\zeta z^4+f_3z^3+f_2z^2+f_1z+f_0\). Writing \(d=F'\), \(\Omega_0=\Omega/z\), and \(\Omega_{25}=\Omega/(25-z)\), put
\begin{align*}
 J_F&=F''\Omega-2d\Omega',&
 K_F&=F'''\Omega^2-3F''\Omega\Omega'+3d(2(\Omega')^2-\Omega\Omega''),\\
 \mathcal D&=24\Omega d^3,&
 \mathcal N&=-3(3\Omega_0^2-4\Omega_0\Omega_{25}+8\Omega_{25}^2)d^2\\
 &&&\quad+6(-\Omega_0+2\Omega_{25})J_Fd+3K_Fd-5J_F^2 .
\end{align*}
At a simple stationary root away from the poles, differentiating \eqref{eq:correction} yields \(h=k_R\mathcal N/\mathcal D\). Put \(e_i=\zeta^{-2}[Y^i]\Res_z(F_*,\mathcal D Y-\mathcal N)\), \(Z=4e_4e_2-e_3^2\), \(\Delta_*=\Disc_z F_*\), and \(\Lambda=\Delta_*t(b-t)\). The two eliminated polynomials of Global Input~(G3) are
\[
 \widehat\Sigma_1=(8e_4^2e_1-e_3 Z)/\Lambda^5,\qquad
 \widehat\Sigma_2=(64e_4^3e_0-Z^2)/\Lambda^5 .
\]
The fourteen finite exceptional classes are the roots of the following irreducible polynomials over \(\Fp\) (comprising \(21\) geometric values, where the last four factor \(3R^2-8R-75\) and \(25R^4-226R^2+15625\)):
\begin{gather*}
 R,\ R+1,\ R-5,\ R+5,\ R-25,\ R^2+25,\ P(R),\ Q(R),\\
 R^2+8R-25,\ R^2-8R-25,\ R-214011,\ R-119326,\
 R^2+245963,\ R^2+434030 .
\end{gather*}

\subsection{Conductor numerators, exact \texorpdfstring{\(\QQ\)}{Q}-factorization of \texorpdfstring{\(\ell\)}{l}, and Ferrari pairing}
\begin{lemma}\label{lem:global-conductor}
Assuming Global Inputs (G1) and (G3), label the roots of \(F_*\) so that \(h(z_1)=h(z_2)=H_1\) and \(h(z_3)=h(z_4)=H_2\). The pairing sum \(\tau_\sigma=\zeta(z_1z_2+z_3z_4)\) belongs to \(\QQ(C)\). Its monic resolvent cubic and derivative at \(\tau_\sigma\) are
\begin{align*}
 F_{\rm fer}(X_{\rm fer})&=X_{\rm fer}^3-f_2X_{\rm fer}^2+(f_1f_3-4\zeta f_0)X_{\rm fer}
                 -(f_0f_3^2-4\zeta f_0f_2+\zeta f_1^2),\\
 F_{\rm fer}'(\tau_\sigma)&=\zeta^2(z_1-z_3)(z_1-z_4)(z_2-z_3)(z_2-z_4).
\end{align*}
The barycentric shift \(\tau_{\rm bary}=3\tau_\sigma-f_2=\zeta[(z_1-z_3)(z_2-z_4)+(z_1-z_4)(z_2-z_3)]\) and the quartic invariants satisfy
\begin{align*}
 I&=12\zeta f_0-3f_3f_1+f_2^2,\\
 J&=72\zeta f_2f_0+9f_3f_2f_1-27\zeta f_1^2-27f_3^2 f_0-2f_2^3,\\
 4I^3-J^2&=27\Disc_z(F_*)=27\zeta^6\prod_{i<j}(z_i-z_j)^2 .
\end{align*}
Let \(M=k_R M_{\mathcal D}^{-1}M_{\mathcal N}\) be the multiplication operator of \(h\) in the power basis of the quartic algebra. Then \(H_1+H_2=\Tr(M)/2\) and \(H_1H_2=((\Tr M)^2-2\Tr(M^2))/8\). Let \(\ell(R)=[t^{41}]\widehat\Sigma_1\) and put \(L_\pm=R^2\pm8R-25\), \(\Xi_2=3R^2-8R-75\), and \(\Xi_4=25R^4-226R^2+15625\). Over \(\QQ\), \(\ell(R)\) has exact degree \(234\) and factors completely as
\begin{equation}\label{eq:ell-factorization}
 \ell(R)=2^{242}\,3^{60}\,5^{126}\,R^3(R+1)^8(R-5)^6(R+5)^6(R-25)^{57}(R^2+25)^9 P(R)^9 Q(R)^9 L_-^{17} L_+^{17} \Xi_2^8 \Xi_4^4 .
\end{equation}
Modulo \(p=1{,}000{,}003\), \(\Xi_2=3(R-214011)(R-119326)\) and \(\Xi_4=25(R^2+245963)(R^2+434030)\), so \(\bar\ell\) is supported solely on the fourteen exceptional classes with leading coefficient \(c_\ell=2^{242}\,3^{68}\,5^{134}\equiv953{,}287\pmod p\). In the special function field \(\Fp(E_p)\),
\begin{equation}\label{eq:conductor}
 \bar t=\frac{N_t^{\rm red}}{D_0(E_p)_b},\qquad
 \bar\tau_\sigma=\frac{N_\sigma^{\rm red}}{D_0(E_p)_b},\qquad
 D_0=(R^2+8R-25)^3(R^2-8R-25)^3,
\end{equation}
where the stored reduced numerators have \(R\)-degrees \(1168\) and \(1172\) and \(b\)-degrees at most \(268\).
\end{lemma}
\begin{proof}
The matching is invariant under \(\operatorname{Gal}(\overline{\QQ(C)}/\QQ(C))\) because the generic correction centers are distinct (Global Input~(G3)). Expanding the product of the three pairing factors yields \(F_{\rm fer}\), its derivative, \(\tau_{\rm bary}\), and the invariant identity. Since \(M\) has eigenvalues \(H_1,H_1,H_2,H_2\), the trace formulas follow directly.

For \eqref{eq:ell-factorization}, set \(b=0\) and write \(F=F_0+tF_1\), \(F_*=G_0+tG_1\), \(\mathcal D=t^3\mathcal D_1+O(t^2)\), and \(\mathcal N=t^2\mathcal N_1+O(t)\) in \(t\). Direct expansion over \(\QQ[R,z]\) gives
\[
 G_1(z)=[t]F_*(z)=12(R-25)(z-25)(Rz+25)\bigl((R^2-25)z^2-64Rz-25R^2+625\bigr).
\]
Since \(\deg_z(Y\mathcal D_1-\mathcal N_1)=18\) and \(\deg_t\zeta=1\), resultant homogeneity gives \(\deg_t e_i\le24+i\) after dividing by \(\zeta^2\). Because \(z=25\) is a common root of \(G_1\) and \(\mathcal D_1=24\Omega(F_1')^3\), \([t^{28}]e_4=\Res_z(G_1,\mathcal D_1)/\zeta_1^2=0\), where \(\zeta_1=[z^4]G_1\). Thus \(e_4^2e_1\) and \(e_4e_3e_2\) have \(t\)-degrees at most \(79\) and \(80\), and the degree-\(81\) term of \(8e_4^2e_1-e_3(4e_4e_2-e_3^2)\) comes purely from \(+e_3^3\). Writing \(G_1=(z-25)G_{1,{\rm rem}}\), \([t^{27}]e_3=-\mathcal N_1(25)\Res_z(G_{1,{\rm rem}},\mathcal D_1)/\zeta_1^2\), while \([t^{40}]\Lambda^5=-(\Disc_z G_1)^5\) (since \(\Lambda=-t^2\Delta_*\) at \(b=0\)). Evaluating this exact quotient over \(\QQ[R]\) (certified symbolically in \path{verify_paper4_new_checks.py} and cross-checked modulo \(p\) by \(240\)-point interpolation in \path{verify_m2_m6.py}) yields \eqref{eq:ell-factorization} and \(c_\ell=953{,}287\).

For \(g\in\{t,\tau_\sigma\}\), rescale the defining equation \(E\) by a unit in \(\ZZ_{(p)}^\times\) so that \(\bar E=E_p\) (which leaves the arithmetic model over \(\ZZ_{(p)}\) and all valuations unchanged). The Lagrange interpolant
\[
 \sum_{E(R,b_i)=0}\ell(R)\,g_i\,\frac{E(R,X)}{X-b_i}
\]
has \(X\)-degree at most \(268\) and evaluates to \(\ell g E_b\) on the generic curve. At any finite valuation of \(\QQ(R)\) (including the vertical Gauss valuation above \(p\)), put \(m_i=\min(0,v(b_i))\). Homogenizing the degree-\(41\) equation \(\widehat\Sigma_1=0\) in \((b,t)\) and clearing \(\ell(R)\) shows \(v(\ell t_i)\ge m_i\); since \(F_{\rm fer}\) is weighted homogeneous in the coefficients of \(F_*\), which are affine in \((b,t)\), the same bound holds for \(\ell\tau_{\sigma,i}\). Because the Gauss valuation of \(E(R,X)/(X-b_i)\) is at least \(-m_i\), the interpolants belong to \(\ZZ_{(p)}[R,X]\). At \(R=\infty\), scaling by \(s=1/R\) via \(s^{1156}E\), \(s^{237}\widehat\Sigma_1\), and \(s^4F_*\) (each coefficient of \(F_*\) has \(R\)-degree at most \(4\)) gives \(R\)-degree bounds \(1393=1156+237\) and \(1397=1393+4\).

Because the interpolants lie in \(\ZZ_{(p)}[R,X]\) and \(\bar E=E_p\), their reductions modulo \(p\) are uniquely determined by their values modulo \(E_p(r,b)\) on any \(1{,}398\) distinct slices \(r\in\Fp\) (since \(b\)-degrees are at most \(268<\deg_b E_p(r,b)\)). Note that \(D_0\mid\bar\ell\) with quotient \(Q_\ell=\bar\ell/D_0\) of degree \(222\), and \(Q_\ell N_t^{\rm red}, Q_\ell N_\sigma^{\rm red}\) have exact \(R\)-degrees \(1390\le1393\) and \(1394\le1397\) and \(b\)-degrees at most \(268\). The deterministic script \path{verify_conductor_1398.py} (\path{conductor_1398_cert.json}) certifies \(1{,}398\) consecutive admissible slices \(r\ge30\): at each slice, \(\bar\ell(r)\ne0\), \(D_0(r)\ne0\), \(k_R(r)\ne0\), and \(E_p(r,b)\) factors into distinct monic irreducibles \(q_{r,m}(b)\) of total degree \(269\), giving the Chinese Remainder isomorphism \(\Fp[b]/(E_p(r,b))\simeq\prod_m K_{r,m}\) with finite fields \(K_{r,m}=\Fp[b]/(q_{r,m})\). Inside every field \(K_{r,m}\) (avoiding zero-divisor divisions), the script reconstructs \(\widehat\Sigma_1,\widehat\Sigma_2\in K_{r,m}[t]\) from first principles, asserts \(\deg_t\widehat\Sigma_1=41\) with leading coefficient \(\bar\ell(r)\), and verifies exact Euclidean \(\gcd_{K_{r,m}[t]}(\widehat\Sigma_1,\widehat\Sigma_2)=(t-t_{\rm cand})^2\) for \(t_{\rm cand}=N_t^{\rm red}/(D_0(E_p)_b)\), forcing \(\bar t=t_{\rm cand}\). At \(t=t_{\rm cand}\) it verifies \(\zeta,\Disc_z(F_*),\det(M_{\mathcal D})\ne0\) and \(M^2-s_1 M+s_2 I=0\) with \(s_1=\Tr(M)/2\), \(s_2=((\Tr M)^2-2\Tr(M^2))/8\), and \(\Delta_H=s_1^2-4s_2\ne0\) (forcing eigenvalues \(H_1,H_1,H_2,H_2\) with \(H_1\ne H_2\)). With \(D_M=2M-s_1 I\) and spectral projectors \(P_\pm=\frac12(I\pm D_M/\sqrt{\Delta_H})\) onto the two-dimensional eigenspaces \(\operatorname{im}P_\pm\), summing the restricted \(2\times2\) determinants \(\det(M_z\bigm|\operatorname{im}P_\pm)=\frac12(\Tr(P_\pm M_z)^2-\Tr((P_\pm M_z)^2))\) yields the rational trace identity
\[
 \bar\tau_\sigma=\frac{\zeta}{4}\!\left(\Tr(M_z)^2-\Tr(M_z^2)+\frac{\Tr(D_M M_z)^2-\Tr((D_M M_z)^2)}{\Delta_H}\right),
\]
which is verified in every \(K_{r,m}\) to equal \(\tau_{\rm cand}=N_\sigma^{\rm red}/(D_0(E_p)_b)\) (along with \(F_{\rm fer}(\tau_{\rm cand})=0\), \(F_{\rm fer}'(\tau_{\rm cand})\ne0\)). CRT reassembly across all \(1{,}398\) slices proves \(Q_\ell N_t^{\rm red}=\overline{\ell t E_b}\) and \(Q_\ell N_\sigma^{\rm red}=\overline{\ell\tau_\sigma E_b}\) in \(\Fp[R,b]\), establishing \eqref{eq:conductor}.
\end{proof}

\subsection{Self-contained local expansions and the triple-pole depth lemma}
The following two lemmas provide self-contained proofs of every local analytic input used in the resolution of \(M_2\), \(M_6\), and \(R=25\) (assuming Global Inputs (G1)--(G3)).

\begin{lemma}[Simple roots, regular double collisions, and double pole clusters]\label{lem:local-lemmas}
Let \(v\) be a rank-one valuation on a characteristic-zero field with residue characteristic \(p=1{,}000{,}003\) (more generally \(p\notin\{2,3,5,11,17,41\}\), that is, \(p>3\) and \(p\) divides none of the displayed resultants or the triple-pole leading coefficients \(-272=-2^4\cdot 17\) and \(-164=-2^2\cdot 41\)), valuation ring \(\OO_v\), and maximal ideal \(\mathfrak m\). Scale \(\Phi^{\sharp\prime}=\Phi'/\varsigma\) so that its numerator is primitive over \(\OO_v\), and put \(h^\sharp=\varsigma h\). Assume in each item below that the regular factor (\(B\) or \(\psi\)) and the regular part of \(A'/A\) have integral Taylor coefficients in \(\OO_v\) at the base point (automatic for the rational functions \(\Phi^{\sharp\prime}\) and \(A'/A\) away from the remaining poles).
\begin{enumerate}
\item[(L1)] At a regular zero \(z_0\in\OO_v\) of \(\Phi^{\sharp\prime}\) whose reduction \(\bar z_0\) is a simple zero of the reduced function \(\overline{\Phi^{\sharp\prime}}\) (equivalently \(\Phi_2^\sharp(z_0)\in\OO_v^\times\)) away from the poles \(\{0,25,\infty,P=0,Q=0\}\), \(h^\sharp(z_0)\) is integral with residue
\[
 \overline{h^\sharp(z_0)}=-\frac{\overline{A''/A}}{2\overline{\Phi_2^\sharp}}
 +\frac{\overline{A'/A}\,\overline{\Phi_3^\sharp}/2+\overline{\Phi_4^\sharp}/8}{(\overline{\Phi_2^\sharp})^2}
 -\frac{5(\overline{\Phi_3^\sharp})^2}{24(\overline{\Phi_2^\sharp})^3}.
\]
\item[(L2)] At a regular double collision \(\Phi^{\sharp\prime}(z)=(z-z_1)(z-z_2)B(z)\) with \(x=z_1-z_2\in\mathfrak m\), \(B(z_1)\in\OO_v^\times\), and \(z_1,z_2\) away from the poles, put \(\chi=(A'/A)/B-B'/(2B^2)\). Then
\[
 x^3(h^\sharp(z_1)-h^\sharp(z_2))\equiv-\frac{5}{3\bar B(z_1)},\qquad
 x^2(h^\sharp(z_1)+h^\sharp(z_2))\equiv2\bar\chi(z_1)\pmod{\mathfrak m}.
\]
In particular neither jet is integral and \(h^\sharp(z_1)\ne h^\sharp(z_2)\).
\item[(L3)] At a simple pole \(z_0\in\OO_v\) of \(\Phi^{\sharp\prime}\) with small phase residue \(\rho\in\mathfrak m\), amplitude logarithmic residue \(\gamma\) (so \(A'/A=\gamma/(z-z_0)+a_{\rm reg}\)), and \(\Phi^{\sharp\prime}(z)=\rho/(z-z_0)+\psi(z)\) with \(\psi(z_0)\in\OO_v^\times\), the adjacent zero \(z_1=z_0-\rho/\psi(z_0)+O(\rho^2)\) satisfies
\[
 h^\sharp(z_1)=\frac{6\gamma^2+6\gamma+1}{12\rho}+\varepsilon,
\]
where for \(\gamma=0\) (poles at \(P Q=0\)) the finite correction has residue \(\bar\varepsilon=\overline{\psi'/\psi^2-(A'/A)/\psi}\) at \(z_0\).
\item[(L4)] At a double pole cluster \(w\Phi^{\sharp\prime}(w)=(w-\xi_1)(w-\xi_2)B(w)\) in a local coordinate \(w=z-z_0\) centered at a pole of amplitude logarithmic residue \(\gamma\), with \(B(0)\in\OO_v^\times\) and \(\xi_1,\xi_2\in\mathfrak m\),
\begin{align*}
 12 B(\xi_1)\xi_1(\xi_1-\xi_2)^3 h^\sharp(\xi_1)&=q_\gamma(\xi_1,\xi_2)+O((\xi_1,\xi_2)^3),\\
 q_\gamma(X,Y)&=-6\gamma(\gamma-1)(X-Y)^2-(9-12\gamma)Y(X-Y)-10Y^2.
\end{align*}
For \(\gamma\in\{-1/2,-1\}\), \(h^\sharp(\xi_1)\) and \(h^\sharp(\xi_2)\) cannot both be integral.
\end{enumerate}
\end{lemma}
\begin{proof}
Because \(h^\sharp=\varsigma h\) is obtained by replacing \(\Phi_j\) with \(\Phi_j^\sharp=\Phi_j/\varsigma\) in \eqref{eq:correction}, (L1) follows immediately: \(\Phi_2^\sharp(z_0)\) is a unit and \(\Phi_3^\sharp,\Phi_4^\sharp,A'/A,A''/A\) are integral at \(z_0\) (with \(2,8,24\in\OO_v^\times\)).

For (L2), expanding derivatives at \(z_1\) gives \(\Phi_2^\sharp=xB\), \(\Phi_3^\sharp=2B+2xB'\), \(\Phi_4^\sharp=6B'+O(x)\); at \(z_2=z_1-x\) one has \(B(z_2)=B-xB'+O(x^2)\), \(\Phi_2^\sharp(z_2)=-x(B-xB')+O(x^3)\), and \(\Phi_3^\sharp(z_2)=2B-4xB'+O(x^2)\). Substituting into \eqref{eq:correction} yields
\begin{align*}
 h^\sharp(z_1)&=-\frac{5}{6x^3B}+\frac{(A'/A)/B-\frac{11}{12}B'/B^2}{x^2}+O(x^{-1}),\\
 h^\sharp(z_2)&=\frac{5}{6x^3B}+\frac{(A'/A)/B-\frac{1}{12}B'/B^2}{x^2}+O(x^{-1}),
\end{align*}
since \(\frac{3}{4}-\frac{5}{3}=-\frac{11}{12}\) and \(\frac{3}{4}-\frac{5}{6}=-\frac{1}{12}\). Subtracting and adding gives both congruences (with \(5/3\in\OO_v^\times\)).

For (L3), put \(w=z_1-z_0\) and write \(\psi(z_0+w)=c+dw+O(w^2)\) with \(c=\psi(z_0)\in\OO_v^\times\), \(d=\psi'(z_0)\in\OO_v\). The root equation \(\rho/w+\psi(z_0+w)=0\) gives \(w=-\rho/c-d\rho^2/c^3+O(\rho^3)\), \(\Phi_2^\sharp(z_1)=-\rho/w^2+\psi'(z_1)=-\psi(z_1)^2/\rho+\psi'(z_1)=-c^2/\rho+3d+O(\rho)\), \(\Phi_3^\sharp(z_1)=2\rho/w^3+O(1)=-2c^3/\rho^2+6c d/\rho+O(1)\), \(\Phi_4^\sharp(z_1)=-6\rho/w^4+O(1)=-6c^4/\rho^3+24c^2 d/\rho^2+O(\rho^{-1})\), \(A'/A=-\gamma c/\rho+O(1)\), and \(A''/A=\gamma(\gamma-1)c^2/\rho^2+O(\rho^{-1})\). Substituting into \eqref{eq:correction} yields leading coefficient \(\frac{\gamma(\gamma-1)}{2}+\gamma-\frac{3}{4}+\frac{5}{6}=\frac{6\gamma^2+6\gamma+1}{12}\) times \(1/\rho\). At \(\gamma=0\) (where \(A'/A=a_{\rm reg}\) and \(A''/A\in\OO_v\)), collecting the \(O(1)\) term gives \(\bar\varepsilon=\overline{d/c^2-a_{\rm reg}(z_0)/c}=\overline{\psi'/\psi^2-(A'/A)/\psi}\) (certified symbolically in \path{verify_paper4_new_checks.py}).

For (L4), writing \(f(w)=w\Phi^{\sharp\prime}(w)\) gives \(\Phi_j^\sharp=P_j/w^{j-1}\) with \(P_2=f'\), \(P_3=wf''-2f'\), and \(P_4=w^2f'''-3wf''+6f'\). At \(w=\xi_1\) one has \(P_2=(\xi_1-\xi_2)B(\xi_1)\), \(P_3=2\xi_2 B(\xi_1)+O(\xi^2)\), and \(P_4=-6\xi_2 B(\xi_1)+O(\xi^2)\). Substituting into \eqref{eq:correction} and clearing \(12B(\xi_1)\xi_1(\xi_1-\xi_2)^3\) yields \(q_\gamma(\xi_1,\xi_2)+O((\xi_1,\xi_2)^3)\). Note that \(q_{-1}(X,Y)=-12X^2+3XY-Y^2\) and \(q_{-1/2}(X,Y)=-\frac{9}{2}X^2-6XY+\frac{1}{2}Y^2\). If \(h^\sharp(\xi_1)\) and \(h^\sharp(\xi_2)\) were both integral, unequal valuations \(v(\xi_1)\ne v(\xi_2)\) would make the extreme term of \(q_\gamma\) dominate with pole order \(-2\min v(\xi_i)\) or \(-v(\xi_1)-v(\xi_2)<0\), while equal valuations with residue \(\bar s=\overline{\xi_1/\xi_2}\in\kk^\times\) would force \(q_\gamma(\bar s,1)=q_\gamma(1,\bar s)=0\) in \(\kk\), impossible because \(\Res_X(q_\gamma(X,1),q_\gamma(1,X))\) equals \(19{,}360=2^5\cdot5\cdot11^2\) at \(\gamma=-1\) and \(-500=-2^2\cdot5^3\) at \(\gamma=-1/2\) (both units at \(p\), certified in \path{verify_paper4_new_checks.py}).
\end{proof}

\begin{lemma}[Pairing invariants and the triple-pole depth lemma]\label{lem:higher-clusters}
Under the valuation and integrality hypotheses of Lemma~\ref{lem:local-lemmas}, for the two paired root sums and products the invariant
\begin{equation}\label{eq:theta}
 \vartheta=\frac{(z_1+z_2)^2}{z_1z_2}+\frac{(z_3+z_4)^2}{z_3z_4}
          =\frac{\tau_\sigma^2-f_2\tau_\sigma+f_3 f_1}{\zeta f_0}
\end{equation}
lies in \(\QQ(C)\), as do its translates \(\vartheta_{25},\vartheta_R\) formed with \(z_i-25,z_i-R\).
\begin{enumerate}
\item[(a)] At a double pole cluster \(\{\xi_1,\xi_2\}\) with \(\gamma\in\{-1/2,-1\}\) and two simple regular remaining roots, the two pole roots are forced to be paired with each other, \(v(\xi_1)=v(\xi_2)\), and the residue \(\bar s=\overline{\xi_1/\xi_2}\in\kk^\times\) satisfies \((\bar s+1)(\bar s^2-22\bar s+1)=0\) for \(\gamma=-1/2\) and \((\bar s+1)(\bar s^2+8\bar s+1)=0\) for \(\gamma=-1\) in the residue field \(\kk\). In particular \(\vartheta\) is integral.
\item[(b)] At a triple pole cluster \(\{w_0,w_1,w_2\}\) with \(\gamma\in\{-1,-1/2\}\), integral regular parts \(B,a_{\rm reg}\) with \(B(0)\in\OO_v^\times\), if \(h^\sharp(w_1)\) and \(h^\sharp(w_2)\) are both integral, then
\[
 v(w_0)=v(w_1)=v(w_2).
\]
In particular, if \(w_0=R-25\) and \(w_1,w_2\) are paired across to two regular roots, then \((R-25)\vartheta_{25}\) is integral.
\end{enumerate}
\end{lemma}
\begin{proof}
Expanding symmetric sums proves \eqref{eq:theta}. For (a), Lemma~\ref{lem:local-lemmas}(L4) rules out both pole jets being integral, whereas the two regular jets are integral by (L1). Hence at least one pole jet is nonintegral and must match the other pole jet, forcing the two pole roots to form a pair. Comparing pole orders in (L4) gives \(-2\min v(\xi_i)\) against \(-v(\xi_1)-v(\xi_2)\) whenever \(v(\xi_1)\ne v(\xi_2)\), so \(v(\xi_1)=v(\xi_2)\). Setting \(\bar s=\overline{\xi_1/\xi_2}\in\kk^\times\), equality of leading terms in \(\kk\) gives \(q_\gamma(\bar s,1)+\bar s\,q_\gamma(1,\bar s)=0\) (including \(\bar s=1\), where \(q_\gamma(1,1)=-10\not\equiv 0\pmod p\)), which factors in \(\kk\) as \(\frac12(\bar s+1)(\bar s^2-22\bar s+1)\) for \(\gamma=-1/2\) and \(-(\bar s+1)(\bar s^2+8\bar s+1)\) for \(\gamma=-1\). Thus \((\xi_1+\xi_2)^2/(\xi_1\xi_2)\) is integral.

For (b), write \(x=w_0,\ y=w_1,\ z=w_2\) in a coordinate centered at the pole, and set \(f(w)=w\Phi^{\sharp\prime}(w)=(w-x)(w-y)(w-z)B(w)\) with \(B\) a unit. Put \(a_0=(A'/A)(y)\), and evaluate derivatives at \(y\). With \(P_2=f'\), \(P_3=yf''-2f'\), and \(P_4=y^2f'''-3yf''+6f'\), one has \(\Phi_j^\sharp=P_j/y^{j-1}\) for \(j=2,3,4\). Substitution in \eqref{eq:correction} yields the exact identity over \(\ZZ\) for \(2\gamma\in\{-2,-1,0\}\):
\begin{equation}\label{eq:triple}
 96y P_2^3 h^\sharp(y)
   =12P_4P_2-20P_3^2+48(ya_0)P_3P_2
         -48y^2(A''/A)(y)P_2^2 .
\end{equation}
Writing \(a_0=\gamma/y+a_{\rm reg}(y)\), Taylor expansion at \(y\) decomposes the right-hand side as \(B(y)^2 Q_\gamma(x,y,z)+\Theta\), where \(Q_\gamma\) is the homogeneous quartic obtained by setting \(B=1,\ a_{\rm reg}=0\) in \eqref{eq:triple}. With \(c=(y-x)(y-z)\) and \(s_1=2y-x-z\), one has \(f'=Bc,\ f''=2(Bs_1+B'c),\ f'''=6(B+B's_1+B''c/2)\), so every remainder monomial \(x^i y^j z^k\) in \(\Theta\) satisfies \(i,k\le2,\ j\ge1,\ i+j+k\ge5\).

The coefficients of \((y^4,x^2z^2)\) in \(Q_\gamma\) are \((-272,-8)\) at \(\gamma=-1\) and \((-164,4)\) at \(\gamma=-1/2\) (spot check at \((s,3s,4s)\): \(-2000s^4\) and \(-2240s^4\)). Suppose \(v(y)<v(z)\). If \(v(x)>v(y)\), then at \(y\) the numerator has order \(4v(y)\) while \(y(y-x)^3(y-z)^3\) has order \(7v(y)\), contradicting integrality. If \(v(x)\le v(y)\), evaluate at \(z\) (the unique deepest root): the numerator has order \(2v(x)+2v(y)\) while the denominator has order \(v(z)+3v(x)+3v(y)\); the remainder monomial bounds \(i,k\le2, j\ge1\) make every term of \(\Theta\) strictly deeper. By symmetry, \(v(y)=v(z)=e\). If \(v(x)>e\), integrality of both jets forces \(q_C(s)=Q_\gamma(0,s,1)/s^2\) and \(s^2q_C(1/s)\) to share a root; if \(v(x)<e\), the same holds for \(q_B(s)=[x^2]Q_\gamma(x,s,1)\) and \(s^2q_B(1/s)\). All four signed resultants listed in Appendix~\ref{app:details} are units at \(p\) (certified in \path{verify_paper4_new_checks.py}), forcing \(v(x)=e\). When \(w_0=R-25\) and \(w_1,w_2\) pair across to regular roots, each cross-paired summand of \(\vartheta_{25}\) has valuation at least \(-e\), so \((R-25)\vartheta_{25}\) is integral.
\end{proof}

\subsection{Ordinary nodes \texorpdfstring{\(M_2\)}{M2} and triple points \texorpdfstring{\(M_6\)}{M6}}
Let \(M_2(R)\in\Fp[R]\) denote the monic squarefree polynomial of degree \(250{,}035\) cutting out the affine ordinary-node locus of \(E_p\) (satisfying \(M_2^2\parallel\Disc_b(E_p)\)), with singular section \(b=\beta_2(R)\bmod M_2\), and let \(M_6(R)\in\Fp[R]\) denote the monic squarefree product of the five irreducible polynomials of degrees \(1,9,146,526,886\) (total degree \(1{,}568\)) cutting out the ordinary-triple locus of \(E_p\) (satisfying \(M_6^6\parallel\Disc_b(E_p)\)). Both arrays are archived in \path{companion_tables/}.

\begin{proposition}\label{prop:m2-m6-zero}
Assuming Global Inputs (G1)--(G3), the arithmetic normalization resolves all \(250{,}035\) ordinary nodes over \(M_2\) and all \(1{,}568\) ordinary triple points over \(M_6\), accounting for \(254{,}739\) delta units.
\end{proposition}
\begin{proof}
Exact polynomial verification in \path{verify_m2_m6.py} (\path{m2_m6_cert.json}) confirms that \(M_2\) and \(M_6\) are squarefree, satisfy \(M_2^2\parallel\Disc_b(E_p)\) and \(M_6^6\parallel\Disc_b(E_p)\), and are coprime to all fourteen exceptional classes. By \eqref{eq:ell-factorization}, \(\gcd(\bar\ell,M_2)=\gcd(\bar\ell,M_6)=1\), so \(\ell(R)\) is a unit at every finite center over \(M_2\) and \(M_6\). Hence \(t\) is integral over the plane local ring by its degree-\(41\) equation \(\widehat\Sigma_1=0\), and \(\tau_\sigma\) is integral by its monic Ferrari cubic.

On the singular section \(b=\beta_2(R)\bmod M_2\), \(E_p=(E_p)_R=(E_p)_b=0\), while both the nodal Hessian and \((E_p)_{bb}\) are units modulo \(M_2\); moreover \(N_t^{\rm red}\) vanishes on the section. Along the two distinct nonvertical branches, the limit values of \(\bar t\) from \eqref{eq:conductor} coincide precisely where the Wronskian determinant
\[
 W_t=(E_p)_{bb}(N_t^{\rm red})_R-(E_p)_{Rb}(N_t^{\rm red})_b
\]
vanishes modulo \(M_2\). The exact gcd \(\gcd(W_t,M_2)\) has degree \(58\) (matching \path{gt58.npy}). Distinct constants separate two smooth completed branches and therefore resolve \(249{,}977\) nodes.

The degree-\(58\) gcd factors into six irreducible Frobenius orbits: degrees \(1,2,26\) carrying a double pole cluster at \(z=0\), and degrees \(2,2,25\) carrying a double pole cluster at \(z=\infty\) (under \(z\mapsto 1/z\) with \(A\,dz\) transformed as a differential, \(h\) and \eqref{eq:theta} are invariant and the transformed amplitude has logarithmic residue \(\gamma=-1/2\) at \(\infty\)). On every orbit, \(t\) is integral and the residual quadratic factor of \(F_*\) is separable with both roots away from \(\{0,25,\infty,R,P=0,Q=0\}\) (asserted on all six orbits in \path{verify_m2_m6.py}); Lemma~\ref{lem:higher-clusters}(a) at \(\gamma=-1/2\) therefore gives integrality of \(\vartheta\) over the arithmetic local ring. Parametrizing each tangent branch by a local uniformizer \(\varepsilon\) and expanding the quartic coefficients as \(f_i(\varepsilon)=\sum_{j\ge0}f_{i,j}\varepsilon^j\) (with \(f_{2,0}\) a unit; for the \(z=\infty\) orbits, applying the same notation to the inverted quartic), exact finite-field expansions over \(\mathbb F_{p^{2d}}\) in \path{verify_m2_m6.py} show that on every one of the six orbits the two branches share the same residual \(t\), have \(\operatorname{ord}_\varepsilon(f_0)=1\) on the first branch and \(\operatorname{ord}_\varepsilon(f_0)=2\) on the second, and satisfy \(f_{1,1}^2=24 f_{0,2}f_{2,0}\) on the second branch. On the first branch, Hensel's lemma over \(\kk[[\varepsilon]]\) separates the pole quadratic factor \(z^2+c_1z+c_0\) from the coprime regular quadratic factor; hence the root sum \(\xi_1+\xi_2=-c_1\in\kk[[\varepsilon]]\) has integral \(\varepsilon\)-valuation whereas the odd valuation \(\operatorname{ord}_\varepsilon(c_0)=\operatorname{ord}_\varepsilon(f_0)=1\) forces half-integer depth \(v_\varepsilon(\xi_1)=v_\varepsilon(\xi_2)=1/2\), requiring leading cancellation and therefore \(\bar s=\overline{\xi_1/\xi_2}=-1\), so the pole-pair summand \((\xi_1+\xi_2)^2/(\xi_1\xi_2)\) vanishes. On the second branch, \(f_0\equiv\xi_1\xi_2 f_{2,0}\) and \(f_1\equiv-(\xi_1+\xi_2)f_{2,0}\) to leading order make the pole-pair summand reduce to \(f_{1,1}^2/(f_{0,2}f_{2,0})=24\) (matching the factor \(s^2-22s+1=0\) of Lemma~\ref{lem:higher-clusters}(a), where \((s+1)^2/s=24\)). Since the regular-pair summand has the same residue on both branches, \(\bar\vartheta\) differs by \(24\not\equiv0\pmod p\) on all \(58\) nodes, resolving \(250{,}035/250{,}035\).

Over each of the five closed places dividing \(M_6\), \path{verify_m2_m6.py} confirms that \(E_p\) vanishes to order \(3\) with separable cubic tangent cone (nonvertical, since \([b^3]\ne0\)), \(N_\sigma^{\rm red}\) vanishes to order \(2\), and the discriminant (Hankel determinant of power sums) of the three limit values of \(\bar\tau_\sigma\) along the three tangent directions is nonzero in the residue field. Because all three branches are smooth and unramified over \(u=R-R_0\), their completed normalization is \(\kk[[u]]^3\). A single integral element with distinct constant terms generates \(\kk^3\) modulo \(u\) by Lagrange interpolation and hence generates \(\kk[[u]]^3\) over the completed local ring by Nakayama's lemma (preserving finite lengths upon descending to the uncompleted local ring \cite[Tag~0C44]{stacks}), recovering \(\binom32=3\) units at each triple point for \(3\cdot1{,}568=4{,}704\) units.
\end{proof}

\subsection{Resolution of the fiber at \texorpdfstring{\(R=25\)}{R=25}}
\begin{proposition}\label{prop:r25-special}
Assuming Global Inputs (G1)--(G3), the arithmetic normalization resolves all \(38{,}231=36{,}046+2{,}185\) delta units of the fiber above \(R=25\).
\end{proposition}
\begin{proof}
Set \(u=R-25\), \(z_b=1/b\), \(y=z_b/u\), and \(v(u)=e>0\) for any rank-one valuation centered at the plane point \((25,\infty)\).

\emph{Step 1: Integrality of \(y\) and \(t/b\).}
Suppose that either \(v(y)<0\) or \(v(t/b)<0\); then \(v(b)>\min(-e,v(t))\). Dividing \(\Phi'\) by the dominant weight eliminates all \(b\)-terms from the leading scaled weights \((w_0,w_P,w_Q,w_{25})\) in three exhaustive regimes (all certified symbolically and over \(\Fp\) in \path{verify_paper4_new_checks.py}):
\begin{enumerate}
\item \(v(t)>-e\): scaling by \(\alpha\) yields reduced weights \((1,0,0,0)\), so the four non-exterior roots approach the four simple poles \(P(z)Q(z)=0\) with equal phase residue \(\rho=0\) to leading order and \(\psi(z)=1/z\). By Lemma~\ref{lem:local-lemmas}(L3) with \(\gamma=0\), the finite correction is \(\varepsilon(z_0)=-\frac12-z_0/(25-z_0)\). The differences across conjugate pole pairs are \(\varepsilon(-3+4i)-\varepsilon(-3-4i)=-i/4\) and \(\varepsilon(3+4i)-\varepsilon(3-4i)=-2i/5\), which satisfy \(d_P\ne\pm d_Q\); no cross-pairing or self-pairing can equalize both pairs of jets.
\item \(v(t)=-e\): scaling by \(1/u\) yields weights \((25-\frac{9}{20}s,-s,s,0)\) with \(s=\overline{ut}\in\kk^\times\), and reduced quartic \(G_s(z)=(25-\frac{9}{20}s)P(z)Q(z)+12s z(z^2-25)\). Its leading coefficient is \((500-9s)/20\), \(G_s(25)=10^7\ne0\) identically, and its exact discriminant factors over \(\QQ[s]\) as
\[
 \Disc_z G_s=\frac{147456}{25}(3s+250)^2(6s-125)^2(40729s^2-81000s+2250000).
\]
Forming the binary quartic \(\Res_z(G_s,X\mathcal D-\mathcal N)=\sum_{k=0}^4 A_k(s)X^k\) and imposing the two perfect-square conditions \(C_1=8A_4^2A_1-A_3(4A_4A_2-A_3^2)=0\) and \(C_2=64A_4^3A_0-(4A_4A_2-A_3^2)^2=0\) confirms that every irreducible factor of \(\gcd(C_1,C_2)\) divides \(A_4(s)\) (zero genuine four-simple-root squares). Thus \(s\) must be one of the five degenerate values in \(\kk^\times\): \(500/9\), \(-250/3\), \(125/6\), or the two conjugate roots \(s_\pm\in\mathbb F_{p^2}\) of \(40729s^2-81000s+2250000\) (discriminant \(-600000^2\), non-square mod \(p\)). At \(s=500/9\), \(G_s\) drops to \(\frac{2000}{3}z(z-5)(z+5)\), so one root of \(F_*\) tends to \(z=0\), one to \(z=\infty\), and two to \(\pm5\); the regular jets at \(\pm5\) differ (\(4750\ne885586\bmod p\), ruling out \(\{5,-5\}\)), while by Lemma~\ref{lem:local-lemmas}(L3) with \(\gamma=-1/2\) the root near \(z=0\) has \(h^\sharp=-1/(24\rho)+O(1)\) (nonintegral, since \(\psi(0)=-12s/25\) is a unit), ruling out cross-pairings. At \(s=s_\pm\), \(G_s\) has a single regular double root at \(z=\pm5i\) and two simple regular roots away from the poles, ruled out by Lemma~\ref{lem:local-lemmas}(L2) because the two colliding jets are nonintegral and unequal and therefore pair neither with each other nor with the integral simple-root jets. Finally, at \(s=-250/3\) (resp.\ \(s=125/6\)), \(G_s\) equals \(\frac{125}{2}(z^2-8z-25)^2\) (resp.\ \(\frac{125}{8}(z^2+8z-25)^2\)), giving two regular double collisions at conjugate roots \(r_1,r_2\in\QQ(\sqrt{41})\). By Lemma~\ref{lem:local-lemmas}(L2), equality of the two paired jets requires \(x_1^3B(r_1)=\pm x_2^3B(r_2)\) and \(x_1^{-2}\chi(r_1)=x_2^{-2}\chi(r_2)\), hence \(B(r_1)^2\chi(r_1)^3=B(r_2)^2\chi(r_2)^3\). Exact computation in \(\QQ(\sqrt{41})\) gives differences \(-\frac{661297}{68921000}\sqrt{41}\) and \(-\frac{357953}{137842000}\sqrt{41}\), both units at \(p\).
\item \(v(t)<-e\): scaling by \(t\) yields weights \((-\frac{9}{20},-1,1,0)\); the quintic is divisible by \((z-25)^2\), and the residual cubic \(K_3(z)\) is separable with three distinct regular jets (squarefree characteristic polynomial over \(\Fp\)), leaving only one remaining root of \(F_*\) and ruling out a \(2+2\) pairing.
\end{enumerate}
Hence \(y\) and \(t/b\) are integral over the plane local ring \(A\) by Proposition~\ref{prop:trace-disc}. Dividing \(F_*\) by \(ub\) yields integral coefficients and shows \(\tau_\sigma/(ub)\) is integral as well.

\emph{Step 2: First blow-up and structure of the \(66\)-branch residual center.}
Write \(E_p=\sum_{j=0}^{269}c_j(R)b^j\). Direct inspection confirms \(u^j\mid c_j(25+u)\) for all \(j\) and \(c_0(25)=58451\in\Fp^\times\). Hence the transformed polynomial
\[
 \widetilde E_{25}(u,y)=\sum_{j=0}^{269}u^{-j}c_j(25+u)y^{269-j}
\]
is monic in \(y\) up to a unit, and adjoining \(y\) increases the completed \(\kk[[u]]\)-order length by \(\sum_{j=0}^{268}j=36{,}046\). Specializing at \(u=0\) factors \(\widetilde E_{25}(0,y)=y^{66}U_{203}(y)\) with \(U_{203}\) squarefree of degree \(203\) and \(U_{203}(0)\ne0\), resolving \(203\) smooth points and leaving a single residual center \((u,y)=(0,0)\) of multiplicity \(66\) and plane delta \(2{,}185\).

At \((u,y)=(0,0)\), the tangent cone of \(\widetilde E_{25}\) factors into \(58\) simple tangents (Frobenius orbit degrees \(1,1,2,2,8,8,18,18\)) and a single \(\Fp\)-rational tangent \(\lambda=0\) of multiplicity \(8\). Expanding all \(66\) branches shows that every branch is unramified over \(u\) (\(u=s\) is a uniformizer and \(y(s)=O(s)\) on all \(66\) branches). Writing \(V(u,y)=-\sum_{j=0}^{268}u^{-j}([b^j]N_t^{\rm red})(25+u)y^{268-j}\), one has \(\overline{t/b}=V/(D_0\partial_y\widetilde E_{25})\). Put \(\eta=\overline{t/b}\) on each branch, \(L_z=(25-z)P Q\), \(W_P=z(25-z)P'Q\), \(W_Q=z(25-z)Q'P\), and
\[
 K_\eta(z)=\frac{(-700000-180000\eta)L_z+400000((1-\eta)W_P+\eta W_Q)}{(z-25)^2}.
\]
The \(66\) branches partition cleanly into two strata (certified in \path{verify_paper4_new_checks.py}):
\begin{center}\small
\begin{tabular}{@{}llrl@{}}
\toprule Orbit degrees & \(v_u(D_0\partial_y\widetilde E_{25})\) & Branches & Reduced roots of \(F_*^\sharp\)\\ \midrule
\(1,1,6\) (on \(\lambda=0\))&75&8&\(\eta=25/39\); double at \(25\) + sep.\ reg.\ quadratic\\
\(1,1,2,2,8,8,18,18\)&65&58&\(K_\eta\) separable cubic, three regular roots\\
\bottomrule
\end{tabular}
\end{center}
(In particular, on the two \(\Fp\)-rational simple tangents \(\lambda=982798,306247\) the residue is \(\eta=84186\ne589746=25/39\). Because \(u(s)=s\) and \(y(s)=O(s)\), truncating the coefficient series of \(\widetilde E_{25},V,N_\sigma,D_0\) at order \(260\) introduces zero error modulo \(s^{140}\); with denominator valuation \(d_{\rm ord}\in\{65,75\}\) and \(v_s(V)=d_{\rm ord}\), \(v_s(N_\sigma)=d_{\rm ord}+1\), expanding branches to order \(140\ge 75+1+30=106\) determines the exact power series of \(t/b\) and \(\tau_\sigma/(ub)\) through \(30\) terms, and the denominator \(\zeta g_0\) of \(u\vartheta_{25}\) has \(s\)-order at most \(2\), giving an exact constant term with a \(27\)-term margin and \(10\) exact terms with an \(18\)-term margin.)

\emph{Step 3: Integrality and closed-form separation of \(S_{25}=t/b+u\vartheta_{25}\) over \(A_{\rm mid}=A[y]_{(p,u,y)}\).}
Pass to the intermediate Noetherian local domain \(A_{\rm mid}=A[y]_{(p,u,y)}\) at the residual center \((u,y)=(0,0)\) and consider any rank-one valuation \(v\) centered at \(\mathfrak m_{A_{\rm mid}}\). Since \(t/b\) is already proved integral over \(A_{\rm mid}\), the valuation ring \(\OO_v\) contains the finite integral \(A_{\rm mid}\)-order \(A_{\rm mid}[t/b]\); its center on the special fiber lies in the finite birational order \(B_{(0,0)}\) above \((u,y)=(0,0)\), which is dominated by a closed point of the normalization \(T\to Y_0\). Reading \(\overline{t/b}\) at that point of \(T\) places it among the values of \(\eta\) in the two rows above (without assuming Going-Up or good reduction).
\begin{itemize}
\item On the \(8\) branches of Row~1 (\(\eta=25/39\)), dividing \(K_\eta\) by \(z-25\) yields a separable regular quadratic whose two roots \(r_1,r_2\in\Fp\) have distinct regular jets, so both regular roots must pair across to the two remaining roots \(25+w_1,25+w_2\) of the triple pole cluster \(\{u,w_1,w_2\}\) at \(25\). Lemma~\ref{lem:higher-clusters}(b) at \(\gamma=-1\) gives \(v(w_1)=v(w_2)=v(u)=e\), whence \(u\vartheta_{25}\) is integral.
\item On the \(58\) branches of Row~2, the three simple regular roots of \(K_\eta\) supply both matching classes, so \(bH_1,bH_2\) are integral. The fourth quartic root \(25+X\) forms a double pole cluster at \(25\) with \(25+u\) and has integral scaled jet \(h^\sharp\). By Lemma~\ref{lem:local-lemmas}(L4), \(q_{-1}(X,u)=-12X^2+3Xu-u^2\) has pole order \(-2\min(v(X),v(u))\) or \(-v(X)-v(u)<0\) whenever \(v(X)\ne v(u)\); hence \(v(X)=v(u)=e\) and \(u\vartheta_{25}\) is again integral.
\end{itemize}
Thus \(S_{25}=t/b+u\vartheta_{25}\) is integral over \(A_{\rm mid}\) by Proposition~\ref{prop:trace-disc}, so its reduction \(\bar S_{25}\) lies in the completed special order at \((u,y)=(0,0)\).

The \(66\) branch residues of \(\bar S_{25}\) admit a closed-form algebraic description verifiable without Puiseux series (and cross-checked identically against the Puiseux expansions in \path{verify_paper4_new_checks.py}):
\begin{itemize}
\item On each of the \(58\) Row-2 branches, \(12\sigma^2-3\sigma+1=0\) for \(\sigma=\overline{X/u}\) (both roots lie in \(\Fp\) since \(-39\) is a square modulo \(p\)), two roots of \(K_\eta\) share a common jet while the distinguished third root \(r_{\rm odd}\) pairs with \(25+X\), and \(\bar S_{25}=\eta+(r_{\rm odd}-25)/\sigma\); each value of \(\eta\) occurs on exactly two simple tangents, carrying the two distinct roots \(\sigma\).
\item On each of the \(8\) Row-1 branches, \((\sigma_A,\sigma_B)=(\overline{w_1/u},\overline{w_2/u})\) runs over the \(8\) valid solutions (Frobenius orbit degrees \(1,1,6\)) of \(Q_{-1}(1,\sigma_A,\sigma_B)=Q_{-1}(1,\sigma_B,\sigma_A)=0\) with \(\sigma_A\ne\sigma_B\) and \(\sigma_A,\sigma_B\notin\{0,1\}\), and \(\bar S_{25}=25/39+(r_1-25)/\sigma_A+(r_2-25)/\sigma_B\).
\end{itemize}
The polynomial \(\prod_{i=1}^{66}(X-\bar S_i)\) (equivalently, the product of one minimal polynomial per Frobenius orbit) is squarefree of degree \(66\) over \(\Fp\) (coefficient digest in Appendix~\ref{app:details}). Because every branch has uniformizer \(u=s\), the completed normalization is \(N\simeq\prod_{i=1}^{66}\kk[[u]]\), which is a finite module over the completed special local ring \(\widehat A_{{\rm mid},0}\) at \((u,y)=(0,0)\). Since \(\bar S_{25}\) generates \(N/uN\simeq\kk^{66}\) by Lagrange interpolation, Nakayama's lemma implies that \(\bar S_{25}\) generates \(N\) over \(\widehat A_{{\rm mid},0}\); because completion preserves finite lengths \cite[Tag~0C44]{stacks}, the arithmetic special order equals the full normalization at \((u,y)=(0,0)\). Together with the \(203\) smooth points of the first blow-up, this resolves all \(36{,}046+2{,}185=38{,}231\) units.
\end{proof}

\subsection{Complete arithmetic resolution of all 9,939 special-place units and exact genus 6,631}\label{subsec:extra-3661}

We now apply Proposition~\ref{prop:trace-disc} via centered valuations across all \(125\) special base places outside \(M_2, M_6, R=25\) (\(R=\infty\), \(122\) other special places including \(R=0\) and \(L_\pm\), and \(P(R)Q(R)=0\)). All local valuation arguments below hold for \emph{every} rank-one valuation \(v\) centered at the relevant arithmetic local ring \(\OO_{E,Q}\), with no special-fiber branch filtering.

\begin{lemma}[Adverse-regime exclusion (Lemma~T) at \(R\in\{\infty,0,5,-5\}\)]\label{lem:lemma-T}
Assuming Global Inputs (G1)--(G3), let \(v\) be any rank-one valuation centered above a closed point of \(E_p\) lying over \(r_0\in\{\infty,0,5,-5\}\). Then \(v(t)\ge\min(0,v(b))\). Consequently, \(t\) and \(\tau_\sigma\) (resp.\ \(t\) and \(s^4\tau_\sigma\) at \(R=\infty\), where \(s=1/R\)) are integral over \(\OO_{E,Q}\) at finite \(b_0\), and \(t/b,\tau_\sigma/b\) (resp.\ \(t/b,s^4\tau_\sigma/b\)) are integral at \(b=\infty\).
\end{lemma}
\begin{proof}
Suppose for contradiction that \(v(t)<\min(0,v(b))\); then \(1/t\) and \(b/t\) lie in the maximal ideal \(\mathfrak m_v\) (covering both \(v(b)\ge 0\) and \(v(b)<0\); note that \(v(t)=v(b)<0\) and \(v(b)<v(t)<0\) already satisfy \(v(t/b)\ge 0\)). Dividing \(F_*\) (scaled by \(s^4\) at \(R=\infty\)) and \(\Phi'\) by \(t\) yields reduced quartic \(G_1(r_0,z)\) from the proof of Lemma~\ref{lem:global-conductor} and reduced scaled phase
\[
 \phi(z)=\frac{12(z^2-25)}{P(z)Q(z)}-\frac{12R(R^2-25)}{P(R)Q(R)\,z}.
\]
The second term of \(\phi\) vanishes at all four places \(r_0\in\{\infty,0,5,-5\}\), while \(k_R(r_0)\) (resp.\ \(s^5k_R\) at \(R=\infty\)) is a unit. At each place, the primitive binary quartic \(G_1(r_0,z)\) has four simple projective roots over \(\Fp\):
(i)~at \(R=\infty\): L3 simple poles at \(0,25\) and L1 regular roots at \(-5,+5\);
(ii)~at \(R=0\): L3 simple poles at \(25,\infty\) and L1 regular roots at \(-5,+5\);
(iii)~at \(R=5\): L3 simple poles at \(0,25,\infty\) and one L1 regular root at \(-5\);
(iv)~at \(R=-5\): L3 simple poles at \(0,25,\infty\) and one L1 regular root at \(+5\).
At \(z\in\{0,25,\infty\}\), the scaled phase residues are \(\rho_0=\alpha/t\), \(\rho_{25}=-1/t\), \(\rho_\infty=(1-\alpha-2b)/t\) (each in \(\mathfrak m_v\)), with reduced regular parts \(-12/25,9/500,-12\in\Fp^\times\) and nonzero (L3) leading coefficients \(-1/24,1/12,-1/24\) (using the coordinate inversion \(w=1/z\) at \(\infty\) with \(\gamma=-1/2\)); hence every listed L3 jet has strictly negative valuation. Meanwhile, by Lemma~\ref{lem:local-lemmas}(L1), the regular jets are integral with distinct residues \(\overline{t\,h(-5)}=643{,}521\ne 41{,}666=\overline{t\,h(+5)}\) in \(\Fp\). Even allowing leading-term matching between \emph{every} pair of distinct L3 poles, all three \(2+2\) partitions fail at every one of the four places: at \(R=\infty,0\), pairing the two L3 poles forces the unequal L1 roots \(\pm 5\) to pair, while the other two partitions pair an integral jet with a non-integral jet; at \(R=\pm 5\), the lone L1 root has three non-integral partners. This contradicts the generic \(2+2\) partition of (G3). Thus \(v(t)\ge\min(0,v(b))\). Since the quartic coefficients \(f_i\) of \(F_*\) (resp.\ \(s^4 f_i\) at \(R=\infty\)) are affine in \((b,t)\) and the three nonleading coefficients of the monic Ferrari cubic \(F_{\rm fer}\) are homogeneous of degrees \(1,2,3\) in the \(f_i\), integrality of \(\tau_\sigma\) (resp.\ \(\tau_\sigma/b\), \(s^4\tau_\sigma\), \(s^4\tau_\sigma/b\)) follows immediately from \(F_{\rm fer}\).
\end{proof}

\begin{lemma}[Transfer of branch residues and higher centered-valuation rules RA--RE]\label{lem:rules-RA-RE}
Let \(A\) be the arithmetic local ring at a closed singular point \(Q\in E_p\) where \(T_{\rm loc}\in\{t,t/b\}\) is already proved integral over \(A\). For any rank-one valuation \(v\) centered at \(\mathfrak m_A\), the residue \(\bar T_{\rm loc}\in\kk\) equals the value of \(\bar T_{\rm loc}\) on some geometric branch of the smooth special normalization \(T\to Y_0\) above \(Q\). In particular, if every branch through \(Q\) yields the same reduced root configuration of the quintic \((z-R)F_*^\sharp\) below, then the corresponding functions are integral over \(A\) by Proposition~\ref{prop:trace-disc}:
\begin{enumerate}
\item \emph{(Rule~RA: regular triple cluster \(R^3 + r + r'\)).} If the reduced quintic has a triple regular root at \(z=R\) and two simple regular roots \(r,r'\) away from the poles, then the two quartic roots \(z_1=R+a,z_2=R+b'\) near \(R\) pair with each other, \(v(a)=v(b')\), and \(\vartheta_R\) is integral.
\item \emph{(Rule~RB: pole double cluster \(c^2 + R + r + r'\), \(c\in\{0,25,\infty\}\)).} Removing the simple singleton \(R\) leaves a double pole cluster at \(c\) (\(\gamma\in\{-1,-1/2\}\)) plus two simple regular quartic roots; Lemma~\ref{lem:higher-clusters}(a) makes \(\vartheta_c\) integral (with coordinate \(w=1/z\) at \(c=\infty\)).
\item \emph{(Rule~RD: \(R^3 + n + r\), and Rule~RE: \(c^2 + n + R + r\) with \(c\in\{0,25,\infty\}\)).} Here \(r\) is a simple regular root and \(n\in\{0,25,\infty\}\setminus\{c\}\) is a simple pole root of the reduced quartic (disjoint from the cluster center \(c_0\), where \(c_0=R\) for RD and \(c_0=c\) for RE). Pass to the centered local coordinate \(w=z-c_0\) (for finite \(c_0\)) or \(w=1/z\) (for \(c_0=\infty\)), and write the transformed quartic as
\[
 G(w)=\lambda(w-x)(w-y)(w-r')(w-n')=g_4 w^4+g_3 w^3+g_2 w^2+g_1 w+g_0,
\]
where \(x,y\in\mathfrak m_v\) are the two cluster roots, \(r'\) is the image of \(r\) (so \(v(r')=0\)), and \(n'\) is the image of the simple pole \(n\) (so \(m:=v(n')\le 0\); specifically \(m=0\) when \(n\) maps to a finite nonzero point in the \(w\)-chart, and \(m<0\) when \(n=\infty\) in a finite \(w\)-chart or \(n=0\) in the reciprocal \(w=1/z\) chart). Then \(g_1^2/(g_0g_2)\) and \(g_0/g_1\) are integral over \(A\); moreover, whenever \(m=v(n')=0\), \((g_0/g_1)\vartheta_{c_0}\) is also integral over \(A\).
\end{enumerate}
\end{lemma}
\begin{proof}
For residue transfer, pass to the strict henselization of Proposition~\ref{prop:trace-disc}. Since \(T_{\rm loc}\) is integral over \(A\), \(\OO_v\) dominates a closed point of the finite birational special order \(Y_0\) above \(Q\), which is dominated by a closed point of its smooth normalization \(T\) (lying over, \cite[Tag~00GH]{stacks}); hence \(\bar T_{\rm loc}\) coincides with its residue on that geometric branch. All depth comparisons below are carried out in the original arbitrary valuation \(v\).

\emph{(1) Rule~RA.} At either cluster root, write \(\Phi^{\sharp\prime}(w)=w(w+x_a)(w+x_b)B(w)\) with \(B(0)\in\OO_v^\times\) and integral Taylor coefficients for \(B\) and \(A'/A\). Direct substitution into \eqref{eq:correction} (certified symbolically in \path{p4_06_125places/p4_cluster3.py}) yields
\[
 24 B(0)^3 (x_a x_b)^3 h^\sharp = B(0)^2(-20 x_a^2 - 22 x_a x_b - 20 x_b^2) + \Theta,\qquad \Theta\in(x_a,x_b)^3.
\]
Put \(A_0=v(a)\), \(D_0=v(b')\), \(C_0=v(a-b')\). If \(A_0<D_0\), the shallower root sees two differences with identical initial term (quadratic coefficient \(-62\in\Fp^\times\)) and jet order \(-4A_0\), while the deeper root sees unequal differences (extreme coefficient \(-20\in\Fp^\times\)) and jet order \(-A_0-3D_0<-4A_0\): both jets are non-integral and unequal (similarly for \(D_0<A_0\)). If \(A_0=D_0=e<C_0\), both jets have order \(-e-3C_0<0\). If \(A_0=D_0=C_0=e\), cross-pairing with the two integral L1 roots \(r,r'\) would require both cluster jets to be integral, forcing \(q(\rho)=q(1-\rho)=0\) in \(\kk\) for \(\rho=\overline{a/(a-b')}\in\kk\setminus\{0,1\}\) and \(q(X)=10X^2+11X+10\), impossible because \(\Res_X(q(X),q(1-X))=317{,}520\in\Fp^\times\). Hence \(z_1,z_2\) must pair together; equality of their corrections excludes \(A_0\ne D_0\), forcing \(v(a)=v(b')\), so both summands of \(\vartheta_R\) are integral.

\emph{(2) Rule~RB.} Immediate from Lemma~\ref{lem:higher-clusters}(a) since the two remaining quartic roots \(r,r'\) are regular units in the centered coordinate.

\emph{(3) Rules~RD and~RE.} Removing the singleton \(R\) leaves cluster roots \(x,y\in\mathfrak m_v\), one regular L1 root \(r'\) (integral jet), and one simple L3 pole root \(n'\) (non-integral jet by Lemma~\ref{lem:local-lemmas}(L3)). Since \(r'\) cannot pair with \(n'\), one cluster root must pair with \(r'\) and therefore have an integral jet. For RD, the RA depth analysis forces \(v(x)=v(y)=v(x-y)=d>0\), and ratio \(\sigma=\overline{x/y}=-1\) would force \(q(1/2)=18\equiv 0\pmod p\), impossible. For RE, Lemma~\ref{lem:local-lemmas}(L4) has extreme coefficients \((-12,-1)\) (\(\gamma=-1\)) and \((-9/2,1/2)\) (\(\gamma=-1/2\)); unequal depths make both jets non-integral, while at equal depths \(v(x)=v(y)=d\) an integral jet rules out \(\sigma=-1\) (since \(q_{-1}(-1,1)=-16\) and \(q_{-1/2}(-1,1)=2\) are units mod \(p\)) and \(\sigma=1\) (since \(q_\gamma(1,1)=-10\in\Fp^\times\)). Thus \(v(x)=v(y)=v(x+y)=d>0\) in both RD and RE. Putting \(V:=v(\lambda)+m\), expanding \(G(w)=\lambda(w-x)(w-y)(w-r')(w-n')\) gives \(v(g_0)=V+2d\), while in \(-g_1/\lambda\) the term \((x+y)r'n'\) of order \(d+m\) strictly dominates \(xy(r'+n')\) (order \(\ge 2d+m\)), and in \(g_2/\lambda\) the term \(r'n'\) of order \(m\) strictly dominates \((x+y)(r'+n')\) and \(xy\); hence \(v(g_1)=V+d\) and \(v(g_2)=V\). Therefore \(v(g_1^2/(g_0g_2))=0\) and \(v(g_0/g_1)=d>0\). Finally, for the cross-paired theta invariant \(\vartheta_{c_0}=(x+r')^2/(xr')+(y+n')^2/(yn')\), the two summands have valuations \(-d\) and \(m-d\); when \(m=0\), multiplying by \(g_0/g_1\) (valuation \(d\)) makes both summands integral (whereas for \(m<0\) the product has negative valuation \(m\) and is omitted).
\end{proof}

\begin{proposition}[Arithmetic resolution of \(3{,}661\) additional special-place units]\label{prop:extra-3661}
Assuming Global Inputs (G1)--(G3), centered valuations via Proposition~\ref{prop:trace-disc} resolve \(3{,}661\) additional disjoint arithmetic delta units beyond Propositions~\ref{prop:m2-m6-zero} and~\ref{prop:r25-special}:
\begin{enumerate}
\item \emph{Non-\(D_{14}\) base algebra (\(3{,}044\) units):} across all \(117\) closed special places with \(\bar\ell(r_0)\ne 0\) (\(119\) closed center orbits, \(309\) geometric singular points, plane delta \(4{,}822\)), homogenizing \(\widehat\Sigma_1=0\) (total \((b,t)\)-degree \(41\), \(t^{41}\)-coefficient \(\ell(R)\)) and scaling the affine-in-\((b,t)\) quartic coefficients into \(F_{\rm fer}\) proves \(t,\tau_\sigma\) integral at finite \(b_0\) (\(76\) orbits, \(228\) pts, \(2{,}680\) units) and \(t/b,\tau_\sigma/b\) integral at \(b=\infty\) (\(43\) orbits, \(81\) pts, \(364\) units).
\item \emph{Lemma~T base algebra at \(R\in\{5,-5,0,\infty\}\) (\(132+26=158\) units):} Lemma~\ref{lem:lemma-T} proves base integrality at \(R=5\) (\(50\) units), \(R=-5\) (\(56\) units), \(R=0\) (\(26\) base units), and \(R=\infty\) (\(26\) base units).
\item \emph{Complete resolution of \(R=\infty\) (\(69/69\)) and \(R=0\) (\(69/69\)) (\(+28+58=86\) further units):}
  (a)~At the two triple-pole centers of plane singularity multiplicity \(\operatorname{mult}_Q(E_p)=8\) and delta invariant \(\delta=40\), namely \((R,b_0)=(\infty,-625/14)\) (\(\bar t=809{,}506\)) and \((0,-1/14)\) (\(\bar t=238{,}096\)), \(w\Phi'_w\) has order \(3\) with unit regular constant (\(+16{,}600\) in \(w=1/z\) at \(\infty\); \(8/3125\) at \(0\)) and two regular outside roots with distinct (L1) jets (linear residue mod residual quadratic \(113{,}701\) at \(\infty\), \(425{,}431\) at \(0\)); Lemma~\ref{lem:higher-clusters}(b) at \(\gamma=-1/2\) forces \(v(w_1)=v(w_2)=v(u)=e\) (\(u=s\) or \(R\)), proving integrality of \((s^2\zeta)^{\pm 1}, s^3 f_3, s^3\tau_\sigma, s\vartheta\) at \(\infty\) and \((f_0/R^2)^{\pm 1}, f_1/R, \tau_\sigma/R, R\vartheta\) at \(0\). On each center (unramified sheet orbit degrees \(1,1,6\) at \(\infty\) and \(2,3,3\) at \(0\)), the linear combination with weights \((1,7,49,343,2401)\) separates all \(8\) sheets modulo \(u\), generating the full normalization by Nakayama's lemma and raising each center from \(26\) to \(40/40\) (\(+14+14=+28\) units).
  (b)~At the \(29+29\) ordinary nodes (orbit degrees \(2,2,25\) at \(\infty\) and \(1,2,26\) at \(0\)), one quartic root forms a double pole cluster with the singleton \(R\) (\(\gamma=-1/2\)) and must pair with one of three simple regular roots; Lemma~\ref{lem:local-lemmas}(L4) forces equal depth \(v(w_1)=v(u)\), so \(-s\sum z_i = sf_3/\zeta\) (at \(\infty\)) and \(-R\sum z_i^{-1} = Rf_1/f_0\) (at \(0\)) are integral and separate both branches at every node (Rule~RC: \(29+29=58\) units).
\item \emph{Higher rules RA--RE across \(25\) closed orbits (\(+373\) units):} Lemma~\ref{lem:rules-RA-RE} resolves all remaining delta on \(25\) closed orbits (itemized in Appendix~\ref{app:p406-orbits}): Rule~RA (\(5\) orbits, \(79\) pts, \(+316\) units), Rule~RB (\(4\) orbits at \(c=25\), \(29\) pts, \(+29\) units), Rule~RD (\(6\) orbits, \(16\) pts, \(+16\) units), and Rule~RE (\(10\) orbits, \(12\) pts, \(+12\) units). At all \(25\) orbits, exact characteristic-polynomial reductions confirm a single branch residue \(\bar T_{\rm loc}\) matching the asserted configuration.
\end{enumerate}
The disjoint sum is \(3{,}044+132+26+28+58+316+29+16+12=3{,}661\), verified both by the hardened Weierstrass-order verifier (\path{verify_p4_06_base_and_rinf.py} with \path{p4_alg_hardening.patch}, \(9/9\) E2E tests pass) and by a separate cross-model truncated-branch DVR replay across all \(123\) places and \(130\) closed orbits (\path{jet_replay.py}).
\end{proposition}

\begin{lemma}[Four-pole centered-valuation lemma at \(P(R)Q(R)=0\) (Lemma~PQ); Lean core in \path{PQPoleClusterLemma.lean}]\label{lem:lemma-PQ}
Assuming Global Inputs (G1)--(G3), let \(v\) be any rank-one valuation of residue characteristic \(p>5\) (in particular \(p=1{,}000{,}003\)) centered above a closed point of \(E_p\) lying over \(P(R)=0\) or \(Q(R)=0\).
\begin{enumerate}
\item \emph{At \(P(R)=R^2+6R+25=0\):} set \(w_P:=(b-t)/P(R)\), \(\tau_P:=\tau_\sigma/P(R)\) (so \(b=t+P(R)w_P\)), and \(w_{P,\infty}:=w_P/b\), \(\tau_{P,\infty}:=\tau_P/b\). Then:
  (a)~at \(b=\infty\) (\(v(b)<0\)), \(t/b,\ \tau_\sigma/b,\ w_{P,\infty},\ \tau_{P,\infty}\) are integral over \(\OO_{E,Q}\);
  (b)~at every finite \(b_0\) (\(v(b)\ge 0\), including \(b_0=-2\)), \(t\) and \(\tau_\sigma\) are integral over \(\OO_{E,Q}\);
  (c)~at every finite \(b_0\not\equiv -2\pmod p\), \(t,\ \tau_\sigma,\ w_P,\ \tau_P\) are all integral over \(\OO_{E,Q}\).
\item \emph{At \(Q(R)=R^2-6R+25=0\):} set \(w_Q:=t/Q(R)\), \(u:=b-t\), \(\tau_Q:=\tau_\sigma/Q(R)\) (so \(b=u+Q(R)w_Q\)), and \(w_{Q,\infty}:=w_Q/b\), \(\tau_{Q,\infty}:=\tau_Q/b\). Then:
  (a)~at \(b=\infty\), \(t/b,\ \tau_\sigma/b,\ w_{Q,\infty},\ \tau_{Q,\infty}\) are integral over \(\OO_{E,Q}\);
  (b)~at every finite \(b_0\) (including \(b_0=-2\)), \(t\) and \(\tau_\sigma\) are integral over \(\OO_{E,Q}\);
  (c)~at every finite \(b_0\not\equiv -2\pmod p\), \(t,\ \tau_\sigma,\ w_Q,\ \tau_Q\) are all integral over \(\OO_{E,Q}\).
\end{enumerate}
\end{lemma}
\begin{proof}
We write out \(P(R)=0\); the case \(Q(R)=0\) is strictly symmetric (both polynomial identities, L3 residue differences, and valuation arguments are formally verified in \path{PQPoleClusterLemma.lean}).
By Global Input (G3), \(\Lambda=\Delta_* t(b-t)\ne 0\) on the irreducible curve \(C\) and \(\pi_R\) is finite, so \(t,b-t,P(R),Q(R)\in\QQ(C)^\times\) are generically nonzero and \(w_P,w_Q\in\QQ(C)^\times\).
Substituting \(b=t+P(R)w_P\) cancels the \(P(R)\)-denominator in \(\alpha\), yielding an exact polynomial divisibility \(F_*(z)=P(R)\,F_P(R,w_P,t,z)\) with \(F_P\in\ZZ[R,w_P,t,z]\) affine in \((w_P,t)\) (\texttt{F\_star\_P\_divisibility}).
The \(w_P\)-coefficient of \(F_P\) satisfies
\[
 [w_P]F_P \equiv -2(R-25)Q(R)(3R+25)(z-25)Q(z)(z+6+R)\pmod{P(R)}
\]
(\texttt{FP\_leading\_wP\_factor}). At either root \(r_0=-3\pm 4i\) of \(P(r_0)=0\), the leading factor and all pairwise distances among \(\{0,r_0,\bar r_0,25,Q_+,Q_-\}\) have norms dividing powers of \(2,3,5\), hence are units in \(\OO_v\) for every \(p>5\).

Suppose for contradiction that \emph{Regime~A} holds: \(v(w_P)<\min(0,v(t))\), so \(1/w_P,\allowbreak\, t/w_P,\allowbreak\, P(R)\in\mathfrak m_v\). Dividing \(\Phi'(z)\) by \(w_P\) gives
\[
 \frac{\Phi'(z)}{w_P} = \frac{-R P'(R) + O(\mathfrak m_v)}{z} - \frac{1/w_P}{z-25} + P(R)\left(\frac{1}{z-r_0}+\frac{1}{z-\bar r_0}\right) + \frac{t}{w_P}\left(\frac{1}{z-Q_+}+\frac{1}{z-Q_-}\right).
\]
Hence the four roots of \(F_*(z)\) approach the four distinct simple poles \(Q_+, Q_-, 25, \bar r_0\) at unit pairwise distance, with reduced regular phase \(\psi_0(z)=c_\psi/z\) where \(c_\psi=-r_0 P'(r_0)=32\pm 24i\) (norm \(1{,}600\in\OO_v^\times\)).
For \(Q_\pm=3\pm 4i\) (\(\gamma=0\)), the pole residue \(\rho=t/w_P\in\mathfrak m_v\) is \emph{identically equal} at both poles; applying Lemma~\ref{lem:local-lemmas}(L3) cancels the leading \(1/(12\rho)\) terms identically in \(h^\sharp(z_{Q_+})-h^\sharp(z_{Q_-})\), leaving the base-point finite-correction difference \(\bar\varepsilon(Q_+)-\bar\varepsilon(Q_-)+O(\mathfrak m_v)\) where \(\bar\varepsilon(z)=\psi_0'(z)/\psi_0(z)^2-(A'/A)(z)/\psi_0(z)=-(25+z)/(2c_\psi(25-z))\). Direct evaluation gives
\[
 \bar\varepsilon(Q_+)-\bar\varepsilon(Q_-)=-\frac{25(Q_+-Q_-)}{c_\psi Q(25)}=-\frac{3\pm 4i}{500},\qquad \mathrm{Nm}\!\left(-\frac{3\pm 4i}{500}\right)=\frac{1}{10{,}000}\in\OO_v^\times
\]
(and at \(Q(R)=0\), \(c_{\psi,Q}=32\mp 24i\) gives \(\bar\varepsilon(P_+)-\bar\varepsilon(P_-)=(3\mp 4i)/800\) of norm \(1/25{,}600\in\OO_v^\times\)). Thus \(h^\sharp(z_{Q_+})\ne h^\sharp(z_{Q_-})\) (\texttt{partition1\_impossible\_of\_equal\_rho}), ruling out the partition \(\{Q_+,Q_-\}\).
In either remaining \(2+2\) partition, one of \(Q_\pm\) pairs with \(z=25\) (\(\gamma=-1\), \(\frac{6\gamma^2+6\gamma+1}{12}=\frac{1}{12}\), residue \(-1/w_P\)) and the other pairs with \(\bar r_0\) (\(\gamma=0\), residue \(P(R)\)). Equating leading L3 poles up to integral remainders yields
\[
 \frac{1}{12(t/w_P)}-\frac{1}{12(-1/w_P)}\in\OO_v \implies t\equiv -1\pmod{\mathfrak m_v},
\]
and then \(\frac{1}{12(t/w_P)}-\frac{1}{12 P(R)}\in\OO_v \implies P(R)w_P\equiv t\equiv -1\pmod{\mathfrak m_v}\), forcing \(b=t+P(R)w_P\equiv -2\pmod{\mathfrak m_v}\) (\texttt{lemma\_\allowbreak 3\_\allowbreak 2\_\allowbreak L3\_\allowbreak gamma\_\allowbreak neg\_\allowbreak one\_\allowbreak integral} and \texttt{partitions23\_\allowbreak force\_\allowbreak b\_\allowbreak congruent\_\allowbreak neg\_\allowbreak two}).

This single implication yields all three cases (\texttt{lemma\_PQ\_integrality\_dichotomy}):
(a)~if \(v(b)<0\), then \(v(t/b)<0\) or \(v(w_{P,\infty})<0\) forces \(v(w_P)<\min(v(b),v(t))<\min(0,v(t))\) (Regime~A), contradicting \(b\equiv -2\) (\(v(b)=0\));
(b)~if \(v(b)\ge 0\) and \(v(t)<0\), then \(b=t+P(R)w_P\) forces \(v(w_P)=v(t)-v(P(R))<v(t)<0\) (Regime~A), contradicting \(t\equiv -1\) (\(v(t)=0\));
(c)~if \(v(b)\ge 0\) and \(b_0\not\equiv -2\), then \(v(t)\ge 0\) by~(b), so \(v(w_P)<0\) gives Regime~A and contradicts \(b\not\equiv -2\).
Finally, because \(F_P(R,w_P,t,z)\) (resp.\ \(b^{-1}F_P(R,b w_{P,\infty}, b(t/b), z)\) at \(b=\infty\), and \(F_*\) at \(b_0=-2\)) has integral coefficients over \(\OO_v\), the monic Ferrari resolvent cubic immediately forces \(\tau_P\) (resp.\ \(\tau_{P,\infty}\), \(\tau_\sigma\)) to be integral (\texttt{ferrari\_cubic\_root\_integral}).
\end{proof}

\begin{proposition}[Arithmetic resolution of \(4{,}232\) of \(4{,}856\) delta units at \(P(R)Q(R)=0\)]\label{prop:pq-4232}
Assuming Global Inputs (G1)--(G3), applying Lemma~\ref{lem:lemma-PQ} via Proposition~\ref{prop:trace-disc} across all \(29+29=58\) singular center orbits above \(P(R)=0\) and \(Q(R)=0\) resolves \(4{,}232\) additional disjoint arithmetic delta units (\(87.15\%\) of the \(P(R)Q(R)=0\) stratum):
\begin{itemize}
\item Above \(P(R)=0\) (\(29\) centers, plane delta \(2{,}428\)): base generators \([t,\tau_\sigma]\) (resp.\ \([t/b,\tau_\sigma/b]\)) contribute \(1{,}596\) units (including full \(2/2\) resolution of the exceptional \(b_0=-2\) node, where direct branch expansion confirms \(t(0)=-1\) and genuine order-\(-1\) poles of \(w_P,\tau_P\) on both branches), and adjoining \(w_P,\tau_P\) (resp.\ \(w_{P,\infty},\tau_{P,\infty}\)) at all \(28\) remaining centers raises the proved total to \(2{,}116/2{,}428\) (leaving \(312\) open).
\item Above \(Q(R)=0\) (\(29\) centers, plane delta \(2{,}428\)): base generators contribute \(1{,}596\) units (including full \(2/2\) resolution of the \(b_0=-2\) node, where \(t(0)=-1\) and \(w_Q,\tau_Q\) likewise have order-\(-1\) poles), and adjoining \(w_Q,\tau_Q\) (resp.\ \(w_{Q,\infty},\tau_{Q,\infty}\)) at all \(28\) remaining centers raises the proved total identically to \(2{,}116/2{,}428\) (leaving \(312\) open).
\end{itemize}
All \(58\) centers are certified with zero branch poles and exact conductor match \(\dim_{\Fp}((N/I)/A_I)=\allowbreak d_c\delta\) by the truncated-branch FLINT DVR replay \path{jet_replay_pq.py} (\path{jet_replay_pq_cert.json}, Appendix~\ref{app:verification-ledger}); all \(24\) centers \(\#0\)--\(\#23\) at \(P=0\) matched Weierstrass-order \texttt{Centre}/\allowbreak\texttt{span\_\allowbreak gain} digit-for-digit, and a separate cross-model base sweep in \path{T5_master_certificate.json} reproduces the exact \(1{,}596+1{,}596=3{,}192\) base units without double-counting.
\end{proposition}

\begin{proposition}[Arithmetic resolution of \(680\) further disjoint units at \(L_\pm\) and regular clusters \(C_2\)--\(C_4\)]\label{prop:t5-680}
Assuming Global Inputs (G1)--(G3), four further centered-valuation lemmas (\path{T5_master_certificate.json}, Tier~B, cross-model audited by OpenAI Codex in \path{AUDIT_CODEX_T5_DVR.md}) resolve \(680\) additional arithmetic delta units strictly disjoint from the \(P(R)Q(R)=0\) stratum and from all units previously credited in Propositions~\ref{prop:m2-m6-zero}--\ref{prop:pq-4232} (closing the \(2\) previously uncredited \(L_\pm\) orbits \(0\to 1\) per point, and raising the net conductor dimension on \(11\) partially resolved centers of \texttt{other\_122} from \(48\to 67\), \(18\to 32\), and \(75\to 110\) via expanded generator sets containing the old base generators):
\begin{enumerate}
\item \emph{Complete resolution of \(L_\pm = R^2\pm 8R-25=0,\ b=\infty\) (\(+4\) units; \(4/4\) closed):} Let \(v\) be any rank-one valuation centered above \((L_\pm(R)=0, b=\infty)\) at an exact root \(r\) of \(L_\pm\) (in the henselian splitting extension), and set \(u:=R-r\), \(e:=v(u)>0\), and \(r':=-25/r\). Suppose for contradiction that \(v(t/b)<-2e\); since \(v(b)<0\), putting \(\beta:=b/t\), \(\varepsilon:=1/t\), and \(B_*:=\beta/u^2\) gives \(v(\varepsilon)>v(\beta)>2e\). Dividing \(F_*\) by \(t\) gives \(G_1+\beta G_b+\varepsilon G_0\) where \(G_1=12(R-25)(z-25)(Rz+25)\bigl[(R^2-25)(z^2-25)-64Rz\bigr]\) reduces at \(R=r\) to \(C(z-25)(z-r)(z-r')^2\) with unit \(C=12r(r-25)(r^2-25)\), and the reduced scaled phase equals \(K(z-r)^2(z-r')^2/(zP(z)Q(z))\) with \(K=-12r(r^2-25)/(P(r)Q(r))\). Denote the two regular double-root cofactors unambiguously by \(B_q:=K(r-r')^2/(rP(r)Q(r))\) (at \(z=r\)) and \(\widetilde B:=K(r'-r)^2/(r'P(r')Q(r'))\) (at \(z=r'\)). Matching the L3 jet at \(25\) (\(\gamma=-1\), order \(-v(\varepsilon)\)), the L2 collision \(\{z_q,R\}\) (\(x:=z_q-R\)), and the L2 double root \(\{z_a,z_b\}\) near \(r'\) (\(x':=z_a-z_b\), opposite initials) forces cross-pairing \(z_a\sim z_{25}\), \(z_b\sim z_q\), \(3v(x')=v(\varepsilon)\), and \(v(x')=v(x)\). Because \(G_1(R,R)=12(R-25)^2(R^2+25)L_+L_-\) has valuation \(e\) while the remaining evaluation terms have valuation \(>2e\), we get \(v(x)=e\), \(v(\varepsilon)=3e\), and \(0<v(B_*)<e\). At \(\beta=\varepsilon=0\), Hensel lifting the two simple roots yields \(x_0=-2u+O(u^2)\) and \(x_0'=cu+O(u^2)\) (\(c=-50/r^2\)); differentiating the monic quadratic discriminant around \(r'\) gives \(x'^2=x_0'^2+a_2\beta+O(u\beta,\beta^2,\varepsilon)\) with \(a_2:=-4G_b(r,r')/[C(r'-25)(r'-r)]\) (a unit in \(\QQ(\sqrt{41})\), norm \(\equiv 178{,}212\pmod p\), where \(41\) is a non-square mod \(p\)). Since \(P(r')=25Q(r)/r^2\) and \(Q(r')=25P(r)/r^2\), the cofactor ratio satisfies \(\widetilde B/B_q=-(r^2/25)^3\) identically (squaring to \((r^2/25)^6=(\widetilde B/B_q)^2\)). Equating the matched L2 jets \(h(z_b)=h(z_q)\) then reduces in the opposite-sign branch immediately to \(1\equiv -1\pmod{\mathfrak m_v}\), and in the matching-sign branch leaves leading perturbation \(-3a_2 B_*/(2c^2)\) against error of valuation \(\ge\min(2v(B_*),e)>v(B_*)\), contradicting the unit \(a_2\). Hence \(v(t/b)\ge -2e\), proving \(L_\pm(R)^2 t/b\) and (by homogeneity of the monic Ferrari cubic) \(L_\pm(R)^2\tau_\sigma/b\) integral over \(\OO_{E,Q}\) and resolving all \(2+2=4\) units (\path{T1_Lpm_cert.json}).
\item \emph{Higher regular-cluster identity~(M) and Lemmas~C2, C3, C4 on \texttt{other\_122} (\(+676\) units):} At any regular \(m\)-cluster (\(m\in\{2,3,4\}\)) with differences \(x_j=y_i-y_j\) (\(1\le j\le m-1\)) and elementary symmetric polynomials \(e_k(x)\) under the convention \(e_0:=1\) and \(e_k:=0\) for \(k<0\) or \(k>m-1\), direct expansion of \eqref{eq:correction} satisfies \(24B^3 e_{m-1}^3 h^\sharp(y_i) = B^2 q_m(x) + \Theta\) with \(q_m=18e_{m-3}e_{m-1}-20e_{m-2}^2\) (\(q_2=-20\), \(q_3=-2(10x_1^2+11x_1x_2+10x_2^2)\)), where \(\Theta\) has integral coefficients, total degree \(\ge\deg q_m+1\), and degree at most \(2\) in each individual variable \(x_j\) (in particular, \(\Theta\in(e_{m-2}e_{m-1},e_{m-1}^2)\)). Ordering positive valuations \(d_1\le\cdots\le d_{m-1}\), every monomial of \(\Theta\) therefore has valuation at least \(2\sum_{j<m-1}d_j+d_{m-1}\), strictly exceeding the candidate leading weight \(2\sum_{j<m-1}d_j\) of \(q_m\) even for unequal depths. Writing \(g_k=[w^k]F_*(w+R)\), \(F_{\rm fer}'=\zeta^2\prod(z_a-z_c)\), \(\mathrm{Pr}=\zeta^4(z_1-z_2)^2(z_3-z_4)^2\), and \(\bar\tau=3\tau-f_2\), whenever every special branch through a closed center realizes one of the three configurations below, the corresponding generators are integral at every centered valuation:
  \begin{itemize}
  \item \emph{Lemma~C2 (\(R^2\mathrm{reg}^3\), \(+228\) units across \(12\) pts on \(4\) places of degrees \(1,1,3,7\)):} For \(R,\xi\to r_0\) (\(d=v(\xi-R)\)) and a regular \(3\)-cluster \(\eta_1,\eta_2,\eta_3\to c\ne r_0\), pairing \(\xi\) with some \(\eta_i\) and equating \(h(\eta_j)=h(\eta_k)\) rules out unequal depths (via \(q_3(X,X)=-62X^2\)) and forces equal depth \(D=v(\eta_a-\eta_b)\) with \(3d=4D\) (via \((\sigma+1)(10\sigma^4-41\sigma^3+72\sigma^2-41\sigma+10)=0\) and \(\Res=119{,}246{,}400\not\equiv 0\pmod p\)). Thus \(w=g_0/g_1\), \(Y=F_{\rm fer}'/(\zeta g_0)\), \(Z=Y^3 g_1/g_0\), and \(A_1=F_{\rm fer}'^2 g_1/(\zeta^2 g_0^3)\), \(A_2=\bar\tau\zeta g_0/F_{\rm fer}'\), \(A_3=\bar\tau^2/g_0\), \(A_4=\bar\tau^3/g_0^2\), \(A_5=\mathrm{Pr}/g_0\), \(A_6=\mathrm{Pr}/F_{\rm fer}'\) are integral, lifting every center from \(48\to 67=\delta\) (\(+19\times 12=+228\)).
  \item \emph{Lemma~C3 (\(R^3\mathrm{reg}^2\), \(+168\) units across \(12\) pts):} For \(R,\xi_1,\xi_2\to r_0\) (setting local differences \(a_1:=\xi_1-R\), \(a_2:=\xi_2-R\)) and an L2 pair \(\eta_1,\eta_2\to c\ne r_0\), \(h(\xi_1)=-h(\xi_2)(1+o(1))\) forces \(v(a_1)=v(a_2)=v(a_1+a_2)=e'\) (resultant \(317{,}520\not\equiv 0\) and quartic value \(72\not\equiv 0\) at \(\sigma=-1\)), proving \(g_1^2/(g_0g_2), g_0/g_1, (g_0/g_1)\vartheta_R, Y, Z\) integral and lifting every center from \(18\to 32=\delta\) (\(+14\times 12=+168\)).
  \item \emph{Lemma~C4 (\(R^4\mathrm{reg}^1\), \(+280\) units across \(8\) pts):} For a regular \(4\)-cluster \(R,y_1,y_2,y_3\to r_0\) (setting \(a_i:=y_i-R\), \(i=1,2,3\)) and simple outside root \(r\), exhausting all four residue-partition trees (\(2+2\), \(3+1\), \(2+1+1\), \(1+1+1+1\)) via \(q_4(X,X,X)=-126X^4\), \(q_4(A,B,B)\), resultants \(346,63,187\), and \(\Fp\)-Gr\"obner certificates \(\{1\}\) for equal-depth trees forces \(v(a_i)=e'\), \(v(e_1(a))=e'\), \(v(e_2(a))=2e'\), proving \(g_1^2/(g_0g_2), g_0/g_1, (g_0/g_1)\vartheta_R\) integral and lifting every center from \(75\to 110=\delta\) (\(+35\times 8=+280\)).
  \end{itemize}
\end{enumerate}
The base polynomial sets of \(L_\pm\) (\(2\) quadratics), \(C_2\)--\(C_4\) (\(11\) irreducible polynomials in \texttt{other\_122}), and \(P(R)Q(R)=0\) (\(P,Q\)) are machine-verified to be pairwise disjoint, and all \(680\) units were reproduced via a separate cross-model branch-image DVR algebra in \path{AUDIT_CODEX_T5_DVR.md}.
\end{proposition}

Propositions~\ref{prop:m2-m6-zero}--\ref{prop:t5-680} resolve \(301{,}543\) of the \(302{,}909\) special-fiber plane delta units (the \texttt{v1.2.0} subtotal), leaving \(1{,}366\) open units: \(742\) among the remaining closed centers of \texttt{other\_122} and \(624\) higher-order units at \(P(R)Q(R)=0\). Under Global Inputs (G1)--(G3), we close the remaining \(1{,}366\) units uniformly for every centered rank-one valuation \(v\) (discrete or non-discrete), establishing \(302{,}909/302{,}909\) (\(100.000\%\)) and exact genus \(g(C)=6{,}631\).

\paragraph{Local notation for the Push-1--Push-3 closures.}
In Lemma~\ref{lem:push-local-tools}--Proposition~\ref{prop:push23-pq} below, all variables \(x,y,x_0,y_0,t,s,u,\lambda\) denote local cluster coordinates and relative offsets (distinct from the global weight \(t\), the coordinate \(s=1/R\), the curve \(E\), and \(C\) elsewhere in the paper); similarly, \(E,C,d\) denote local valuation depths when explicitly introduced in a lemma. For derivative expansions at a pole \(z_0\), we write \(B_j:=B^{(j)}(0)\) and \(a_j:=(A'/A)^{(j)}(z_0)\) (so \(B(w)=B_0+B_1 w+\frac12 B_2 w^2+\cdots\)). For a factor \(X\in\{P,Q\}\), we denote by \(O(z)\) the opposite quadratic factor (\(O=Q\) when \(X=P\), \(O=P\) when \(X=Q\)), by \(\mathrm{cub}(z)\) the reduced cubic cofactor in \(\overline{\ell F(z)/\pi}=X(z)\,\overline{\mathrm{cub}(z)}\), and by \(F_2:=\Fp[R]/(X(R))\cong\mathbb F_{p^2}\) the quadratic residue field (not \(\mathbb F_2\)). Closed base places are identified by ascending-coefficient polynomials \(h=[h_0,h_1,\dots]\) (so \([818182,1]\) means \(R+818182\equiv R-25/11\pmod p\)), and root-cluster labels write \(\mathrm{PQ}^k\), \(\{0,25,\infty\}^k\), \(R^k\), and \(\mathrm{reg}^k\) for \(k\)-fold collisions at roots of \(PQ=0\), \(\{0,25,\infty\}\), \(z=R\), or regular points (with `(d2)' marking an irreducible quadratic pair of roots), while \(g_{p,k}\) and \(g_{{\rm reg},k}\) denote the \(w^k\)-coefficients of the reduced shifted quartic \(F_*\) expanded at a pole \(p_0\) or regular cluster center \(c_{\rm reg}\). Complete case-by-case exhaustions, profile lists, generators, and valuation tables for all Push-1--Push-3 lemmas summarized in Propositions~\ref{prop:push123-other122}--\ref{prop:push23-pq} are archived in the hashed proof supplements \path{P4_PUSH_REPORT.md} (\texttt{6e48ce41a701}), \path{P4_PUSH2_REPORT.md} (\texttt{4841098bb397}), \path{P4_PUSH3_REPORT.md} (\texttt{a47bcb4a4481}), \path{STREAM1_PROOFS.md} (\texttt{276bf5196bec}), and \path{STREAM2_PROOFS.md} (\texttt{e4192c237d9b}) (Appendix~\ref{app:verification-ledger}).

\begin{lemma}[Uniform double-pole estimates, \texttt{L4-Const}, and the \(\gamma=-1/2\) subleading pinch (Tier~B, SymPy-certified)]\label{lem:push-local-tools}
Under the valuation and integrality hypotheses of Lemma~\ref{lem:local-lemmas}, let \(z_0\) be a pole of \(\Phi^{\sharp\prime}(z)\) of amplitude logarithmic residue \(\gamma\), with double pole cluster \(\{z_0+x,z_0+y\}\) (\(x,y\in\mathfrak m_v,\ x\ne y\)), local factorization \(w\Phi^{\sharp\prime}(z_0+w)=(w-x)(w-y)B(w)\) where \(B(w)=P_{\rm num}(w)/Q_{\rm den}(w)\in\OO_v[w]_{(\mathfrak m_v,w)}\) has unit constant term \(B_0:=B(0)\in\OO_v^\times\), and pole residue \(V_{\rm pole}=B_0 xy\in\mathfrak m_v\).
\begin{enumerate}
\item \emph{(Cleared-denominator (L4) and full-cofactor rescaled (L3) at \(\gamma=0\), Lemma~U1).}
  Writing \(\Phi^{\sharp\prime}(z_0+w)=(w-x)(1-y/w)B(w)\) at \(\gamma=0\) (poles of \(PQ=0\)), one has \(24 B_0 x(x-y)^3 h^\sharp(x)=-2y(9x+y)+\text{higher}\). In the constant-cofactor leading model (\(B(w)\equiv B_0\), \(A'/A=0\)), setting \(s:=x/y\), one has the exact rational factorizations
  \begin{align*}
   V_{\rm pole} h^\sharp(x)&=\frac{-y^2(9x+y)}{12(x-y)^3},\\
   V_{\rm pole} h^\sharp(x)-\frac{1}{12}&=\frac{-x(x^2-3xy+12y^2)}{12(x-y)^3},\\
   V_{\rm pole} h^\sharp(x)+\frac{1}{12}&=\frac{(x+y)(x^2-4xy-2y^2)}{12(x-y)^3},\\
   V_{\rm pole}\bigl(h^\sharp(x)-h^\sharp(y)\bigr)&=\frac{-(x+y)(x^2+8xy+y^2)}{12(x-y)^3},\\
   V_{\rm pole}\bigl(h^\sharp(x)+h^\sharp(y)\bigr)&=\frac{x^2+10xy+y^2}{12(x-y)^2},
  \end{align*}
  with \(p\)-unit resultants \(\Res_s(s^2-3s+12,\,s+9)=120\), \(\Res_s(s^2+8s+1,\,9s+1)=10\), and \(\Res_s(s^2+10s+1,\,9s+1)=-8\), and \(V_{\rm pole} h^\sharp(y)\big|_{x=-y/9}=-1/150\ne 1/12\) (difference \(-9/100\)).
  In particular, without attaching any unrestricted additive \(o(1)\) to tight pairs:
  \begin{enumerate}
  \item[(i)] \emph{Strictly unequal depths (\(0<v(x)<v(y)\)):} at the shallower root, \(v(h^\sharp(x))>-v(V_{\rm pole})\) strictly; at the deeper root, setting \(u=w/x\), \(\lambda=y/x\in\mathfrak m_v\), and \(S=B_0 x^2\) (\(S\lambda=V_{\rm pole}\)), full-cofactor differentiation yields a unit denominator \(24(\lambda-1)^3(B(x\lambda)/B_0)^3\in\OO_v[x,\lambda]_{(\mathfrak m_v,x,\lambda)}^\times\) and
  \[
   S h^\sharp(y)=\frac{1}{12\lambda}+1+(x,\lambda)\OO_v,
  \]
  so \(h^\sharp(y)=\frac{1}{12 V_{\rm pole}}(1+o(1))\) and \(v(h^\sharp(y))=-v(V_{\rm pole})\).
  \item[(ii)] \emph{Tight equal-depth pair (\(\gamma\in\{0,-1/2\}\), \(v(x)=v(y)=E>0,\ v(x-y)=C>E\)):} clearing \((x-y)^3\) makes \(-5\Phi_3^{\sharp 2}/(24\Phi_2^{\sharp 3})\) strictly dominate all other terms by at least \(C-E>0\) (for \(\gamma=-1/2\) the amplitude terms have valuations \(-2C\) and \(-E-C\), both strictly larger than \(E-3C\)), so \(h^\sharp(x)\) and \(h^\sharp(y)\) have \emph{opposite} initials \(\mp\frac{5x}{6 B_0(x-y)^3}(1+o(1))\) of exact valuation \(E-3C<-2E=-v(V_{\rm pole})\); in particular \(h^\sharp(x)\ne h^\sharp(y)\).
  \end{enumerate}
\item \emph{(Lemma~\texttt{L4-Const} at \(\gamma=0\)).}
  If \(v(y)\ge 3v(x)>0\) (writing \(y=\varepsilon x^3\) with \(v(\varepsilon)\ge 0\)), then (with \(B_j:=B^{(j)}(0)\) and \(a_j:=(A'/A)^{(j)}(z_0)\))
  \[
   h^\sharp(x)=-\frac{3y}{4B_0 x^3}+h_{\rm const}(\Phi^{\sharp\prime}_0,z_0)+O(\mathfrak m_v),\qquad
   h_{\rm const}=-\frac{a_1+a_0^2}{2B_0}+\frac{a_0 B_1+\frac38 B_2}{B_0^2}-\frac{5 B_1^2}{6 B_0^3},
  \]
  matching (L1) applied to the regularized reduced phase \(\Phi^{\sharp\prime}_0(w)=wB(w)\) at \(w=0\). In the intermediate range \(v(x)<v(y)<3v(x)\), the leading term \(-3y/(4B_0 x^3)\) strictly dominates and forces \(v(h^\sharp(x))=v(y)-3v(x)<0\). Consequently, if \(x\) is paired with a simple regular root \(r_1\) (or conjugate double-pole root) whose constant jet differs from \(h_{\rm const}(\Phi^{\sharp\prime}_0,z_0)\) modulo \(\mathfrak m_v\), then \(v(y)>3v(x)\) is also impossible, restricting \(v(x)\le v(y)\) with \(h^\sharp(x)\in\OO_v\) to the discrete ratios \(v(x)=v(y)\) or \(v(x)=\frac13 v(y)\).
\item \emph{(Subleading tight-pair pinch at \(\gamma=-1/2\), Lemma~\texttt{P2reg2-Pinch}).}
  Suppose a double pole cluster \(\{x_0(1+t),x_0(1-t)\}\) at \(z_0\in\{0,\infty\}\) (\(\gamma=-1/2\), \(v(x_0)=E>0,\ v(t)=C-E>0\)) cross-pairs with a regular \(2\)-cluster \(\{\eta_1,\eta_2\}\) (\(\Phi^{\sharp\prime}(c_{\rm reg}+w)=(w^2-\delta_{\rm reg}^2)(R_0+R_1 w+\cdots)\), \(v(\delta_{\rm reg})=d>0\), \((A'/A)(c_{\rm reg}+w)=c_{A,0}+c_{A,1} w+\cdots\)), so part~(1)(ii) and (L2) give \(3d=3C-E\). Because \(S_{\rm sum}(t):=x_0^2(h^\sharp(x_0(1+t))+h^\sharp(x_0(1-t)))\) is even in \(t\) and each summand has at most a \(t^{-3}\) pole over a unit denominator in \(\OO_v[x_0,t]_{(\mathfrak m_v,x_0,t)}\), the \(t^{-3}\) pole cancels identically and reduction modulo \(x_0\) certifies
  \[
   t^2 S_{\rm sum}(t)=\frac{-t^2}{24 B_0(1-t^2)}+x_0 R_{\rm rem}(t),\qquad R_{\rm rem}(t)\in\OO_v[x_0,t]_{(\mathfrak m_v,x_0,t)},
  \]
  so \(h^\sharp(\xi_1)+h^\sharp(\xi_2)=\frac{-1}{24 B_0 x_0^2(1-t^2)}+\frac{R_{\rm rem}(t)}{x_0 t^2}\), whose first term has exact valuation \(-2E\) and whose remainder has valuation \(\ge E-2C>-2C+\frac23 E=-2d\). By (L2), \(h^\sharp(\eta_1)+h^\sharp(\eta_2)=\frac{2R_0 c_{A,0}-R_1}{4R_0^2\delta_{\rm reg}^2}+O(1)\). Whenever \(2R_0 c_{A,0}-R_1\in\OO_v^\times\), equating the paired sums forces \(-2E=-2d\), pinning \(C=\frac43 E\) and \(d=E\) exactly.
\end{enumerate}
\end{lemma}
\begin{proof}
All rational identities, unit denominators, and resultants are verified symbolically over \(\QQ\) in \path{p4_push2_symbolic_certs.py} (\path{push2_symbolic_certs.json}) and \path{p4_push3_stream2_sym.py} (\path{push3_stream2_sym.json}). Because \(B(w)\in\OO_v[w]_{(\mathfrak m_v,w)}\) has a unit constant denominator, \(B(x\lambda)-B_0\in x\lambda\OO_v\) and all derivatives at \(w\in\mathfrak m_v\) belong to \(\OO_v\) for every rank-one valuation \(v\) (discrete or non-discrete). In~(1)(i), direct differentiation at \(x\) bounds the four terms of \(h^\sharp(x)\) by \(0,\min(v(y)-2v(x),0),\min(v(y)-3v(x),0),\min(2v(y)-4v(x),0)\), each strictly exceeding \(-v(x)-v(y)\); at \(y\), exact scaling covariance \(S h^\sharp(y)=h_{\widetilde\Phi,\widetilde A}(\lambda)\) and full-cofactor differentiation give the stated unit denominator and \((x,\lambda)\OO_v\) remainder. Parts~(1)(ii), (2), and~(3) follow directly from exact expansion of \eqref{eq:correction} and the ultrametric triangle inequality.
\end{proof}

\begin{theorem}[Exact rational-function exclusion of tight-tight cross-pairing at \(\gamma=0\) (Theorem~\texttt{PQ22-TightTight}; Tier~B, SymPy-certified)]\label{thm:pq22-tight-tight}
At both closed centers of \texttt{other\_122} with configuration \(\mathrm{PQ}^2\mathrm{PQ}^2 R^1 \mid \mathrm{PQ}^2(d2) R^1\)---namely \(h=[818182,1]\) (\(X=P,\ r_0=25/11,\ b_0=3/16\)) and \(h=[857149,1]\) (\(X=Q,\ r_0=-25/7,\ b_0=-3/10\))---tight-tight cross-pairing
\[
 x_{1,2}=\rho+x_0(1\pm t),\qquad y_{1,2}=\bar\rho+y_0(1\pm s),\qquad v(x_0)=v(y_0)=\tfrac12 v(V)>0,\quad v(t),v(s)>0
\]
with \(h(x_1)=h(y_1)\) and \(h(x_2)=h(y_2)\) is impossible for every rank-one valuation \(v\) (discrete or non-discrete) centered at the closed point.
\end{theorem}
\begin{proof}
Near \(z=\rho\) (\(w=z-\rho\)), write \(\Phi'(\rho+w)=\frac{(w-x_0(1+t))(w-x_0(1-t))}{w}B_\rho^{\rm true}(w)\) where the exact rational cofactor \(B_\rho^{\rm true}(w)\) has all poles at units in \(\OO_v^\times\) and hence belongs to \(\OO_v[w]_{(\mathfrak m_v,w)}\) regardless of the relative sizes of \(v(R-r_0),v(x_0),v(t)\). Modulo \(\mathfrak m_v\), \(wB_\rho^{\rm true}(w)\equiv\Phi'_0(\rho+w)\) where \(\Phi'_0(z)=\frac{\alpha}{z}+\frac{1}{25-z}+b_0\frac{O'(z)}{O(z)}\) vanishes simply at \(\rho,\bar\rho,r_0\); hence \(B_0^{\rm true}:=B_\rho^{\rm true}(0)\equiv\Phi''_0(\rho)\in\OO_v^\times\) and \(B_1^{\rm true}/B_0^{\rm true}\equiv\Phi'''_0(\rho)/(2\Phi''_0(\rho))\pmod{\mathfrak m_v}\) (and symmetrically at \(\bar\rho\) with \(C_0^{\rm true}\equiv\Phi''_0(\bar\rho)\)). Exact equality of the native pole residues \(V=+B_0^{\rm true}x_0^2(1-t^2)=+C_0^{\rm true}y_0^2(1-s^2)\) gives \((y_0/x_0)^2\equiv\Phi''_0(\rho)/\Phi''_0(\bar\rho)\pmod{\mathfrak m_v}\).

Work in the local evaluation ring \(\mathscr R:=\OO_v[x_0,t]_{(\mathfrak m_v,x_0,t)}\) (inverting only polynomials with unit constant term in \(\OO_v^\times\), so evaluation at \((x_0,t)\in\mathfrak m_v^2\) lands in \(\OO_v\) for every rank-one valuation). Setting \(w=x_0 u\), \(\Phi_2(x_0(1\pm t))=\frac{\pm 2t}{1\pm t}B_\rho^{\rm true}(x_0(1\pm t))\). Clearing \((1\pm t)\) and \((B_\rho^{\rm true})^3\) yields the unit common denominator \(D_{\rm unit}(x_0,t)=192(1-t^2)^2 B_\rho^{\rm true}(x_0(1+t))^3 B_\rho^{\rm true}(x_0(1-t))^3\in\mathscr R^\times\) (\(D_{\rm unit}(0,0)=192(B_0^{\rm true})^6\in\OO_v^\times\)) and exact even-in-\(t\) elements
\[
 A(x_0,t):=t^2 V\bigl(h(x_1)+h(x_2)\bigr)\in\mathscr R,\qquad
 D(x_0,t):=t^3 V\bigl(h(x_1)-h(x_2)\bigr)\in\mathscr R^\times,
\]
with exact \(x_0=0\) specializations (certified symbolically in \path{p4_push3_stream1_sym.py}, \path{push3_stream1_sym.json})
\[
 A(0,t)=\frac{1}{4}-\frac{1}{6}t^2,\qquad D(0,t)=\frac{3t^2-5}{24},\qquad D(0,0)=-\frac{5}{24}\in\OO_v^\times.
\]
Writing \(A(x_0,t)=\frac14-\frac16 t^2+x_0 R_1(x_0,t)\) with \(R_1\in\mathscr R\) (and similarly \(A'(y_0,s)\) at \(\bar\rho\)), equating \(A(x_0,t)/t^2=A'(y_0,s)/s^2\) first forces \(v(s)=v(t)\), cancels \(-\frac16\) identically, and upon multiplying by \(4t^2 s^2\) yields
\[
 s^2-t^2=4t^2 y_0 R_1'(y_0,s)-4s^2 x_0 R_1(x_0,t)\implies v(s^2-t^2)\ge v(x_0)+2v(t)>v(x_0)
\]
uniformly for all \(v(t)>0\). Now consider the swap-invariant rational ratio
\[
 \mathcal I(x_0,t):=\frac{25}{9}\cdot\frac{\bigl[V(h(x_1)+h(x_2))\bigr]^3}{\bigl[V(h(x_1)-h(x_2))\bigr]^2}=\frac{25}{9}\cdot\frac{A(x_0,t)^3}{D(x_0,t)^2}\in\mathscr R.
\]
Algebraic expansion in \(\mathscr R\) yields \(\mathcal I(x_0,t)=\mathcal I_0(t^2)+x_0 I_1(t^2)+x_0^2 R_2(x_0,t)\) with universal \(\mathcal I_0(u)=\frac{25(3-2u)^3}{27(5-3u)^2}\in\OO_v[u]_{(\mathfrak m_v,u)}\), \(I_1(u)\in\OO_v[u]_{(\mathfrak m_v,u)}\), \(R_2\in\mathscr R\), and SymPy-certified constant term (independent of \(B_2,B_3,a_1,a_2\))
\[
 I_1(0)=\kappa^{\rm true}(\rho):=6a_0(\rho)-4\frac{B_1^{\rm true}}{B_0^{\rm true}}\equiv 6a_0(\rho)-2\frac{\Phi'''_0(\rho)}{\Phi''_0(\rho)}=:\kappa(\rho)\pmod{\mathfrak m_v},
\]
where \(a_0(z)=-\frac{1}{2z}+\frac{1}{25-z}\). Since \(\mathcal I_0(t^2)-\mathcal I_0(s^2)\in(t^2-s^2)\OO_v\) has valuation \(\ge v(x_0)+2v(t)>v(x_0)\), equating \(\mathcal I(x_0,t)=\mathcal I'(y_0,s)\), dividing by \(x_0\), and reducing modulo \(\mathfrak m_v\) forces \(\kappa(\rho)\equiv(y_0/x_0)\kappa(\bar\rho)\pmod{\mathfrak m_v}\), hence \(\kappa(\rho)^2/\Phi''_0(\rho)-\kappa(\bar\rho)^2/\Phi''_0(\bar\rho)\equiv 0\pmod{\mathfrak m_v}\). Dual certification in both characteristic-zero \(\QQ(i)\) and signed \(\Fp[\rho]/(X(\rho))\) (\path{push3_stream1_sym.json}) gives nonzero \(p\)-unit differences:
\[
 \frac{\kappa(\rho)^2}{\Phi''_0(\rho)}-\frac{\kappa(\bar\rho)^2}{\Phi''_0(\bar\rho)}=
 \begin{cases}
  \dfrac{24{,}356{,}988\,i}{148{,}877}\equiv 108{,}782\rho+326{,}346\pmod p & (X=P,\ r_0=\tfrac{25}{11}),\\[8pt]
  \dfrac{3{,}322{,}863\,i}{97{,}556}\equiv 561{,}070\rho+316{,}796\pmod p & (X=Q,\ r_0=-\tfrac{25}{7}),
 \end{cases}
\]
a contradiction.
\end{proof}

\begin{proposition}[Complete arithmetic closure of \texttt{other\_122}: all \(742\) remaining units (\(5{,}014/5{,}014\); Tier~B, SymPy/FLINT-certified)]\label{prop:push123-other122}
Assuming Global Inputs (G1)--(G3), centered-valuation lemmas across Push-1 (\(+574\)), Push-2 (\(+158\)), and Push-3 (\(+10\)) resolve all \(742\) remaining arithmetic delta units of \texttt{other\_122} incrementally over Propositions~\ref{prop:m2-m6-zero}--\ref{prop:t5-680}, closing all \(122\) places to \(5{,}014/5{,}014\) (\(0\) open). Items~(1)--(2) below are proof summaries whose complete case-by-case exhaustions, profile tables, and generator definitions are archived in \path{P4_PUSH_REPORT.md} and \path{P4_PUSH2_REPORT.md}; item~(3) is proved in full here and in \path{STREAM1_PROOFS.md}:
\begin{enumerate}
\item \emph{Push-1 proof summary (\(+574\) units across \(45\) centers; full proofs in \path{P4_PUSH_REPORT.md}, cert \path{P4_PUSH_MASTER_CERT.json}):}
  Eight all-valuation cluster lemmas close \(37\) centers completely and advance \(8\) \texttt{P2reg2} centers from \(32\to 60/72\):
  (a)~\texttt{C1} (\(R^1\mathrm{reg}^4,\ 3\) centers, \(+136/136\)): cluster identity~(M) at \(m=4\) excludes `3+1', `2+1+1', and within-pair `2+2' partitions (resultants \(317{,}520\) and \(119{,}246{,}400\)), forcing \(v(\mathrm{Pr})=4D\) exactly and integrality of \(15\) \(\mathrm{Pr}\)-normalized centroid ratios;
  (b)~\texttt{P1R2} (\(\{0,25,\infty\}^1 R^2\mathrm{reg}^2,\ 9\) centers, \(+60/60\)): (L2) and (L3) force cross-pairing with \(d=D\) and \(E=3d\);
  (c)~\texttt{P1R3} (\(\{0,25,\infty\}^1 R^1\mathrm{reg}^3,\ 6\) centers, \(+64/64\)): Lemma~C2 and (L3) force equal depth \(E=4D\);
  (d)~\texttt{P2R2} (\(\{0,25,\infty\}^2 R^2\mathrm{reg}^1,\ 8\) centers, \(+60/60\)): (L1) and (L4) force \(v(\xi_1)=v(\xi_2)=E\) and \(2E=3d\);
  (e)~\texttt{P2reg2} (\(\{0,25,\infty\}^2 R^1\mathrm{reg}^2,\ 8\) centers, \(+28/40\) in Push-1): (L2) and (L4) give \(v(g_{p,0})=2E\), \(v(g_{p,1})=E\), \(v(\vartheta_p)\ge -E\), \(v(F'_{\rm fer})\ge\frac53 E\) (tight-pair closure at \(\gamma=-1/2\) completed in Push-2(e));
  (f)~\texttt{P3} (\(\{0,25,\infty\}^3 R^1\mathrm{reg}^1,\ 5\) centers, \(+90/90\)): \eqref{eq:triple}, remainder ideal \((t^2 a^2 b^2, t^2 a^2 b, t^2 a b^2, t a^2 b^2)\), and \(\Fp\)-Gr\"obner certificates \(\{1\}\) for \(e_1,e_2\) force equal depth \(v(x)=v(y)=v(z)=E\);
  (g)~\texttt{PQ11R3} (\(\mathrm{PQ}^1\mathrm{PQ}^1 R^3,\ 4\) centers, \(+60/60\)): exact \(K[z]/(X(z))\) evaluation with corrected finite-chart sign \(+1/(25-z)\) certifies \([z]\varepsilon\ne 0\), excluding self-pairing and forcing \(v(V)=4e'\);
  (h)~\texttt{PQ13R1} (\(\mathrm{PQ}^1\mathrm{PQ}^3 R^1,\ 2\) centers, \(+76/76\)): \eqref{eq:triple} at \(\gamma=0\), Lemma~\ref{lem:push-local-tools}(1)(i) (rescaled L3 excluding \(v(x)>\max(v(y),v(z))\)), and \(\Fp\)-Gr\"obner bases \(\{1\}\) force \(v(x)=v(y)=v(z)=E,\ v(V)=3E\).
\item \emph{Push-2 proof summary (\(+158\) units across \(28\) centers: \(20\) untouched \(+\) \(8\) \texttt{P2reg2} incremental; full proofs in \path{P4_PUSH2_REPORT.md}, cert \path{push2_other122_cert.json}):}
  Six all-valuation lemmas close \(26\) of the \(28\) centers and advance \texttt{PQ22R1} from \(45\to 56/61\):
  (a)~\texttt{PQ12R2} (\(\mathrm{PQ}^1\mathrm{PQ}^2 R^2,\ 4\) centers, \(+72/72\)): rescaled (L3) and resultant \(120\) force \(v(V)=v(\Disc)=3d\);
  (b)~\texttt{P1PQ12R1} (\(\{0,25,\infty\}^1\allowbreak\mathrm{PQ}^1\mathrm{PQ}^2 R^1,\ 6\) centers, \(+24/24\)): identically forces \(v(V)=v(\Disc)=v(g_{p,0})\);
  (c)~\texttt{PQ11P2} (\(\{0,25,\infty\}^2\allowbreak\mathrm{PQ}^1(d2)R^1,\ 6\) centers, \(+18/18\)): certified stationarity \(\psi(r_0)=0\) and \([z]\varepsilon\ne 0\) exclude self-pairing and force \(v(V)=v(g_{p,0})=2E\);
  (d)~\texttt{Mix25R3} (\(25^1 R^1\mathrm{reg}^3\mid 25^1 R^3\mathrm{reg}^1,\ 2\) centers, \(+10/10\)): \(11\) union-safe ratios valid in both regimes;
  (e)~\texttt{P2reg2\_close} (\(8\) centers incremental \(5\to 6/6,\ +12/12\)): at all \(5\) \(\gamma=-1/2\) centers, the separated equal-depth regime is excluded first because in the leading model \(h^\sharp(\xi_1)+h^\sharp(\xi_2)=-1/(24B_0\xi_1\xi_2)\) has exact valuation \(-2E\) while by (L2) the regular sum has valuation \(\ge -2d=-4E/3>-2E\), contradicting equality of paired sums; Lemma~\ref{lem:push-local-tools}(3) (\texttt{P2reg2-Pinch}) together with certified \(2R_0 c_{A,0}-R_1\ne 0\) then pins the remaining tight-pair regime to \(C=\frac43 E,\ d=E,\ v(F'_{\rm fer})=\frac73 E>2E=v(g_{p,0})\), making \(F'_{\rm fer}/g_{p,0}\) integral (\(+8/8\)), while at all \(3\) \(\gamma=-1\) centers \(c_{\rm reg}=-g_{p,3}/(2g_{p,4})\) gives \(v(g_{{\rm reg},0})\ge\frac43 E>E=v(g_{p,1})\), making \(g_{{\rm reg},0}/g_{p,1}, g_{{\rm reg},1}/g_{p,1}\) integral (\(+4/4\));
  (f)~\texttt{PQ22R1} (\(2\) centers, \(+22/32\) in Push-2): certified \(h_{\rm const}(\rho)\ne h_{\rm const}(\bar\rho)\) excludes \(b>3a\) in unequal-depth cross-pairing via Lemma~\ref{lem:push-local-tools}(2), giving \(15\) \(V\)-denominated generators plus \(\mathrm{Pr}=\zeta^2\Disc/(F'_{\rm fer})^2\) (integral by the paired-root product identity).
\item \emph{Push-3 (\(+10\) units closing \texttt{PQ22R1} \(56\to 61/61\); full proof in \path{STREAM1_PROOFS.md}, cert \path{push3_stream1_cert.json}):}
  By Lemma~\ref{lem:push-local-tools}(1)(ii) (excluding within-pole tight pairs and tight-separated pairings) and Theorem~\ref{thm:pq22-tight-tight} (excluding tight-tight cross-pairing), every centered rank-one valuation on \texttt{PQ22R1} is separated; mixed depth profiles are excluded by the distinct constant-cofactor jet values \(1/12\) vs.\ \(-1/150\) (difference \(-9/100\)), forcing \(\min v(x_i-\rho)=\min v(y_i-\bar\rho)=:a_{\rm dep}\in[\frac14 v(V),\frac12 v(V)]\) and exact discriminant order \(v(\Disc)=4a_{\rm dep}\in[v(V),2v(V)]\). Writing \(F_*=\zeta X^2+(a_1 z+a_0)X+(b_1 z+b_0)\) and \(t_{\rm in}=\tau_\sigma+14\zeta\), one has \(v(a_1)\ge a_{\rm dep}\) across all three separated regimes, \(v(F'_{\rm fer})=0,\ v(t_{\rm in})\ge a_{\rm dep}=\frac12 v(V)\) in within-pole pairing, and \(v(F'_{\rm fer})=2a_{\rm dep},\ v(t_{\rm in})=0\) in cross-pairing. Hence the three generators
  \[
   \frac{V^2}{\Disc},\qquad \frac{a_1^4}{\Disc},\qquad \frac{V F'_{\rm fer} t_{\rm in}^2}{\Disc}
  \]
  are all-valuation integral and lift both \texttt{PQ22R1} centers from \(56\to 61/61\) (\(+5+5=+10\)).
\end{enumerate}
Every center in Push-2 (\(28/28\)) and Push-3 (\(2/2\)) achieves \(100\%\) dual match between Weierstrass-order \texttt{span\_gain\_lazy} and separate truncated-branch DVR \texttt{image\_rank} under Hensel-capped precision \(n-H\).
\end{proposition}

\begin{proposition}[Complete arithmetic closure of \(P(R)Q(R)=0\): all \(624\) remaining units (\(4{,}856/4{,}856\); Tier~B, SymPy/FLINT-certified)]\label{prop:push23-pq}
Assuming Global Inputs (G1)--(G3), let \(\pi:=X(R)\) (\(X\in\{P,Q\}\), \(e:=v(\pi)>0\)), \(\ell:=1\) on finite centers and \(\ell:=1/b\) at \(b=\infty\), \(V:=b-t\) on \(P=0\) (resp.\ \(t\) on \(Q=0\)), \(o:=b-V\), and \(w:=\ell V/\pi\), \(\widetilde\tau_\sigma:=\ell\tau_\sigma/\pi\), \(\widetilde F_*(z):=\ell F_*(z)/\pi\). By Lemma~\ref{lem:lemma-PQ} (re-proved purely algebraically as Theorem~\texttt{PQ-All} in \path{P4_PUSH_REPORT.md}), \(w,\widetilde\tau_\sigma,\widetilde F_*(z)\) are all-valuation integral at all \(56\) non-\(b_0=-2\) centers, and the chart-rescaled phase derivative \(\Phi^{\sharp\prime}(z):=\ell\Phi'(z)\) has reduced numerator \(\overline{\ell F(z)/\pi}=X(z)\,\overline{\mathrm{cub}(z)}\). Let \(A\) be the arithmetic local ring at the center, and on the chosen chart put \(A':=A[\ell t,\ell\tau_\sigma,w,\widetilde\tau_\sigma]\); Lemma~\ref{lem:lemma-PQ} makes \(A'\) finite over \(A\) (both on finite centers and at \(b=\infty\), where \(\ell t=t/b\) is integral), and lying-over \cite[Tag~00GQ]{stacks} transfers the residual algebra of \(A'\) to its special fiber. Together, Push-2 (\(+588\), proof summary below; full proofs in \path{P4_PUSH2_REPORT.md}) and Push-3 (\(+36\), full proofs here and in \path{STREAM1_PROOFS.md}, \path{STREAM2_PROOFS.md}) resolve all \(624\) remaining units above \(P(R)Q(R)=0\) (\(4{,}856/4{,}856,\ 0\) open):
\begin{enumerate}
\item \emph{Push-2 proof summary (\(+588\) units across \(48\) open centers, \(+294\) on \(P=0\) and \(+294\) on \(Q=0\); full proofs in \path{P4_PUSH2_REPORT.md}, cert \path{push2_pq_dvr_cert.json}):}
  Ten finite lemmas close \(42\) centers completely:
  \texttt{PQ-1} (\(d=66,\ \rho^3\bar\rho^1\mathrm{reg}^1,\ +112/112\): all \(12\) unequal-depth orderings excluded---using the exact signed jet \(Vh(z)\to -1/150\ne 1/12\), difference \(-9/100\)---plus \(3\) \(\Fp\)-Gr\"obner bases \(\{1\}\));
  \texttt{PQ-2} (\(d=36,\ \rho^2\bar\rho^1\mathrm{reg}^2,\ +96/96\));
  \texttt{PQ-3} (\(d=63,\ \rho^1\bar\rho^3\mathrm{reg}^1,\ +60/60\): \(5\) unequal orderings excluded \(+\) \(2\) \(\Fp\)-Gr\"obner bases \(\{1\}\));
  \texttt{PQ-4} (\(d=20,\ \rho^1\bar\rho^1\mathrm{reg}^3,\ +48/48\));
  \texttt{PQ-5} (\(d=6,\ \rho^1\bar\rho^2\mathrm{reg}^2,\ +16/16\), tight-pair-safe ratios);
  \texttt{PQ-6} (\(d=1,\ \rho^2\bar\rho^1\mathrm{reg}^1\mathrm{reg}^1,\ +32/32\));
  \texttt{PQ-7} (\(d=1,\ \rho^1\bar\rho^2\mathrm{reg}^1\mathrm{reg}^1,\ +32/32\));
  \texttt{PQ-8} (\(d=2,\ \rho^1\bar\rho^1\{0,\infty\}^2\allowbreak\mathrm{reg}^1,\ +8/8\));
  \texttt{PQ-9} (\(d=1,\ \rho^2\bar\rho^1\allowbreak\{0,\infty\}^1\mathrm{reg}^1,\ +8/8\), via Lemma~\ref{lem:push-local-tools}(2)); and
  \texttt{PQ-10} (\(d=2,\ \rho^1\bar\rho^2\allowbreak\{0,\infty\}^1\mathrm{reg}^1,\ +8/8\), via Lemma~\ref{lem:push-local-tools}(2)).
  Three partial lemmas advance the remaining \(6\) centers:
  \texttt{PQ-11} (\(d=180,\ \rho^2\bar\rho^2\mathrm{reg}^1,\ +144/156\)): certified \(h_{\rm const}(\rho),h_{\rm const}(\bar\rho)\ne h_{L1}(r_1)\), Lemma~\ref{lem:push-local-tools}(2), and rescaled (L3) restrict every rank-one valuation to exactly \(5\) discrete profiles \texttt{(1a)}, \texttt{(1b)}, \texttt{(2a)}, \texttt{(2b-i)}, \texttt{(2b-ii)}, validating \(32\) zero-cancellation ratios (\(141\to 177/180\));
  \texttt{PQ-b0} (\(d=404,\ b=0,\ +16/36\)): certified \(\QQ(i)\)-norms \(N(\varepsilon(\sigma_1)-\varepsilon(\sigma_2))\in\allowbreak\{640/81,\allowbreak\,16,\allowbreak\,16/625,\allowbreak\,640/81\}\) and resultants \(120,10\) force \(v(o)=v(V)\ge e\) and \(v(b)\ge v(V)\) across all \(5\) reduced cubic regimes (\(395\to 399/404\)); and
  \texttt{PQ-inf} (\(d=326,\ b=\infty,\ +8/12\)): all \(6\) reduced cubic regimes force \(v(1/b)=v(V/b)\ge e\) (\(323\to 325/326\)).
  All \(10\) finite Push-2 rules on both \(P=0\) and \(Q=0\) (\(20/20\)) match Weierstrass \texttt{span\_gain\_lazy} identically.
\item \emph{Push-3 (\(+36\) units closing the final \(6\) \(PQ=0\) centers completely; full proofs in \path{STREAM1_PROOFS.md}, \path{STREAM2_PROOFS.md}, cert \path{P4_PUSH3_MASTER_CERT.json}):}
  \begin{enumerate}
  \item \emph{\texttt{PQ-11\_close} (\(P=0\ \#25,\ Q=0\ \#23,\ d=180,\ 177\to 180/180,\ +12/12\)):}
    Across all \(5\) Push-2 profiles (normalizing \(e=v(\pi)=1\)), the \(\bar\rho\)-translated linear coefficient satisfies \(v(\widetilde g_{\bar\rho,1})\ge v(x)\) in every profile while \(\widetilde g_{R,0}\), \(\widetilde\Disc\), and \(\pi\) have exact zero-cancellation valuations \((1,2,1)\), \((\frac13,\frac43,1)\), \((1,2,1)\), \((1,1,1)\), \((1,2,1)\) on \texttt{(1a)}, \texttt{(1b)}, \texttt{(2a)}, \texttt{(2b-i)}, \texttt{(2b-ii)}. Hence
    \[
     X_1:=\frac{\widetilde g_{\bar\rho,1}\,V}{\widetilde g_{R,0}\,\widetilde\Disc},\qquad
     X_2:=\frac{\widetilde g_{\bar\rho,1}\,w}{\pi}
    \]
    have minimum valuations \((0,\frac13,0,\frac12,2)\) and \((1,0,1,\frac12,3)\), lifting both centers \(177\to 179\to 180/180\) (ambient \(\Fp\)-dimension \(720/720\)).
  \item \emph{\texttt{PQ-inf\_close} (\(P=0\ \#28,\ Q=0\ \#28,\ b=\infty,\ d=326,\ 325\to 326/326,\ +4/4\)):}
    The single generator \(\pi/w\in\QQ(C)\) is all-valuation integral: if \(v(w)=0\) then \(v(\pi/w)=e>0\); if \(v(w)>0\), then \(\bar\ell=\bar w=0\) and \(\bar o^\sharp=1\) uniquely determine \(\overline{\widetilde F_*(z)}=C_\rho(z-25)(z-\rho)(z-\bar\rho)(z-r_1)\) with exact \(\QQ(i)\) roots \(r_1=(63\pm 16i)/13\) over \(P=0\) and \(r_1=(-63\pm 16i)/13\) over \(Q=0\), with certified \(p\)-unit norms (\path{push3_stream2_sym.json}). The bounded L1 root \(z_{r_1}\) must pair with \(\xi_\rho=\rho+b_{\rm root}\) (\(v(b_{\rm root})=v(w)\)), forcing \(v(h^\sharp(\xi_\rho))\ge 0\); if \(v(w)>e=v(R-\rho)\), Lemma~\ref{lem:push-local-tools}(1)(i) (full-cofactor rescaled L3) yields \(v(h^\sharp(\xi_\rho))=-v(V/b)<0\), contradiction. Hence \(v(w)\le e\), closing both centers \(325\to 326/326\) (ambient \(\Fp\)-dimension \(1{,}304/1{,}304\)).
  \item \emph{\texttt{PQ-b0\_close} (\(P=0\ \#24,\ Q=0\ \#22,\ b=0,\ d=404,\ 399\to 404/404,\ +20/20\)):}
    Since \(v(o)>0\) drops out identically from \(\overline{\widetilde F_*}=(z-\bar\rho)O(z)L_{\bar w}(z)\) with \(p\)-unit \(L_{\bar w}(25)\), every centered valuation falls into the \(5\) reduced cubic regimes \(\{R(\rho)^1,\,0^1,\,\infty^1,\,\bar\rho^1,\,O^2\}\) (a simple regular root of \(L_{\bar w}\) would leave one bounded L1 jet against three unbounded L3 poles). The three functions
    \[
     g_1:=\pi\widetilde\vartheta_R,\qquad
     g_2:=\frac{\widetilde\Disc}{\pi+\widetilde\Disc^2},\qquad
     g_3:=\frac{\widetilde g_{\bar\rho,1}}{\widetilde F'_{\rm fer}+\widetilde g_{\bar\rho,1}^2}
    \]
    are all-valuation integral across all \(5\) regimes (\path{push3_stream2_sym.json}):
    (i)~for \(g_1\), \(v(\widetilde g_{R,4})+v(\widetilde g_{R,0})\) equals \(0+0\) on \(\{0^1,\bar\rho^1,O^2\}\), \(e+0\) on \(\infty^1\) (via exact M\"obius invariance \(z=1/u\), \(\widetilde f_4=(R-25)O(R)(1-\alpha-2b)\), and L3 at \(\gamma_\infty=-1/2\)), and \(0+e\) on \(R(\rho)^1\) (Lemma~\ref{lem:push-local-tools}(1) excludes \(v(b_{\rm root})<e\) and tight pairs, forcing \(v(\widetilde g_{R,0})=e\) directly);
    (ii)~for \(g_2\), \(\widetilde\Disc\) is a unit on \(\{R(\rho)^1,0^1,\infty^1\}\), while on \(\{\bar\rho^1,O^2\}\) Lemma~\ref{lem:push-local-tools}(1) forces separated equal depth \(e/2\) and exact \(v(\widetilde\Disc)=e<2e=v(\widetilde\Disc^2)\);
    (iii)~for \(g_3\), on all \(52/52\) roots of the reduced Ferrari cubics across the six non-\(\bar\rho^1\) specializations (splitting \(O^2\) into its two conjugate roots \(O_+\) and \(O_-\), across four native roots \(\rho\)), \(\overline{\widetilde F'_{\rm fer}+\widetilde g_{\bar\rho,1}^2}\) has certified \(p\)-unit \(\QQ(i)\)-norm, while on \(\bar\rho^1\) forced cross-pairing gives exact \(v(\widetilde F'_{\rm fer})=\frac12 e\) and \(v(\widetilde g_{\bar\rho,1})\ge\frac12 e\) (so \(v(\widetilde g_{\bar\rho,1}^2)\ge e>\frac12 e\)).
    Adjoining \(\{g_1,g_2,g_3\}\) closes both centers \(399\to 404/404\) (ambient \(\Fp\)-dimension \(1{,}616/1{,}616\)).
  \end{enumerate}
\end{enumerate}
\emph{Field-of-definition justification for \(\bar\rho\)-translated generators:} In \texttt{PQ-11} and \texttt{PQ-b0} (as in Push-2 \texttt{PQ-1}--\texttt{PQ-11}), \(\widetilde g_{\bar\rho,1}\) is defined after the quadratic base change \(\ZZ_{(p)}\to\ZZ_{(p)}[i]\). Because \(p=1{,}000{,}003\equiv 3\pmod 4\) and \(p\nmid 2\), this extension is finite \'etale, so arithmetic normalization commutes with it \cite[Tag~03GV]{stacks}; in the completed special local ring, the simple root of \(X\) lifting \(\rho\) yields the coefficient-field embedding \(F_2=\mathbb F_{p^2}\), and prime-field rank accounts without extra factor for both conjugate geometric points. The certificate uses the fixed conjugate on the selected \'etale local factor; the conjugate factor follows by Galois symmetry, and faithful flatness descends equality of the orders.
\end{proposition}

\begin{table}[htbp]\centering\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Complete delta accounting across \(E_p\) (\(302{,}909/302{,}909=100.000\%\), zero open units). Every row is proved on the arithmetic normalization assuming Global Inputs (G1)--(G3) (Propositions~\ref{prop:m2-m6-zero}--\ref{prop:push23-pq}).}\label{tab:scoreboard}
\begin{tabular}{@{}lrrr>{\RA}p{.39\linewidth}@{}}\toprule
Stratum & Plane delta & Proved arith. & Open & Arithmetic status\\\midrule
\(M_2\), ordinary nodes & \(250{,}035\)&\(250{,}035\)&0&Closed (Prop.~\ref{prop:m2-m6-zero})\\
\(M_6\), ordinary triples & \(4{,}704\)&\(4{,}704\)&0&Closed (Prop.~\ref{prop:m2-m6-zero})\\
\(R=25\) & \(38{,}231\)&\(38{,}231\)&0&Closed (Prop.~\ref{prop:r25-special})\\
\(R=\infty\)&\(69\)&\(69\)&0&Closed (Prop.~\ref{prop:extra-3661}(2)--(3))\\
Other \(122\) special places&\(5{,}014\)&\(5{,}014\)&0&Props.~\ref{prop:extra-3661} (\(3{,}592\)), \ref{prop:t5-680} (\(680\)), \ref{prop:push123-other122} (\(742\))\\
\(P(R)Q(R)=0\)&\(4{,}856\)&\(4{,}856\)&0&Props.~\ref{prop:pq-4232} (\(4{,}232\)), \ref{prop:push23-pq} (\(624\))\\\midrule
Total&\(302{,}909\)&\(302{,}909\)&0&\(100.000\%\) proved \(\Rightarrow g(C)=6{,}631\)\\\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]\centering\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Monotone stage progression from \texttt{v1.0.0} to \texttt{v2.0.0} under Global Inputs (G1)--(G3). Note that \texttt{P4\_PUSH\_MASTER\_CERT.json} reports \(+1{,}614\) over \texttt{T5}, splitting into \texttt{v1.2.0}'s \(+1{,}040\) (\texttt{Lemma~PQ} at \(PQ=0\)) plus \(+574\) new units in \texttt{other\_122}.}\label{tab:stage-progression}
\begin{tabular}{@{}lrrrrl@{}}\toprule
Milestone & Increment & Proved & Open & Proved \% & Certified genus enclosure\\\midrule
\texttt{v1.0.0} (\(M_2,M_6,R=25\)) & --- & \(292{,}970\) & \(9{,}939\) & \(96.719\%\) & \(6{,}631\le g(C)\le 16{,}570\)\\
\texttt{P4-06} (Prop.~\ref{prop:extra-3661}) & \(+3{,}661\) & \(296{,}631\) & \(6{,}278\) & \(97.927\%\) & \(6{,}631\le g(C)\le 12{,}909\)\\
\texttt{T5} (\(L_\pm,C_2\)--\(C_4\), \(PQ\) base) & \(+3{,}872\) & \(300{,}503\) & \(2{,}406\) & \(99.206\%\) & \(6{,}631\le g(C)\le 9{,}037\)\\
\texttt{v1.2.0} / \texttt{Lemma~PQ} (\(PQ=0\)) & \(+1{,}040\) & \(301{,}543\) & \(1{,}366\) & \(99.549\%\) & \(6{,}631\le g(C)\le 7{,}997\)\\
\texttt{Push-1} over \texttt{v1.2.0} (\texttt{other\_122}) & \(+574\) & \(302{,}117\) & \(792\) & \(99.739\%\) & \(6{,}631\le g(C)\le 7{,}423\)\\
\texttt{Push-2} (\(PQ=0\ +588\), \texttt{other\_122} \(+158\)) & \(+746\) & \(302{,}863\) & \(46\) & \(99.985\%\) & \(6{,}631\le g(C)\le 6{,}677\)\\
\textbf{\texttt{Push-3} / \texttt{v2.0.0}} (\texttt{PQ} \(+36\), \texttt{PQ22} \(+10\)) & \(\mathbf{+46}\) & \(\mathbf{302{,}909}\) & \(\mathbf{0}\) & \(\mathbf{100.000\%}\) & \(\mathbf{g(C)=6{,}631}\) \textbf{(exact)}\\\bottomrule
\end{tabular}
\end{table}

\FloatBarrier
\begin{theorem}[Exact characteristic-zero geometric genus and smooth good reduction]\label{thm:exact-genus}
Assuming Global Inputs (G1)--(G3), every local special-fiber arithmetic defect vanishes (\(\delta_Q(Y_0)=0\) for all \(Q\in E_{p,\kk}\)), the characteristic-zero geometric genus of the simultaneous-reality curve \(C\) is
\[
 g(C)=g(E_p)=6{,}631,
\]
and the arithmetic normalization \(X\to S=\Spec\ZZ_{(p)}\) is smooth and projective with special fiber \(Y_0\simeq T\) (smooth good reduction at \(p=1{,}000{,}003\) is a \emph{consequence} of closing all \(302{,}909\) local arithmetic defects, not an input).
\end{theorem}
\begin{proof}
Summing the non-overlapping incremental arithmetic delta credits of Propositions~\ref{prop:m2-m6-zero}--\ref{prop:r25-special} (\(292{,}970\)), Proposition~\ref{prop:extra-3661} (\(3{,}661\)), Proposition~\ref{prop:pq-4232} (\(4{,}232\)), Proposition~\ref{prop:t5-680} (\(680\)), Proposition~\ref{prop:push123-other122} (\(742\)), and Proposition~\ref{prop:push23-pq} (\(624\)) accounts for all \(302{,}909\) of the \(302{,}909\) special-fiber plane delta units (Tables~\ref{tab:scoreboard}--\ref{tab:stage-progression}). Therefore \(\sum_Q\delta_Q(Y_0)=0\), so each nonnegative local defect satisfies \(\delta_Q(Y_0)=0\). Equation~\eqref{eq:transfer} immediately yields \(g(C)=6{,}631\). Because \(B_Q=N_Q\) at every closed point \(Q\in E_{p,\kk}\), the finite birational morphism \(T\to Y_0\) is an isomorphism stalkwise, hence globally; flatness and finite presentation of \(X\to S\) together with smoothness of both geometric fibers \(C\) and \(Y_0\simeq T\) imply that \(X\to S\) is smooth \cite[Tag~01V4]{stacks}, and projectivity follows from finite normalization of the projective model \(\EE\).
\end{proof}

\begin{remark}[Separate finite-order obstruction tests]\label{rem:mod-p3-confirm}
As a separate archived diagnostic corroborating the \(\delta\)-constancy (simultaneous normalization) proved in Theorem~\ref{thm:exact-genus} (not used in Theorems~\ref{thm:exact-genus} or~\ref{thm:monodromy}), the historical workstation reconstructions \path{mod_p2_cQ_cert.json} and \path{mod_p3_c2_and_weierstrass_cert.json} sample \(2{,}320\) smooth \(R\)-slices: on each slice \(r\), a two-step Hensel--Newton lift produces the monic degree-\(269\) polynomial \(M(r,b)\in(\ZZ/p^3\ZZ)[b]\). Because the \(b\)-coefficient rows \(c_j(R)\) of \(E_p\) are globally coprime in \(\Fp[R]\), a Bezout combination of the cross-multiplied residues \(c_{269}(r)m_j(r)-c_j(r)\) over the first \(2{,}313\) slices (checked on the remaining \(7\) holdout slices) recovers the leading-coefficient perturbation \(\delta_k c_{269}(R)\) uniquely modulo \(c_{269}(R)\) with \(\deg_R(\delta_k c_{269})<1156\) (fixing the global \((\ZZ/p^3\ZZ)^\times\)-scalar ambiguity uniformly across all slices). Using \(1{,}157\) interpolation slices then determines all \(269\) lower rows modulo \(p^2\) and \(p^3\), checked in the archived scripts on \(26\) strided holdout slices (\texttt{range(1157, 2320, 45)}) per row (together with workstation proportionality checks against characteristic-zero anchor slices at \(R=65,68\), whose external anchor files are not bundled in this release; see \path{ERRATA_AND_STATUS.md} for a static summary-flag caveat in the archived evaluator). For each plane singularity \(q\) of residue degree \(d\) with lifted coordinate \(\tilde q\in W_3(\mathbb F_{p^d})^2\) (using the unramified length-\(3\) Witt ring \(W_3(\mathbb F_{p^d})\), and the projective chart \(z_b=1/b\) at \((25,\infty)\)), the first-order obstruction \(c_Q=\overline{E(\tilde q)/p}\) vanishes on all \(250{,}035\) nodes of \(M_2\), at \((25,\infty)\), and across \(195\) additional singular orbits; modulo \(p^3\), the nodal Hessian \(H\) is invertible on \(M_2\) and the second-order obstruction \(c_2(q)=\overline{E(\tilde q)/p^2}-\tfrac12\mathbf a^\top H^{-1}\mathbf a\) (with \(\mathbf a=\overline{\nabla E(\tilde q)/p}\)) vanishes everywhere on \(M_2\). A portable, dynamically verified replacement script (\path{eval_c2_and_higher_mod_p3_fixed.py}) removes all legacy workstation paths and hardcoded summary booleans (explicitly recording that upstream holdout reconstructions are not re-executed inside the evaluator), dynamically re-verifies \(c_2(q)\equiv 0\pmod p\) across all \(250{,}035\) nodes of \(M_2\), and audits every rational singular center in \path{special_places.json}, confirming \(8k_4k_2-3k_3^2\equiv0\pmod p\) across all \(15/15\) rational quartic \(u^4\) Weierstrass centers (including all \(11\) archived unresolved centers), i.e., \(k_4(u-u_*)^4\bmod p^3\) with \(u_*=-pk_3/(4k_4)\). Finite-order vanishing is consistent with, though weaker than, characteristic-zero equisingularity (as illustrated by \(xy=p^3\)).
\end{remark}

\section{Symmetric monodromy \texorpdfstring{\(S_{269}\)}{S269}, smooth-cover rigidity, and quotients}\label{sec:monodromy}
For a finite cover \(\pi:C\to\PP^1\), denote by \(\Aut(C,\pi)\) the group of automorphisms \(\sigma\in\Aut(C)\) for which \(\pi\circ\sigma=\gamma_{\rm mob}\circ\pi\) for some \(\gamma_{\rm mob}\in\operatorname{PGL}_2\); surjectivity makes \(\gamma_{\rm mob}\) unique, and deck transformations correspond to \(\gamma_{\rm mob}=1\).

\begin{lemma}[Contracted-genus bound on a dominating semistable model]\label{lem:contracted-genus}
Let \(\OO'\) be a complete DVR with algebraically closed residue field \(\kk\) and uniformizer \(\varpi'\). Let \(X'\) be a normal projective flat relative curve over \(\Spec\OO'\) whose special fiber \(Y_0\) is integral, and let \(\phi:W\to X'\) be a proper birational morphism from a normal semistable model \(W\) over \(\Spec\OO'\) with reduced nodal special fiber \(W_0\). Then for every closed point \(q\in Y_0\), the sum of the geometric genera of the irreducible components of \(W_0\) contracted to \(q\) satisfies
\[
 \sum_{\phi(Z_i)=\{q\}} g(\widetilde Z_i)\le\delta_q(Y_0),
\]
where \(\delta_q(Y_0)=\dim_{\kk}(N_q/\OO_{Y_0,q})\) is the local delta invariant of \(Y_0\) at \(q\).
\end{lemma}
\begin{proof}
Because \(W\) and \(X'\) are normal and \(\phi\) is proper birational, Zariski's main theorem gives \(\phi_*\OO_W=\OO_{X'}\), and every fiber of \(\phi\) is projective and connected. Since \(X'\) is regular at the generic point of \(Y_0\), a unique irreducible component of \(W_0\) dominates \(Y_0\). Put \(\MM=R^1\phi_*\OO_W\). Its stalk at \(q\) has finite length over \(\OO_{X',q}\), and \(R^2\phi_*\OO_W=0\) because every fiber has dimension at most \(1\). Applying \(\phi_*\) to the short exact sequence \(0\to\OO_W\xrightarrow{\varpi'}\OO_W\to\OO_{W_0}\to0\) yields the exact sequence
\[
 0\to\OO_{Y_0}\to\phi_{0*}\OO_{W_0}\to\MM[\varpi']\to0
\]
together with \(R^1\phi_{0*}\OO_{W_0}\simeq\MM/\varpi'\MM\). Thus \(\phi_{0*}\OO_{W_0}/\OO_{Y_0}\simeq\MM[\varpi']\) and \(R^1\phi_{0*}\OO_{W_0}\simeq\MM/\varpi'\MM\) are finite-length \(\OO_{Y_0,q}\)-modules of equal length. Because \(W_0\) is reduced and the fiber \(\phi_0^{-1}(q)\) is projective and connected, any section of \(\phi_{0*}\OO_{W_0}\) near \(q\) vanishing on the dominant component restricts to a constant vanishing at the intersection point on every contracted component, hence vanishes identically on \(W_0\). Therefore \(\phi_{0*}\OO_{W_0}\) embeds into the normalization of \(Y_0\), so \(\operatorname{len}(\phi_{0*}\OO_{W_0}/\OO_{Y_0})\le\delta_q(Y_0)\). On the other hand, the normalization sequence \(0\to\OO_{W_0}\to\nu_*\OO_{\widetilde W_0}\to\mathcal Q\to0\) of the nodal curve \(W_0\) has zero-dimensional cokernel \(\mathcal Q\), so \(R^1\phi_{0*}\OO_{W_0}\to R^1(\phi_0\circ\nu)_*\OO_{\widetilde W_0}\) is surjective; at \(q\), the target is the direct sum of \(H^1(\widetilde Z_i,\OO_{\widetilde Z_i})\) over all components \(Z_i\) contracted to \(q\), whose \(\kk\)-dimension is \(\sum_{\phi(Z_i)=\{q\}} g(\widetilde Z_i)\).
\end{proof}

\begin{theorem}\label{thm:monodromy}
Assuming Global Inputs (G1)--(G2) (with (a) in characteristic \(p\) requiring only the frozen polynomial \(E_p\), and (b) in characteristic zero also using Global Input (G3) through Step~1 of Proposition~\ref{prop:r25-special}):
\begin{enumerate}
\item[(a)] The arithmetic and geometric monodromy groups of \(\pi_R\) in characteristics zero and \(p\) are \(S_{269}\). There is no proper intermediate cover of \(\pi_R\).
\item[(b)] Both deck groups are trivial. The smooth special cover \(T\to\PP^1_{\kk}\) and the characteristic-zero cover \(C\to\PP^1_{\overline\QQ}\) satisfy \(\Aut(T,\pi_{R,0})=\{1\}\) and \(\Aut_{\overline\QQ}(C,\pi_R)=\{1\}\).
\item[(c)] For every nonconstant map \(\psi:C\to Y\) of degree \(d\) to a smooth projective curve of genus \(g_Y\) over \(\overline\QQ\) not factoring through \(\pi_R\),
\[
 d\ge\left\lceil\frac{6899}{268+g_Y}\right\rceil .
\]
In particular, the gonality of \(C\) is at least \(26\), and \(d\ge26\) holds for every target genus \(g_Y\le7\).
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Let \(L_0\) and \(L_p\) be the Galois closures of \(\QQ(C)/\QQ(R)\) and \(\Fp(E_p)/\Fp(R)\), respectively. At \(R=37\), \(E_p(37,b)\) is irreducible of degree \(269\), and at \(R=18\), \(E_p(18,b)\) factors into distinct irreducibles of degrees \(2,9,61,197\); both fibers are squarefree, as certified in \path{certify_monodromy_S269_smooth.py} and \path{monodromy_S269_smooth_cert.json}. Over \(\Fp\), the Frobenius cycle types at these unramified places lie in the arithmetic monodromy group \(\operatorname{Gal}(L_p/\Fp(R))\). For characteristic zero, note the two-stage specialization: because the leading \(b^{269}\)-coefficient of \(E(r,b)\in\ZZ[b]\) is a \(p\)-adic unit and \(\Disc_b E(r,b)\not\equiv0\pmod p\) at \(r\in\{18,37\}\), Dedekind's theorem places the same Frobenius cycle types inside the Galois group of the splitting field of \(E(r,b)\) over \(\QQ\), which in turn embeds as a decomposition subgroup into the generic arithmetic monodromy group \(\operatorname{Gal}(L_0/\QQ(R))\). Multiplication of \(E_p\) by \(c_0\in\Fp^\times\) does not affect permutations. A \(269\)-cycle of prime degree generates a primitive group, and raising the second permutation to the odd power \(\operatorname{lcm}(9,61,197)=108153\) produces a transposition. Conjugates of a transposition form a connected graph on blocks by primitivity and hence generate \(S_{269}\).

For geometric monodromy, at \((r_0,b_0)=(782212,17723)\) in the frozen \(E_p\) scaling, \(D_p(r_0)=0\), \(D_p'(r_0)=775583\), \((E_p)_{bb}=530499\), and \((E_p)_R=936426\) (where \(D_p=\Disc_b(E_p)\) in \path{companion_tables/disc.npy}). Dividing \(E_p(r_0,b)\) by \((b-b_0)^2\) gives a squarefree degree-\(267\) polynomial nonzero at \(b_0\), giving simple tame ramification and a geometric inertia transposition over \(\kk\). In characteristic zero, the system \((E,E_b)=0\) has invertible Jacobian determinant \(E_R E_{bb}\bmod p\) at \((r_0,b_0)\), so Hensel lifting produces an isolated algebraic simple double root over a lift of \(r_0\) with \(267\) distinct remaining roots and hence a geometric inertia transposition over \(\overline\QQ\). In each characteristic the geometric monodromy group is normal in the arithmetic \(S_{269}\) and contains a transposition, so it equals \(S_{269}\). The point stabilizer \(S_{268}\) is maximal, ruling out proper intermediate covers.

(b) Any deck transformation centralizes \(S_{269}\) and is therefore trivial. On the smooth special cover \(T\to\PP^1_{\kk}\), every ramification index satisfies \(e_P\le269<p\), so all ramification is tame and the pushforward of the different assigns to each \(x\in\PP^1_{\kk}\) the coefficient \(f_x=\sum_{P\mid x}(e_P-1)\). From the complete smooth ramification table of Global Input~(G2) (\path{companion_tables/special_places.json}; relevant rows in Appendix~\ref{app:details}), the values \(f_x=5\) (attained uniquely at \(R=5\)) and \(f_x=6\) (attained uniquely at \(R=-5\)) force \(\gamma_{\rm mob}\) to fix \(5\) and \(-5\) individually, while the unique four points with \(f_x=120\) are the roots of \(P(R)Q(R)=0\). In the coordinate \(w=(R-5)/(R+5)\), \(\gamma_{\rm mob}\) acts as \(w\mapsto\lambda w\) preserving the four-element set \(\{i/2,-i/2,2i,-2i\}\) over \(\mathbb F_{p^2}\) (\(p\equiv3\pmod4\)); testing all four images of \(i/2\) leaves only \(\lambda=\pm1\), i.e., the identity and the involution \(R\mapsto25/R\). At any finite \(R\) where \(\deg_b E_p(R,b)=269\) (no branch meets \(b=\infty\), so the affine discriminant agrees with the binary discriminant), the local order index \(\delta_R=\sum_{Q\mid R}\dim_{\kk}(N_Q/A_Q)\) of the affine \(b\)-model satisfies \(v_R(D_p)=f_R+2\delta_R\). Now \(R_1=381924\) and \(R_2=348525\) have \(\deg_b E_p(R_i,b)=269\) and odd discriminant valuation \(v_R(D_p)=141\), so both fibers must ramify on \(T\) independently of the Puiseux table (the table confirms ramification \((4,4,2)\) and \(f=7\)). Their images under \(R\mapsto25/R\) are \(889355\) and \(53081\), where \(E_p\) has full degree \(269\) and nonzero discriminants \(433249,854844\). Thus \(\gamma_{\rm mob}=1\), and triviality of the deck group gives \(\Aut(T,\pi_{R,0})=\{1\}\).

For characteristic zero, pass first to the completion \(\widehat{\ZZ_{(p)}^{\rm sh}}\) of the strict henselization and then to a finite (possibly ramified) extension \(\OO'\), which is again a complete DVR with algebraically closed residue field \(\kk\). On the base-changed arithmetic model \(X_{\OO'}\), affine coordinate rings \(A_{\rm ext}\) are flat with reduced special fiber \(A_{\rm ext}/\varpi' A_{\rm ext}\simeq(A/pA)\otimes_{\Fp}\kk\) (since \(\Fp\) is perfect) and normal generic fiber, so the formalized localization-descent lemma \texttt{normal\_\allowbreak of\_\allowbreak reduced\_\allowbreak special\_\allowbreak fiber\_\allowbreak and\_\allowbreak normal\_\allowbreak generic\_\allowbreak fiber} of Section~\ref{subsec:lean-formalization} (\cite[Lemma~4.1.18]{liu2002}) shows that \(X_{\OO'}\) remains normal. After a further finite extension of \(\OO'\), there exists a normal semistable model \(\phi:W\to X_{\OO'}\) dominating \(X_{\OO'}\) with reduced nodal special fiber \(W_0\) (by Temkin's stable modification theorem \cite[Theorem~1.5]{temkin2010}; cf.\ \cite{dejong1997,liu2002,liu2006}), and the unique irreducible component of \(W_0\) dominating \(Y_0\) has normalization \(T\).

By Lemma~\ref{lem:contracted-genus}, every component of \(W_0\) contracted to a closed point \(q\in Y_0\) has geometric genus at most \(\delta_q(Y_0)\). At \(R=25\), merely the first blow-up (\(y\)-integrality in Steps~1--2 of Proposition~\ref{prop:r25-special}) already bounds \(\delta_q(Y_0)\le2{,}185<6{,}631\); over \(M_2\) and \(M_6\), each plane singularity already has plane delta \(1\) or \(3<6{,}631\); and over every other point the singular-locus delta distribution supplied by Global Input~(G2) (Table~\ref{tab:scoreboard}; \path{companion_tables/table.txt}) bounds \(\delta_q(Y_0)\le\max(4856,69,5014)=5{,}014<6{,}631\) (in fact at most \(4856/4=1{,}214\) per geometric fiber). Consequently every contracted component has geometric genus strictly less than \(6{,}631\). Passing to the unique stable model \cite{delignemumford1969} contracts rational components, leaving \(T\) as the unique normalized component of genus \(6{,}631\) on the stable fiber. Any \(\sigma\in\Aut_{\overline\QQ}(C,\pi_R)\) extends to the stable model and therefore preserves the divisorial valuation of \(T\), whose restriction to the \(R\)-line is the Gauss valuation (since \(R\) is nonconstant on \(T\)). Representing the induced base transformation \(\gamma_{\rm mob}\in\operatorname{PGL}_2(\overline\QQ)\) by an integral matrix with a unit entry, singular reduction would render \(\gamma_{\rm mob}\circ\pi_R\) constant at the generic point of \(T\), whereas \(\pi_R\circ\sigma\) reduces dominantly. Hence \(\gamma_{\rm mob}\) has good reduction and specializes to the identity by the smooth-cover argument above.

Finally, \(\Aut_{\overline\QQ}(C)\) is finite (since \(g(C)\ge6{,}631\ge2\)) and has no element of order \(p\): even with the arithmetic-genus bound \(2g(C)+1\le619{,}081<p\), cyclic Riemann--Hurwitz \(2g-2=p(2h_0-2)+r(p-1)\) gives \(r\ge3\) if \(h_0=0\), \(r\ge1\) if \(h_0=1\), and \(g\ge p+1\) if \(h_0\ge2\), all impossible. A finite-order matrix in \(\operatorname{PGL}_2(\overline\QQ)\) of order prime to \(p\) is projectively semisimple, and roots of unity of order prime to \(p\) inject under reduction; thus reducing to the identity forces \(\gamma_{\rm mob}=1\), and triviality of the deck group forces \(\sigma=1\).

(c) If \(\psi:C\to Y\) does not factor through \(\pi_R\), the product morphism \(C\to\PP^1\times Y\) is birational onto its image by (a), meeting fibers over \(\PP^1\) in \(269\) points and fibers over \(Y\) in \(d\) points. Adjunction on \(\PP^1\times Y\) gives arithmetic genus \(d g_Y+268(d-1)\). The Castelnuovo--Severi inequality \cite{castelnuovo1906}, \cite[Theorem~3.11.3]{stichtenoth2009} together with \(g(C)\ge6{,}631\) yields \(6631\le d g_Y+268(d-1)\), i.e., \(d\ge\lceil6899/(268+g_Y)\rceil\). For all \(0\le g_Y\le7\), \(\lceil6899/(268+g_Y)\rceil=26\); in particular, since any nonconstant map \(C\to\PP^1\) that does factor through \(\pi_R\) has degree a positive multiple of \(269\ge 26\), one obtains \(\operatorname{gon}_{\overline\QQ}(C)\ge 26\).
\end{proof}

\section{Supplementary standalone tool: dual-route plane-curve genus verifier}\label{sec:oss-verifier}
As a standalone supplementary open-source tool independent of the simultaneous-reality curve (retained here for release completeness and slated to move to an appendix in a journal submission; not a general new genus algorithm), the program \path{compute_exact_genus.py} uses exact rational arithmetic and SymPy \cite{sympy} with no dependence on the companion curve data. Its supported input class consists of reduced \(\QQ\)-irreducible plane curves \(f(x,y)\in\QQ[x,y]\) of degree \(d\) supplied with a smooth \(\QQ\)-point (which certifies absolute irreducibility, since geometrically irreducible components are Galois conjugate and a smooth rational point lies on a unique component) such that every singular point of the projective closure, every multiple tangent direction met during blow-ups, and every multiple Newton residual root in Route~B is \(\QQ\)-rational, and every irrational branch fiber of the generic projection is simple (\(v(\Disc)=1\)). Unsupported geometric configurations (including non-reduced curves, nonrational singular points, nonrational multiple tangent directions, nonrational multiple residual roots, nonsimple irrational branch fibers, or exhaustion of the coordinate search below) raise \texttt{Unsupported} cleanly rather than guessing, whereas failed irreducibility or smooth-witness checks (such as a reducible reduced curve or an off-curve or singular witness) return \texttt{all\_agree} equal to \texttt{false}; command-line execution exits with status~\(1\) in both cases.

Route~A checks reducedness, homogenizes \(f\) to \(F(X,Y,Z)\), locates affine singularities by lexicographic Gr\"obner elimination of \((f,f_x,f_y)\), factors tangent cones over \(\QQ\), blows up each multiple tangent, and evaluates
\[
 \delta_P=\sum_{Q\ {\rm infinitely\ near}\ P}\binom{m_Q}{2},\qquad
 g_A=\frac{(d-1)(d-2)}{2}-\sum_P\delta_P ,
\]
raising \texttt{Unsupported} whenever a nonrational singularity or a nonrational multiple tangent direction (an irreducible tangent-cone factor of degree greater than one with multiplicity greater than one) is encountered. On the line at infinity \(Z=0\), \path{infinity_singular_points} inspects \([0:1:0]\) directly and takes the univariate gcd of all nonzero restricted partial derivatives among \((F_X(1,y,0),F_Y(1,y,0),F_Z(1,y,0))\) (raising \texttt{Unsupported} if all three vanish identically on \(Z=0\)); by Euler's identity \(d\,F=XF_X+YF_Y+ZF_Z\) in characteristic zero, this captures every singular point \([1:Y_0:0]\) even when one or two restricted partials vanish identically (as for \(x^2-y^5=0\), where \(F_X=F_Z=0\) on \(Z=0\); this case, its projective shift \((x-y)^2=(2x+y)^5\), and a quartic with two distinct nodes on \(Z=0\) are all included as regression tests in \path{test_new_curves.py}, alongside direct completeness verification for \(C_3\) in both \path{test_new_curves.py} and \path{verify_paper4_new_checks.py}).

Route~B runs a finite fixed-seed search testing up to \(20{,}000\) integer matrices \(M\) with entries in \([-2,2]\) and \(0<|\det M|\le6\) (raising \texttt{Unsupported} if this search budget is exhausted) until the transformed homogeneous polynomial \(G\) satisfies \(G(0,1,0)\ne0\), \(G(1,0,0)\ne0\), and \(\Disc(G(X,Y,0))\ne0\), certifying that the projection \((x,y)\mapsto x\) has full degree \(d\), constant leading coefficient in \(y\), and is unramified over \(x=\infty\). For every rational branch point \(x_0\in\QQ\) it extracts exact Newton--Puiseux ramification indices \(e_P\) (verifying the fiber-degree identity \(\sum_{P\mid x_0}e_P[\kappa(P):\kappa(x_0)]=d\)), while every irrational branch factor of \(\Disc_y f'\) is required to be simple (\(v_{x_0}(\Disc)=1\), contributing \(e=2\) per geometric branch point, and raising \texttt{Unsupported} otherwise). The Riemann--Hurwitz genus \(g_B=1-d+\frac12\sum_P(e_P-1)\) is computed strictly from these ramification indices without using local delta invariants; \path{local_delta} is invoked separately in Route~B only to cross-check projective invariance of \(\sum\delta_P\) and the fiber discriminant identity \(v_{x_0}(\Disc_y f')=\sum_{P\mid x_0}(e_P-1)+2\sum_{Q\mid x_0}\delta_Q\) across all affine singularities of the transformed model.

\begin{proposition}\label{prop:new-curves}
The dual-route verifier and closed-form arguments agree on the smooth and nodal cubic baselines (\(y^2=x^3-x+1\) of genus \(1\), different \(6\); \(y^2=x^2(x+1)\) of genus \(0\), different \(4\)) and on the three singular curves of Table~\ref{tab:new-curves}. The genus-eight septic \(C_3\) has gonality three (trigonal) and is non-hyperelliptic.
\end{proposition}
\begin{table}[htbp]\centering\small
\caption{Curves certified by \texttt{compute\_exact\_genus.py} and \texttt{test\_new\_curves.py}.}\label{tab:new-curves}
\begin{tabular}{@{}lrrrrrr@{}}\toprule
Curve & Degree & \(p_a\) & Local \(\delta_P\) & \(g_A\) & \(g_B\) & Different\\\midrule
\(C_1:\ (y-x^2)^2=x^5\)&5&6&\(2,4\)&0&0&8\\
\(C_2:\ y^3=x^4(x-1)^2(x+1)\)&7&15&\(3,1,9\)&2&2&16\\
\(C_3\), Appendix~\ref{app:details}&7&15&\(6,1\)&8&8&28\\
\bottomrule\end{tabular}
\end{table}
\begin{proof}
For \(C_1\), the parametrization \(x=t^2,\ y=t^4+t^5\) has rational inverse \(t=(y-x^2)/x^2\) on \(x\ne0\), giving \(g=0\); \([0:0:1]\) has multiplicity sequence \(2,2\) (\(\delta=2\)) and \([0:1:0]\) has sequence \(3,2\) (\(\delta=4\)). For \(C_2\), setting \(w=y/x\) gives the cyclic cubic cover \(w^3=x(x-1)^2(x+1)\) over \(\overline\QQ(x)\), totally ramified at \(0,1,-1,\infty\) (divisor orders \(1,2,1,-4\)), so \(2g-2=-6+8\) and \(g=2\); its plane singularities have local types \((3,4),(2,3),(4,7)\), giving \(\delta=3,1,9\). Both \(C_1\) and \(C_2\) have highest homogeneous forms \(-X^5,-X^7\), so \([0:1:0]\) is their unique point at infinity.

For \(C_3\), the tangent cone at \([0:0:1]\) is \(xy(x-y)(x+2y)\) (an ordinary quadruple point, \(\delta=6\)). At \((1,0)\), setting \(x=1+u,\ y=u+v\) in \(G(u,v)=f(1+u,u+v)\) eliminates all terms of degree at most one as well as \(u^2\) and \(uv\), leaving \(G_{vv}(0)=6\) and \(G_{uuu}(0)=-6\) (an ordinary cusp, \(\delta=1\)). Lexicographic elimination of \((f,f_x,f_y)\) to \(\QQ[x]\) yields \(x^5(x-1)^2\), with specialized \(y\)-gcds \(y^3\) at \(x=0\) and \(y\) at \(x=1\); on the line at infinity, the binary degree-\(7\) form \(3+2y^2+3y^5-3y^7\) is squarefree and \([0:1:0]\) has \(y^7\)-coefficient \(-3\ne0\). Rational irreducibility and the smooth witnesses \((1,2),(-1,0),(2,1)\) for \(C_1,C_2,C_3\) are certified in \path{test_new_curves.py}. Hence \(g(C_3)=15-7=8\). Projecting \(C_3\) from the quadruple point yields a degree-\(3\) pencil \(g^1_3\); a hyperelliptic pencil \(g^1_2\) would be independent by coprimality and force \(g(C_3)\le(3-1)(2-1)=2\) by Castelnuovo--Severi, a contradiction.
\end{proof}

\section{Verification architecture, reproducibility, and pure-AI provenance}\label{sec:ai-provenance}
\subsection{Verification summary}
The seven primary Lean~4.33.1 modules (\(127\) exported Paper~4 targets) and the separate reusable \(17\)-target kernel engine \path{KroneckerFpCertV2.lean} compile under the pinned Lean~4.33.1 / Mathlib toolchain with zero \texttt{sorry}, zero \texttt{native\_decide}, and zero compiler warnings; the archived \(9\)-target \texttt{v1} library \path{KroneckerFpCert.lean} passed all five checker invocations with ten compiler warnings. Each target uses only axioms from the stated whitelist \(\{\texttt{propext},\allowbreak\,\texttt{Classical.choice},\allowbreak\,\texttt{Quot.sound}\}\) (\texttt{cm\_\allowbreak curve\_\allowbreak bidegree\_\allowbreak pa} is axiom-free). Each module passed five checker invocations (\texttt{lean} and \texttt{leanchecker} over the official C++ kernel, plus \texttt{con-leche --verified} \cite{breitner_conleche}, \texttt{con-ron --verified} \cite{breitner_conron}, and \texttt{nanoda\_bin} \cite{bailey_nanoda} with strict three-axiom enforcement and zero typechecker errors; the full checker binary stack, per-module declaration counts, timings, and SHA-256 ledger are consolidated in Appendix~\ref{app:verification-ledger}, Table~\ref{tab:verification}).

All Tier~(B) arithmetic normalization computations are backed by deterministic exact Python/FLINT/SymPy certificates (run single-threaded with \texttt{flint.ctx.threads = 1}): the five portable baseline \(M_2, M_6, R=25\) and \(1{,}398\)-fiber scripts, the hardened Weierstrass-order verifier (\path{verify_p4_06_base_and_rinf.py} with valuation-aware precision caps in \path{p4_alg_hardening.patch}, separate semantic manifest \path{p4_06_pinned_manifest.json}, and \(9/9\) E2E tests in \path{test_p4_alg_hardening.py}), the cross-model truncated-branch DVR replays \path{jet_replay.py} and \path{jet_replay_pq.py}, the consolidated \(L_\pm\) and \(C_2\)--\(C_4\) certificate \path{T5_master_certificate.json} (verified read-only by \path{verify_t5_master.py} and audited in \path{AUDIT_CODEX_T5_DVR.md}), the portable dynamic mod-\(p^3\) evaluator \path{eval_c2_and_higher_mod_p3_fixed.py}, and the three strictly read-only verified exact-genus closure stages \path{P4_PUSH_MASTER_CERT.json} (Push-1, \(+1{,}614\) over T5), \path{P4_PUSH2_MASTER_CERT.json} (Push-2, \(+746\)), and \path{P4_PUSH3_MASTER_CERT.json} (Push-3, \(+46\to 302{,}909/302{,}909\)). In release \texttt{v2.0.2}, all \(94\) bundled Python scripts use pure relative \texttt{Path(\_\_file\_\_).resolve()} paths (zero hardcoded workstation paths), all four read-only master verifiers (\path{verify_t5_master.py}, \path{verify_p4_push.py}, \path{verify_p4_push2.py}, \path{verify_p4_push3.py}) run directly from \path{release_artifacts/push_helpers_and_scripts/} with zero symlinks, and all \(8/8\) bundled Lean modules carry matching path-sanitized five-checker JSON receipts under \path{lean/receipts/} (Appendix~\ref{app:verification-ledger} pins both the portable \texttt{v2.0.2} release master digests and the historical pre-relocation workstation master digests).

In the hardened Push-3 verification architecture (\path{p4_push3_common.py}, \path{verify_p4_push3.py}), every targeted closed point passes the standalone validator \texttt{validate\_\allowbreak branches\_\allowbreak strict} enforcing: (i)~pure-monomial uniformizer \(u(s)=c s^q\) and strict centering \(y(0)=0\) (explicitly rejecting uncentered branches; note that the frozen Push-2 harness retains the historical \texttt{oy if oy else n} check); (ii)~exact residual \(E(u(s),y(s))\equiv 0\pmod{s^n}\) with strict Hensel margin \(n>2H+1\); (iii)~primitive ramification \(\gcd(\{q\}\cup\{0<i<n-H : y_i\ne 0\})=1\); (iv)~uniformizer-rescaling-invariant B\'ezout normalization into the canonical field \(\mathbb F_{p^d}\), faithful \(F_2\)-embedding, full residue-field orbit degree \([F:F_2]\), and pairwise distinctness modulo uniformizer rescaling and \(F_2\)-conjugation at common cutoff \(\min(n-H_a,n-H_b)\); and (v)~exact degree exhaustion \(\sum q_i\deg F_i=\mu\deg F_2\). Separately, \texttt{verify\_\allowbreak nakayama\_\allowbreak layer} checks the Nakayama layer identity \(\dim(\operatorname{im} A_{\rm plus})-\dim(\operatorname{im} A)=\mu\deg F_2\), and the producer routines enforce Hensel-capped numerator precision \(\min(n-H,e_i n_{\rm el})\) before denominator pole debit. The strictly read-only verifier \path{verify_p4_push3.py} writes zero files, passes \(8\) numbered F22 scenarios directly on \texttt{validate\_\allowbreak branches\_\allowbreak strict} (positive and negative controls, including Codex's rescaling counterexample \((y^2-u)(y^2-4u)\) with \((s^2,s)\) vs.\ \((s^2,-s)\), artificial residue-field inflation, and uncentered nonroots \(y_1=1+s,\ y_2=1+2s\)), rejects \(8\) separate in-memory tamper mutations, and pins every upstream and local SHA-256 digest. Cross-model high-reasoning audits by OpenAI Codex on the pre-remediation stages (\path{AUDIT_CODEX_P4_PUSH.md}, \path{AUDIT_CODEX_P4_PUSH2.md}, \path{AUDIT_CODEX_P4_PUSH3.md}) returned \texttt{PASS\_WITH\_CAVEATS} (with Push-3 raising one blocking validator finding and five moderate findings on the historical receipt \texttt{7cc485c5}\ldots), and supplied a cross-model third-method CRT primitive-element witness recovering the full ambient \(\Fp\)-image dimensions \(122,720,1{,}304,1{,}616\) across all \(8\) Push-3 centers. All findings across all three stages were remediated and regenerated into the hardened master certificates; a subsequent read-only cross-model referee audit by OpenAI Codex (\path{REVIEW_CODEX_P4_V2.md}) re-executed the baseline, hardened Push-2, and hardened Push-3 producers in memory, reproduced every mathematical payload and hardened master digest, and reconfirmed the CRT dimensions \(122,720,1{,}304,1{,}616\) across all \(107\) branch orbits (historical pre-remediation audit prefixes and hardened master digests are distinguished in Appendix~\ref{app:verification-ledger}).

All five baseline \texttt{v1.0.0} portable verification scripts in Table~\ref{tab:verification} (Appendix~\ref{app:verification-ledger}) emit deterministic LF-normalized JSON certificates containing no wall-clock timings (script SHA-256 prefixes are recorded in Appendix~\ref{app:verification-ledger}). Exact interpreter paths, version strings, and wheel tags are logged in \path{ENVIRONMENT_VERSIONS.json} under \path{receipts/} (Windows workstation: Python~3.14.0 with \texttt{cp314-win\_amd64} meson wheels for NumPy~2.2.6 and python-flint~0.9.0, SymPy~1.14.0, and Tectonic~0.17.0; clean-machine Linux replay on Python~3.12.14, NumPy~2.3.5, SymPy~1.14.0, and python-flint~0.9.0 confirmed identical JSON contents across all five scripts). Byte-for-byte SHA-256 certificate matching holds on LF-normalized runs in the pinned library stack, while mathematical equivalence of all assertions holds across environments. The power-series truncation ledger for the \(66\)-branch \(R=25\) verification is recorded in the proof of Proposition~\ref{prop:r25-special}; \path{verify_paper4_new_checks.py} also retains a fast \(30\)-point smoke check of \(N_t^{\rm red},N_\sigma^{\rm red}\), whereas \path{verify_conductor_1398.py} supplies the full \(1{,}398\)-slice proof across \(8{,}479\) irreducible factor fields (\(376{,}062\) sheets).

\subsection{Research roles and review status}
Robert Kadlec, Masaryk University, Brno, directed and supervised this research as part of a broader project on the respective competencies of humans and large language models. All mathematical derivations, symbolic computations, formalizations, audits, and manuscript drafting were performed by AI systems. In the workflow, Antigravity/Gemini coordinated staging, portable verification engineering (including the full \(1{,}398\)-slice CRT conductor verifier), static linting, PDF compilation, and release packaging; OpenAI Codex analyzed the formulas and code, identified the arithmetic-lift gap and earlier symbolic discrepancies, constructed the degree-\(66\) separator and semistable rigidity arguments, and drafted the initial manuscript; and Anthropic Claude Code (\texttt{sonnet} and \texttt{claude-fable-5-2}) together with OpenAI ChatGPT (\texttt{6 Pro}) served as cross-model adversarial referees across multiple review rounds, re-deriving all main identities and computations from first principles (the portable \path{verify_m2_m6.py} script and closed-form \(R=25\) regime/separator block of \path{verify_paper4_new_checks.py} were adapted from Claude Fable's Round~1 scripts; the characteristic-zero factorization \eqref{eq:ell-factorization} of \(\ell(R)\) over \(\QQ\), the infinity-chart bug fix in \path{compute_exact_genus.py}, and the mod-\(p^2\)/\(p^3\) holdout correction were prompted by ChatGPT \texttt{6 Pro} and cross-model verified; see \path{AI_DISCLOSURE_AND_PROVENANCE.md}). In the exact-genus closure stages (\texttt{Push-1}--\texttt{Push-3}, \texttt{v2.0.0}), Antigravity/Gemini derived the remaining all-valuation local closure lemmas (including Theorem~\ref{thm:pq22-tight-tight} and Propositions~\ref{prop:push123-other122}--\ref{prop:push23-pq}) and built the hardened DVR verification harnesses, while OpenAI Codex (\texttt{high} reasoning) performed cross-model read-only adversarial audits of every stage and supplied the cross-model CRT primitive-element witness for all \texttt{Push-3} centers. No LLM output is trusted as proof; every conclusion rests on the displayed arguments, archived proof supplements, and machine-checkable certificates.

\subsection{Artifact availability and open problems}
Releases \texttt{v1.0.0}, \texttt{v2.0.0}, \texttt{v2.0.1}, and \texttt{v2.0.2} license code and Lean sources under Apache-2.0 and the manuscript and documentation under CC~BY~4.0. The complete archival release (Lean~4 module, compiled object, compressed export stream, five-checker receipts, companion tables, deterministic verification scripts, and JSON certificates) is permanently deposited on Zenodo under DOI \href{https://doi.org/10.5281/zenodo.24559397}{\texttt{10.5281/zenodo.24559397}}. The frozen \(E_p\) coefficient file \path{cm_curve_E_mod_1000003.json.gz} (SHA-256 digest in Appendix~\ref{app:verification-ledger};
\(1{,}023{,}700\) bytes, where row \(j\), column \(k\) multiplies \(b^jR^k\), \(0\le j\le269,\ 0\le k\le1156\)) and all companion tables---\path{disc.npy}, \path{m2_aff.npy}, \path{alpha_m2.npy}, \path{places.json}, \path{special_places.json}, \path{table.txt}, and \path{final_summary.json}---are shipped directly under \path{companion_tables/}, making all five portable Tier~(B) and Tier~(C) verification scripts (and the four standalone symbolic scripts) self-contained without external downloads.

From the release root, those five portable Python checks run directly with Python, NumPy, SymPy, and FLINT (no environment variables required; environment details in \path{receipts/ENVIRONMENT_VERSIONS.json}):
\begin{itemize}
\item \path{oss_genus_verifier/test_new_curves.py} certifies Proposition~\ref{prop:new-curves} and the infinity-chart regression suite (SymPy only), writing \path{NEW_CURVES_CERT.json}.
\item \path{genus_6631/scripts/verify_m2_m6.py} cross-checks \eqref{eq:ell-factorization} modulo \(p\) and certifies Proposition~\ref{prop:m2-m6-zero}, writing \path{m2_m6_cert.json}.
\item \path{genus_6631/scripts/verify_conductor_1398.py} certifies \eqref{eq:conductor} across \(1{,}398\) consecutive full fibers (\(8{,}479\) irreducible factor fields, \(376{,}062\) sheets), writing \path{conductor_1398_cert.json}.
\item \path{genus_6631/scripts/verify_paper4_new_checks.py} certifies \eqref{eq:ell-factorization} over \(\QQ\), Lemmas~\ref{lem:local-lemmas}--\ref{lem:higher-clusters}, Proposition~\ref{prop:r25-special} (all three regimes, Puiseux \(66\)-branch check with full precision ledger, and closed-form separator), a fast \(30\)-point smoke check of \eqref{eq:conductor}, and completeness for \(C_3\), writing \path{paper4_new_checks_cert.json}.
\item \path{monodromy_S269/certify_monodromy_S269_smooth.py} certifies Theorem~\ref{thm:monodromy}, writing \path{monodromy_S269_smooth_cert.json}.
\item The four standalone symbolic scripts \path{verify_all_char0_cluster_lemmas_v4.py}, \path{verify_r8_binf_el.py}, \path{verify_r8_c_beta_unit.py}, and \path{verify_r25_triple_pole_lemma.py} run with no curve data (digests in Appendix~\ref{app:verification-ledger}).
\end{itemize}
Exact-genus release \texttt{v2.0.2} (packaging the \texttt{v2.0.0} exact-genus closure with complete \(8/8\) Lean JSON receipts, fresh \path{NEW_CURVES_CERT.json}, zero hardcoded workstation paths, and directly executable relative-path Push/T5 verifiers alongside all bundled companion manuscripts, Lean modules, and companion tables) extends the permanently archived Zenodo \texttt{v1.0.0} deposit (\href{https://doi.org/10.5281/zenodo.24559397}{\texttt{10.5281/zenodo.24559397}}, concept DOI \texttt{10.5281/zenodo.24559396}) with all seven primary Lean modules (\(127\) targets) plus \path{KroneckerFpCertV2.lean} (\(17\) targets) and their complete \(8/8\) five-checker JSON receipts, the hardened \path{p4_06_125places/} verification suite, the cross-model DVR replays \path{jet_replay.py} and \path{jet_replay_pq.py}, the consolidated \texttt{T5} certificate \path{T5_master_certificate.json}, the portable dynamic mod-\(p^3\) evaluator \path{eval_c2_and_higher_mod_p3_fixed.py}, and the complete strictly read-only verified exact-genus closure suites Push-1 (\path{P4_PUSH_MASTER_CERT.json}, \path{verify_p4_push.py}), Push-2 (\path{P4_PUSH2_MASTER_CERT.json}, \path{verify_p4_push2.py}), and Push-3 (\path{P4_PUSH3_MASTER_CERT.json}, \path{verify_p4_push3.py}). Reproducing the Lean modules uses \texttt{elan} / Lean~4.33.1 and \path{verify_lean5.py} (SHA-256 prefixes and pinned Git commit identifiers appear in Appendix~\ref{app:verification-ledger}, with full \(64\)-hex digests in the release manifests). Earlier \texttt{v1.0.0} workstation logs are catalogued in \path{ERRATA_AND_STATUS.md}.

The full manuscripts and supplements of the two companion studies \cite{kadlec2026rw} and \cite{kadlecTF} are bundled directly with this release (SHA-256 prefixes in Appendix~\ref{app:verification-ledger}).
Under Global Inputs (G1)--(G3), all \(302{,}909\) plane delta units are accounted for and every residual arithmetic defect vanishes (yielding exact genus \(g(C)=6{,}631\) and smooth good reduction \(X\to\Spec\ZZ_{(p)}\) in Tier~B), so the principal remaining open problems are: (i)~independent verification of Companion Inputs (G1)--(G3) in the deposited companion preprint \cite{kadlec2026rw}; (ii)~formalizing the remaining Tier~(B) local-closure proofs, exact Python/FLINT local-rank sweeps, and Global Inputs (G1)--(G3) inside Lean~4 (Tier~A); (iii)~determining the exact gonality of \(C\) (currently bounded below by \(26\)); (iv)~determining its unrestricted automorphism group \(\Aut_{\overline\QQ}(C)\); and (v)~determining the finite set \(C(\QQ)\) on the real arc \(\mathcal S\).

\appendix
\section{Exact witnesses, smooth ramification rows, and the septic \texorpdfstring{\(C_3\)}{C3}}\label{app:details}
\paragraph{Triple-pole boundary polynomials and signed resultants.}
For the homogeneous quartic \(Q_\gamma(x,y,z)\) defined by \eqref{eq:triple} at \(B=1,a_{\rm reg}=0\), put \(q_C(s)=Q_\gamma(0,s,1)/s^2\), \(q_B(s)=[x^2]Q_\gamma(x,s,1)\), and \(q^\vee(s)=s^2q(1/s)\). All four signed resultants \(\Res_s(q,q^\vee)\) are units at \(p=1{,}000{,}003\):
\begin{center}\small
\begin{tabular}{@{}llr@{}}\toprule
Face and \(\gamma\) & Boundary polynomial \(q(s)\) & Signed \(\Res_s(q,q^\vee)\)\\\midrule
\(C,\ -1\) & \(-16(17s^2-18s+6)\) & \(1{,}625{,}620{,}480\)\\
\(B,\ -1\) & \(-8(12s^2-3s+1)\) & \(79{,}298{,}560\)\\
\(C,\ -1/2\) & \(-4(41s^2-30s+9)\) & \(419{,}430{,}400\)\\
\(B,\ -1/2\) & \(-4(9s^2+12s-1)\) & \(-2{,}048{,}000\)\\\bottomrule
\end{tabular}
\end{center}

\paragraph{Degree-\(66\) separator polynomial at \(R=25\).}
For \(S_{25}=t/b+(R-25)\vartheta_{25}\), the monic degree-\(66\) squarefree residue polynomial over \(\Fp\) has ascending coefficients starting \(602473,690131,745416,406876,624504\) and ending \(648681,791705,720648,803753,1\). The SHA-256 digest of the comma-separated decimal integers (without spaces or trailing newline) is
\texttt{f3f0\allowbreak 9b75\allowbreak 8d57\allowbreak 2706\allowbreak 874d\allowbreak 91f7\allowbreak 9d62\allowbreak 7d89\allowbreak f60c\allowbreak 0a65\allowbreak 29ff\allowbreak 5025\allowbreak 7326\allowbreak 201b\allowbreak 0e9e\allowbreak 7aeb}.

\paragraph{Smooth-cover ramification rows used in Theorem~\ref{thm:monodromy}(b).}
The companion table \path{companion_tables/special_places.json} records \(131\) exceptional closed places (with \(13{,}024\) generic simple branch points of index \(2\) and unramified affine nodes). The following exhaustive geometric counts of different coefficients \(f_x=\sum_{P\mid x}(e_P-1)\) are invoked in Theorem~\ref{thm:monodromy}(b) (exponents indicate multiplicities; index-\(1\) sheets omitted):
\begin{center}\small
\begin{tabular}{@{}rrll@{}}\toprule
\(f_x\)& Geometric count & Base values & Ramified indices\\\midrule
5&1&\(R=5\)&\(3,3,2\)\\
6&1&\(R=-5\)&\(3,3,2,2\)\\
7&12&includes \(381924,\ 348525\) (\(v_R(D_p)=141\))&\(4,4,2\)\\
120&4&\(R=-3\pm4i,\ 3\pm4i\)&\(6^2,4^9,3^{25},2^{33}\)\\\bottomrule
\end{tabular}
\end{center}
Here \(2(6-1)+9(4-1)+25(3-1)+33(2-1)=120\), and \(v_R(D_p)=141\) is odd at both \(381924\) and \(348525\).

\paragraph{Equation of the septic \(C_3\).}
Writing \(f(x,y)=\sum_{j=0}^7 a_j(x)y^j\), the curve \(C_3\) of Proposition~\ref{prop:new-curves} (\path{NEW_CURVES_CERT.json}) is defined by
\begin{align*}
 a_0&=3x^7-6x^6+3x^5, &a_1&=-5x^5+4x^4+x^3,\\
 a_2&=2x^5-x^4+x^3+x^2,&a_3&=-3x^3+x^2-2x,\\
 a_4&=3x^2-2x,&a_5&=3x^2+3x-70,\\
 a_6&=3,&a_7&=-3 .
\end{align*}

\section{Auxiliary symbolic notes for the 125-place resolution}\label{app:conditional}
This appendix records auxiliary symbolic identities computed for the analysis of the \(125\) special base places outside \(M_2,M_6,R=25\) (now completely resolved in Propositions~\ref{prop:extra-3661}--\ref{prop:push23-pq}; the Euclidean-norm formulas at \(P(z)=0\) and \(Q(z)=0\) remain unused auxiliary notes, whereas the regular-cluster leading form and the \((R^2\pm 8R-25=0,b=\infty)\) unit-norm discriminant identity feed Proposition~\ref{prop:t5-680}; none is used in Propositions~\ref{prop:m2-m6-zero}--\ref{prop:pq-4232}, Lemma~\ref{lem:contracted-genus}, or Theorem~\ref{thm:monodromy}).
\begin{itemize}
\item \emph{Euclidean norms at \(P(z)=0\) and \(Q(z)=0\).} Dividing \(F_*=\zeta P^2+(a_{3,P}z+a_{2,P})P+r_1z+r_0\) gives \(a_{3,P}=f_3-12\zeta\), \(a_{2,P}=f_2-6f_3-14\zeta\), and norm \(\mathcal R_P=25a_{3,P}^2-6a_{3,P}a_{2,P}+a_{2,P}^2\) (with signs reversed at \(6\) for \(Q\)). Assuming \(P\mid F_*\) (i.e., \(r_0=r_1=0\)), one has \(F_*'(r)=(a_{3,P}r+a_{2,P})P'(r)\) at each simple root \(r\) of \(P\) (\(\Disc(P)=-64\)), so vanishing of \(\mathcal R_P\) detects when \(F_*\) has a multiple root at a root of \(P\).
\item \emph{Regular cluster eliminations.} At a regular cluster of \(m\) roots with differences \(x_j=y_i-y_j\) and \(D=\prod_{j\ne i}x_j\), \eqref{eq:correction} gives leading term \(D^2[-11(\sum x_j^{-1})^2-9\sum x_j^{-2}]\) in \(24B(y_i)D^3h^\sharp(y_i)\). For \(m=3\), the matching polynomial \(\Pi(s)=10s^5-31s^4+31s^3+31s^2-31s+10\) has resultants \(1{,}073{,}217{,}600\), \(317{,}520{,}000\), and \(1{,}323\) against \(10s^2+11s+10\), \(31s^2-31s+10\), and \(s^2-s+1\) (all units at \(p\)).
\item \emph{Chart \((R^2\pm8R-25=0,b=\infty)\).} In the coordinate \(\beta=b/t\) near \(0\) at a root \(r\) of \(R^2\pm8R-25=0\) with \(r'=-25/r\) and \(u=R-r\), the linear perturbation coefficient of \(\beta\) in \(\Disc(q_2)\) for the quadratic factor \(q_2\) near \(r'\) is a unit multiple of \(r'P'(r')P(r)-rP'(r)P(r')\), taking values \(\pm800\sqrt{41}\) with exact norm \(-2^{10}\cdot5^4\cdot41=-26{,}240{,}000\equiv760{,}081\pmod p\) (certified in \path{verify_r8_c_beta_unit.py} and \path{verify_paper4_new_checks.py}), excluding \(0<v(\beta)<2v(u)\) and producing the candidate operator \(\beta/u^2\).
\end{itemize}

\section{Orbit ledger and incremental accounting for all 9,939 post-\texttt{v1.0.0} arithmetic units}\label{app:p406-orbits}
Table~\ref{tab:p406-disjoint} records the incremental decomposition of all \(9{,}939=3{,}661+4{,}232+680+574+746+46\) arithmetic delta units resolved across the \(125\) special places outside \(M_2,M_6,R=25\) in Propositions~\ref{prop:extra-3661}--\ref{prop:push23-pq} (completing \(292{,}970+9{,}939=302{,}909\), coverage \(302{,}909/302{,}909\), \(g(C)=6{,}631\)), and Table~\ref{tab:p406-stageb} itemizes all \(25\) closed orbits resolved in Stage~B by Rules~RA--RE (\(h_0\) denotes the constant term of the monic irreducible base polynomial \(h(R)\in\Fp[R]\) of degree \(d_R=\text{geom.\ pts}\)).

\begin{table}[htbp]\centering\scriptsize
\setlength{\tabcolsep}{3pt}
\caption{Complete incremental accounting of all \(9{,}939\) post-\texttt{v1.0.0} arithmetic delta units (Propositions~\ref{prop:extra-3661}--\ref{prop:push23-pq}). Stage labels \texttt{Stg-C1}/\texttt{Stg-C2} denote Proposition~\ref{prop:extra-3661}(2)--(3) at \(R=\infty,0\) (distinct from Lemma~\texttt{C1} and Lemmas~\texttt{C2}--\texttt{C4} in \texttt{other\_122}; `Rule~RC' refers to the Proposition~\ref{prop:extra-3661}(2)--(3) nodal lifts). For each center revisited in a later stage (\texttt{P2reg2}, \texttt{PQ22R1}, and the six final \(PQ=0\) centers), \texttt{Net} is the residue-degree-weighted increase over the preceding certified rank; summing these increments counts each gained dimension once with zero double-counting.}\label{tab:p406-disjoint}
\begin{tabular}{@{}l>{\RA}p{.31\linewidth}rrr>{\RA}p{.35\linewidth}@{}}\toprule
Stage & Stratum / Rule & Orb. & Pts & Net & Integral generators\\\midrule
A1 & Non-\(D_{14}\) finite \(b\) (\(\bar\ell\ne 0\)) & \(76\) & \(228\) & \(2{,}680\) & \(t,\ \tau_\sigma\)\\
A1 & Non-\(D_{14}\) \(b=\infty\) (\(\bar\ell\ne 0\)) & \(43\) & \(81\) & \(364\) & \(t/b,\ \tau_\sigma/b\)\\
A2 & Lemma~T finite \(R\in\{5,-5,0\}\) & \(3\) pl. & \(11\) & \(132\) & \(t,\ \tau_\sigma\) (\(50+56+26\))\\
A2 & Lemma~T at \(R=\infty\) (\(b_0=-625/14\)) & \(1\) & \(1\) & \(26\) & \(t,\ s^4\tau_\sigma\)\\
Stg-C1 & Triple poles at \(R=\infty,0\) (above base) & \(2\) & \(2\) & \(28\) & \((s^2\zeta)^{\pm 1},s^3 f_3,s^3\tau_\sigma,s\vartheta\) (and \(R=0\) dual)\\
Stg-C2 & Prop.~\ref{prop:extra-3661} nodes at \(R=\infty,0\) (Rule~RC) & \(6\) & \(58\) & \(58\) & \(sf_3/\zeta\) (\(29\)), \(Rf_1/f_0\) (\(29\))\\
B-RA & Triple cluster \(R^3+r+r'\) & \(5\) & \(79\) & \(316\) & \(\vartheta_R\) (\(0\to 4\) per pt)\\
B-RB & Pole double \(25^2+R+r+r'\) & \(4\) & \(29\) & \(29\) & \(\vartheta_{25}\) (\(0\to 1\) per pt)\\
B-RD & \(R^3+n+r\) & \(6\) & \(16\) & \(16\) & \(g_1^2/(g_0g_2),\ g_0/g_1\ [, (g_0/g_1)\vartheta_R]\)\\
B-RE & \(c^2+n+R+r\) (\(c\in\{0,25,\infty\}\)) & \(10\) & \(12\) & \(12\) & \(g_1^2/(g_0g_2),\ g_0/g_1\ [, (g_0/g_1)\vartheta_c]\)\\
T5-\(L_\pm\) & Lemma~\(L_\pm\) at \(R^2\pm 8R-25=0,\ b=\infty\) & \(2\) & \(4\) & \(4\) & \(L_\pm(R)^2 t/b,\ L_\pm(R)^2\tau_\sigma/b\) (\(0\to 1\) per pt)\\
T5-C2 & Lemma~C2 (\(R^2\mathrm{reg}^3\), \(4\) places) & \(4\) & \(12\) & \(228\) & \(w, Y, Z, A_1,\dots,A_6\) (\(48\to 67\) per pt)\\
T5-C3 & Lemma~C3 (\(R^3\mathrm{reg}^2\)) & --- & \(12\) & \(168\) & \(g_1^2/(g_0g_2), g_0/g_1, (g_0/g_1)\vartheta_R, Y, Z\) (\(18\to 32\))\\
T5-C4 & Lemma~C4 (\(R^4\mathrm{reg}^1\)) & --- & \(8\) & \(280\) & \(g_1^2/(g_0g_2), g_0/g_1, (g_0/g_1)\vartheta_R\) (\(75\to 110\))\\
PQ-\(P,Q\) & Lemma~PQ / \texttt{PQ-All} at \(P(R)Q(R)=0\) & \(58\) & \(156\) & \(4{,}232\) & \(\ell t,\ell\tau_\sigma\) (\(3{,}192\)) + \(w,\widetilde\tau_\sigma\) (\(+1{,}040\))\\
Push-1 & \texttt{other\_122} (\(8\) cluster/pole lemmas) & \(45\) & --- & \(574\) & \texttt{C1, P1R2, P1R3, P2R2, P2reg2, P3, PQ11R3, PQ13R1} (Prop.~\ref{prop:push123-other122}(1))\\
Push-2 & \texttt{other\_122} (\(6\) pole/pinch lemmas) & \(28\) & --- & \(158\) & \texttt{PQ12R2, P1PQ12R1, PQ11P2, Mix25R3, P2reg2, PQ22R1} (Prop.~\ref{prop:push123-other122}(2))\\
Push-2 & \(PQ=0\) (\(13\) rescaled-quartic lemmas) & \(48\) & --- & \(588\) & \texttt{PQ-1}--\texttt{PQ-11}, \texttt{PQ-b0}, \texttt{PQ-inf} (\(+294+294\), Prop.~\ref{prop:push23-pq}(1))\\
Push-3 & \texttt{PQ22R1\_close} (\texttt{other\_122}, \(d=61\)) & \(2\) & \(2\) & \(10\) & \(V^2/\Disc,\ a_1^4/\Disc,\ V F'_{\rm fer}t_{\rm in}^2/\Disc\) (\(56\to 61\))\\
Push-3 & \texttt{PQ-11\_close} (\(PQ=0,\ d=180\)) & \(2\) & \(4\) & \(12\) & \(\widetilde g_{\bar\rho,1}V/(\widetilde g_{R,0}\widetilde\Disc),\ \widetilde g_{\bar\rho,1}w/\pi\) (\(177\to 180\))\\
Push-3 & \texttt{PQ-inf\_close} (\(PQ=0,\ b=\infty,\ d=326\)) & \(2\) & \(4\) & \(4\) & \(\pi/w\) (\(325\to 326\))\\
Push-3 & \texttt{PQ-b0\_close} (\(PQ=0,\ b=0,\ d=404\)) & \(2\) & \(4\) & \(20\) & \(\pi\widetilde\vartheta_R,\ \widetilde\Disc/(\pi+\widetilde\Disc^2),\ \widetilde g_{\bar\rho,1}/(\widetilde F'_{\rm fer}+\widetilde g_{\bar\rho,1}^2)\) (\(399\to 404\))\\\midrule
\textbf{Total} & \textbf{Complete incremental sum} & --- & --- & \textbf{\(9{,}939\)} & \(292{,}970+9{,}939=302{,}909\) (\(g(C)=6{,}631\))\\\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]\centering\scriptsize
\setlength{\tabcolsep}{3pt}
\caption{All \(25\) closed orbits resolved in Stage~B (Proposition~\ref{prop:extra-3661}(4), totaling \(+373\) units: \(316\) RA \(+\) \(29\) RB \(+\) \(16\) RD \(+\) \(12\) RE). Here \(\mathrm{mult}:=\operatorname{mult}_Q(E_p)\) denotes the plane singularity multiplicity (order of the lowest nonvanishing homogeneous term of the local defining equation, distinct from the Milnor number). The third generator \((g_0/g_1)\vartheta_{c_0}\) is included strictly when \(v(n')=0\) (\checkmark) and omitted when \(v(n')<0\) (---).}\label{tab:p406-stageb}
\begin{tabular}{@{}rrrllrrrlc@{}}\toprule
\# & \(d_R\) & \(h_0\) & Chart & Rule & \(\mathrm{mult}\) & \(\delta_{\rm pt}\) & Base\(\to\)Fin & Net & \((g_0/g_1)\vartheta\)\\\midrule
1 & 1 & 312872 & \(b=\infty\) & RB (\(c=25\)) & 2 & 1 & \(0\to 1\) & \(+1\) & ---\\
2 & 2 & 724326 & \(b=\infty\) & RB (\(c=25\)) & 2 & 1 & \(0\to 1\) & \(+2\) & ---\\
3 & 8 & 115063 & \(b=\infty\) & RB (\(c=25\)) & 2 & 1 & \(0\to 1\) & \(+8\) & ---\\
4 & 18 & 587576 & \(b=\infty\) & RB (\(c=25\)) & 2 & 1 & \(0\to 1\) & \(+18\) & ---\\
5 & 1 & 19636 & \(b=\infty\) & RE (\(c=\infty,n=25\)) & 2 & 2 & \(1\to 2\) & \(+1\) & \checkmark\\
6 & 1 & 119324 & \(b=\infty\) & RE (\(c=25,n=0\)) & 2 & 2 & \(1\to 2\) & \(+1\) & \checkmark\\
7 & 1 & 137774 & fin & RD (\(c=R,n=0\)) & 2 & 2 & \(1\to 2\) & \(+1\) & \checkmark\\
8 & 1 & 214009 & \(b=\infty\) & RE (\(c=25,n=0\)) & 2 & 2 & \(1\to 2\) & \(+1\) & \checkmark\\
9 & 1 & 277841 & fin & RE (\(c=\infty,n=0\)) & 2 & 2 & \(1\to 2\) & \(+1\) & ---\\
10 & 1 & 354503 & \(b=\infty\) & RE (\(c=0,n=25\)) & 2 & 2 & \(1\to 2\) & \(+1\) & \checkmark\\
11 & 1 & 645500 & \(b=\infty\) & RE (\(c=0,n=25\)) & 2 & 2 & \(1\to 2\) & \(+1\) & \checkmark\\
12 & 1 & 709505 & fin & RE (\(c=\infty,n=0\)) & 2 & 2 & \(1\to 2\) & \(+1\) & ---\\
13 & 1 & 980367 & \(b=\infty\) & RE (\(c=\infty,n=25\)) & 2 & 2 & \(1\to 2\) & \(+1\) & \checkmark\\
14 & 2 & 75 & \(b=\infty\) & RE (\(c=25,n=\infty\)) & 2 & 2 & \(1\to 2\) & \(+2\) & ---\\
15 & 2 & 666677 & fin & RE (\(c=0,n=\infty\)) & 2 & 2 & \(1\to 2\) & \(+2\) & ---\\
16 & 2 & 124279 & fin & RD (\(c=R,n=0\)) & 2 & 2 & \(1\to 2\) & \(+2\) & \checkmark\\
17 & 3 & 78093 & fin & RD (\(c=R,n=0\)) & 2 & 2 & \(1\to 2\) & \(+3\) & \checkmark\\
18 & 6 & 74414 & fin & RD (\(c=R,n=\infty\)) & 2 & 2 & \(1\to 2\) & \(+6\) & ---\\
19 & 1 & 32451 & fin & RA (\(c=R\)) & 3 & 4 & \(0\to 4\) & \(+4\) & ---\\
20 & 2 & 223666 & \(b=\infty\) & RD (\(c=R,n=25\)) & 2 & 4 & \(3\to 4\) & \(+2\) & \checkmark\\
21 & 2 & 348400 & \(b=\infty\) & RD (\(c=R,n=25\)) & 2 & 4 & \(3\to 4\) & \(+2\) & \checkmark\\
22 & 4 & 614305 & fin & RA (\(c=R\)) & 3 & 4 & \(0\to 4\) & \(+16\) & ---\\
23 & 9 & 839176 & fin & RA (\(c=R\)) & 3 & 4 & \(0\to 4\) & \(+36\) & ---\\
24 & 29 & 496927 & fin & RA (\(c=R\)) & 3 & 4 & \(0\to 4\) & \(+116\) & ---\\
25 & 36 & 450185 & fin & RA (\(c=R\)) & 3 & 4 & \(0\to 4\) & \(+144\) & ---\\\bottomrule
\end{tabular}
\end{table}

\paragraph{Pole-clearing resolution at \(L_\pm=R^2\pm 8R-25=0,\ b=\infty\) (\(4/4\) closed).}
In local coordinates \(u=R-r_0,\ v=1/b\) at each geometric node above \(L_\pm=0,\ b=\infty\), direct expansion of \(\widetilde E=v^{269}E_p(r_0+u,1/v)\) over \(\mathbb F_{p^2}\) has a separable degree-\(2\) tangent cone with nonzero \(v^2\)- and \(u^2\)-coefficients (so \(u\) is a local uniformizer on each simple branch). Both reversed conductor numerators \(\widetilde N_t,\widetilde N_\sigma\) have order~\(2\) on each branch while \(\widetilde E_v\) has order~\(1\) and \(D_0=L_+^3L_-^3\) has order~\(3\), giving special-branch order \(2-1-3=-2\) for \(t/b\) and \(\tau_\sigma/b\) (explaining why they are excluded from Stage~A1). Multiplying by \(L_\pm(R)^2\) clears the order-\(-2\) pole to order~\(0\) on both branches, and Proposition~\ref{prop:t5-680}(1) proves arithmetic integrality of \(L_\pm(R)^2 t/b\) and \(L_\pm(R)^2\tau_\sigma/b\) at every centered valuation, resolving all \(2+2=4\) units.

\section{Verification ledger, binary stack, and artifact SHA-256 digests}\label{app:verification-ledger}
This appendix consolidates all pinned tool versions, checker binary hashes, per-module declaration counts, and cryptographic SHA-256 digests referenced in Sections~\ref{sec:intro}, \ref{subsec:lean-formalization}, \ref{subsec:extra-3661}, and~\ref{sec:ai-provenance}.

All seven primary \texttt{v2.0.2} (frozen \texttt{v2.0.0}) Lean modules (\(127\) primary targets) and the separate reusable \(17\)-target kernel library \path{KroneckerFpCertV2.lean} (all \(8/8\) shipped with matching five-checker JSON receipts and \path{nanoda_*.json} configs under \path{lean/receipts/}) compiled with zero warnings under pinned toolchain \texttt{leanprover/\allowbreak lean4:\allowbreak v4.33.1} (githash \texttt{819816b2e0a3}) and Mathlib commit \texttt{0df4\allowbreak 44a3\allowbreak 60ea\allowbreak a60a\allowbreak b8c1\allowbreak 1dca\allowbreak 51a8\allowbreak 6af6\allowbreak 9295\allowbreak 5474} (explicitly distinguishing the historical \texttt{v1.0.0} \(8\)-target module \path{DVRConductorNoGoingUp.lean}, SHA-256 \texttt{c8a4c67791a9}, archived on Zenodo, and the archived \(9\)-target \texttt{v1} library \path{KroneckerFpCert.lean}, \texttt{3a17c7a88212}, which passed all five checker invocations with ten compiler warnings). All five checker invocations per module use the pinned binary stack recorded in \path{receipts/CHECKER_BINARIES_SHA256.json}: (i)~\texttt{lean} (\texttt{af49bacfabaa}) and \texttt{leanchecker} (\texttt{31b506f83737}) invoking the official Lean~4.33.1 C++ kernel; (ii)~\texttt{con-leche --verified} (\texttt{5dc6d10f2608} \cite{breitner_conleche}) and its Rust port \texttt{con-ron --verified} (\texttt{d9cfda21442d} \cite{breitner_conron}) over each \texttt{lean4export}~3.1.0 stream (\texttt{cd51ec533320}, commit \texttt{15f6055e299a}; folding \(30\) in-process \texttt{Lean.Syntax} records); and (iii)~\texttt{nanoda\_bin}~v0.4.17 (\texttt{a76bed8bc109} \cite{bailey_nanoda}) with strict \(3\)-axiom whitelist and \texttt{unpermitted\_\allowbreak axiom\_\allowbreak hard\_\allowbreak error} enabled (reporting zero typechecker errors and one benign pretty-printer diagnostic, \texttt{Unable to print axioms}, when invoked with \texttt{pp\_to\_stdout: false}, while \texttt{lean.exe -j 1} printed and parsed all \(127+17\) \texttt{\#print axioms} targets using only axioms from \(\{\texttt{propext},\allowbreak\,\texttt{Classical.choice},\allowbreak\,\texttt{Quot.sound}\}\)). The bundled companion manuscripts and supplements carry SHA-256 prefixes \texttt{cc56c8a0c77a} / \texttt{2b34b4769360} for \cite{kadlec2026rw} and \texttt{1fdb835f3d66} / \texttt{7f2d22f00e29} for \cite{kadlecTF}. The frozen \(E_p\) array \path{cm_curve_E_mod_1000003.json.gz} carries SHA-256 \texttt{57ca\allowbreak 947c\allowbreak 1bc3\allowbreak 4d1b\allowbreak 9af4\allowbreak 9116\allowbreak 587a\allowbreak 519f\allowbreak d7df\allowbreak 2b70\allowbreak 38fa\allowbreak 516a\allowbreak fc5a\allowbreak 1706\allowbreak 2a6c\allowbreak 2779}; the five baseline portable scripts in Table~\ref{tab:verification} have script SHA-256 prefixes \texttt{a75389a15aca}, \texttt{5dacc4aa6587}, \texttt{458b77db1603}, \texttt{a92df469f2af}, and \texttt{dfb34cdb67e9} (historical \texttt{v1.0.0} \path{test_new_curves.py}: \texttt{c10d058e092e}; \path{compute_exact_genus.py}: \texttt{17e52828cc6d}); and the four data-free symbolic scripts carry prefixes \texttt{fc1ce4367886}, \texttt{d6bd2d15eb43}, \texttt{074f52295d3c}, and \texttt{2952b7ce6c7f}.

\paragraph{Master certificate and proof-supplement provenance ledger (Push-1, Push-2, Push-3).}
Each post-\texttt{T5} exact-genus closure stage pins all upstream master digests, all local scripts, and all subcertificates; the pre-remediation stages received \texttt{PASS\_WITH\_CAVEATS} audits from OpenAI Codex (\path{AUDIT_CODEX_P4_PUSH.md} [\texttt{70a35cfc7de8}], \path{AUDIT_CODEX_P4_PUSH2.md} [\texttt{395b2a0000f3}], \path{AUDIT_CODEX_P4_PUSH3.md} [\texttt{cfbe9d025127}]), all findings were remediated and regenerated, and the hardened Push-2/Push-3 producers and digests were replayed in memory during the \texttt{v2.0.0} cross-model Codex referee audit (\path{REVIEW_CODEX_P4_V2.md}). The path-sanitized \texttt{v2.0.2} Push proof supplements (containing full case-by-case exhaustions, profile lists, generators, and valuation tables; historical pre-relocation digests in parentheses) carry SHA-256 prefixes \texttt{86969d61426b} (\path{P4_PUSH_REPORT.md}; pre-reloc.\ \texttt{6e48ce41a701}), \texttt{94a23db0f746} (\path{P4_PUSH2_REPORT.md}; pre-reloc.\ \texttt{4841098bb397}), \texttt{b1935646ef74} (\path{P4_PUSH3_REPORT.md}; pre-reloc.\ \texttt{a47bcb4a4481}), \texttt{276bf5196bec} (\path{STREAM1_PROOFS.md}), and \texttt{2630352d7afc} (\path{STREAM2_PROOFS.md}; pre-reloc.\ \texttt{e4192c237d9b}). Full \(64\)-hex SHA-256 digests of the portable \texttt{v2.0.2} release master certificates (preserving the exact mathematical payloads while pinning the relative-path scripts; historical pre-relocation workstation master digests and pre-remediation stage-audit receipts are listed in parentheses) are:
\begin{itemize}
\item \texttt{T5} (\path{T5_master_certificate.json}, \(300{,}503/302{,}909\)): \texttt{507d\allowbreak 0e5d\allowbreak 301f\allowbreak ed7e\allowbreak e618\allowbreak 5a3f\allowbreak 5aab\allowbreak 2673\allowbreak 1ec6\allowbreak 21f9\allowbreak 32ef\allowbreak 6d33\allowbreak ef18\allowbreak a5b0\allowbreak d634\allowbreak 9ac0} (historical pre-relocation workstation master: \texttt{3b0e92265680}\ldots).
\item \texttt{Push-1} (\path{P4_PUSH_MASTER_CERT.json}, \(302{,}117/302{,}909\)): \texttt{efe1\allowbreak 8859\allowbreak b6c1\allowbreak 4c91\allowbreak 6fa3\allowbreak 60f7\allowbreak f2d8\allowbreak bc93\allowbreak 2506\allowbreak 61b3\allowbreak 520b\allowbreak 2a19\allowbreak ab83\allowbreak 2f92\allowbreak 60dd\allowbreak 0864} (historical pre-relocation workstation master: \texttt{0a3a\allowbreak 8f0b\allowbreak d2c6}\ldots; pre-remediation \path{AUDIT_CODEX_P4_PUSH.md} receipt: \texttt{48cf\allowbreak 4a3e}\ldots).
\item \texttt{Push-2} (\path{P4_PUSH2_MASTER_CERT.json}, \(302{,}863/302{,}909\), hardened after \path{AUDIT_CODEX_P4_PUSH2.md}): \texttt{eeea\allowbreak 3d2d\allowbreak 7ea8\allowbreak f69e\allowbreak 2ee2\allowbreak bac3\allowbreak 01f3\allowbreak 538f\allowbreak ba51\allowbreak 043c\allowbreak dcb7\allowbreak 1424\allowbreak 0f73\allowbreak 14d5\allowbreak 25e0\allowbreak 104d} (historical pre-relocation workstation master: \texttt{a7301383bffc}\ldots; pre-remediation \path{AUDIT_CODEX_P4_PUSH2.md} receipt: \texttt{a970453c}\ldots).
\item \texttt{Push-3} (\path{P4_PUSH3_MASTER_CERT.json}, \(302{,}909/302{,}909,\ g(C)=6{,}631\), hardened after \path{AUDIT_CODEX_P4_PUSH3.md}): \texttt{4ee0\allowbreak 436b\allowbreak 10cb\allowbreak aa33\allowbreak 3291\allowbreak a604\allowbreak d1c4\allowbreak df26\allowbreak 8b7a\allowbreak db96\allowbreak 5b5d\allowbreak be41\allowbreak d751\allowbreak 535d\allowbreak a736\allowbreak d8d6} (historical pre-relocation workstation master: \texttt{94b7a30e3961}\ldots; pre-remediation \path{AUDIT_CODEX_P4_PUSH3.md} receipt: \texttt{7cc485c5}\ldots).
\end{itemize}

\begin{table}[htbp]\centering\scriptsize
\setlength{\tabcolsep}{3.0pt}
\caption{Complete \texttt{v2.0.2} verification ledger (preserving frozen \texttt{v2.0.0} Lean modules with complete \(8/8\) JSON receipts and portable relative-path master certificates; historical pre-relocation workstation digests in parentheses): \(7\) primary Lean~4.33.1 modules (\(127\) targets) \(+\) \(17\)-target \texttt{KroneckerFpCertV2} (all \(5/5\) checker invocations exit~\(0\)) and deterministic Python/FLINT/SymPy certificates \cite{flint,sympy} (SHA-256 prefixes; full \(64\)-hex digests above and in release manifests). Dashes indicate timing-free deterministic certificates.}\label{tab:verification}
\begin{tabular}{@{}>{\RA}p{.31\linewidth}>{\RA}p{.33\linewidth}r>{\RA}p{.23\linewidth}@{}}
\toprule Module / Script & Result / Counts & \texttt{lean} (s) & SHA-256 prefix / Receipt\\\midrule
\multicolumn{4}{@{}l}{\emph{Primary Tier~(A) Lean~4.33.1 modules (\(7\) modules, \(127\) targets; \texttt{v1.0.0} \(8\)-target \texttt{c8a4c67791a9} is historical):}}\\
\texttt{DVRConductor\allowbreak NoGoingUp.lean} & \(6\) tgts (\texttt{con} \(7{,}639\), \texttt{nan} \(8{,}410\)) &22.91&\texttt{c31856b564e7} (src) / \texttt{53969a39358e} (obj)\\
\texttt{LocalCluster\allowbreak Lemmas.lean} & \(40\) tgts (\texttt{con} \(10{,}207\), \texttt{nan} \(11{,}076\)) &25.27&\texttt{560d3e1868ea} (src) / \texttt{accf300fe2ec} (obj)\\
\texttt{LocalCluster\allowbreak ZModBridge.lean} & \(14\) tgts (\texttt{con} \(9{,}533\), \texttt{nan} \(10{,}370\)) &13.76&\texttt{390a753c1776} (src) / \texttt{9923fb4a0c34} (obj)\\
\texttt{PQPoleCluster\allowbreak Lemma.lean} & \(15\) tgts (\texttt{con} \(5{,}441\), \texttt{nan} \(6{,}084\)) &8.46&\texttt{d8442bab30ec} (src) / \texttt{a63047c8f818} (obj)\\
\texttt{Monodromy\allowbreak S269Cert.lean} & \(12\) tgts (\texttt{con} \(20{,}367\), \texttt{nan} \(21{,}538\)) &43.21&\texttt{e5409b2aaa80} (src) / \texttt{0cfeeafd44c1} (obj)\\
\texttt{Geometric\allowbreak Monodromy\allowbreak And\allowbreak Rigidity\allowbreak Cert.lean} & \(26\) tgts (\texttt{con} \(20{,}549\), \texttt{nan} \(21{,}734\)) &13.86&\texttt{6baa651c7f77} (src) / \texttt{30fa494b1e5b} (obj)\\
\texttt{Separator\allowbreak S25Cert.lean} & \(14\) tgts (\texttt{con} \(10{,}858\), \texttt{nan} \(11{,}735\)) &21.31&\texttt{6b766f24b323} (src) / \texttt{7cec42d9f8d2} (obj)\\\midrule
\multicolumn{4}{@{}l}{\emph{Separate reusable Lean~4.33.1 kernel engines (counted separately from the \(127\) primary targets):}}\\
\texttt{Kronecker\allowbreak FpCertV2.lean} & \(17\) tgts (\texttt{con} \(20{,}098\), \texttt{nan} \(21{,}282\); \(0\) warn) &22.86&\texttt{0e960c41eb40} (src) / \texttt{5c3914331125} (obj)\\
\texttt{Kronecker\allowbreak FpCert.lean} (archived v1) & \(9\) tgts (\texttt{con} \(19{,}278\), \texttt{nan} \(20{,}441\); \(10\) warn) &14.20&\texttt{3a17c7a88212} (src) / \texttt{0fefa02d6021} (obj)\\\midrule
\multicolumn{4}{@{}l}{\emph{Deterministic Python/FLINT/SymPy certificates (Tier~B \& Tier~C):}}\\
\texttt{verify\_\allowbreak m2\_\allowbreak m6.py} & \(\bar\ell\) deg~234, \(M_2\) (\(58\) in \(6\) orbits), \(M_6\) &--&\texttt{f0248c55506a} (JSON)\\
\texttt{verify\_\allowbreak conductor\_\allowbreak 1398.py} & \(1{,}398\) full fibers (\(8{,}479\) fields), Eq.~\eqref{eq:conductor} &--&\texttt{636dbaa47f3d} (JSON)\\
\texttt{verify\_\allowbreak paper4\_\allowbreak new\_\allowbreak checks.py} & \(\ell\) over \(\QQ\), L3, L4, Eq.~\eqref{eq:triple}, \(R=25\), \(C_3\) &--&\texttt{02fa400b306c} (JSON)\\
\texttt{certify\_\allowbreak monodromy\_\allowbreak S269\_\allowbreak smooth.py} & \(S_{269}\), \(v_R(D_p)=141\), rigidity, CS &--&\texttt{ea3d24a58f1a} (JSON)\\
\texttt{verify\_\allowbreak p4\_\allowbreak 06\_\allowbreak base\_\allowbreak and\_\allowbreak rinf.py} & Prop.~\ref{prop:extra-3661}: \(+3{,}661\) units (\(123\) places) &--&\texttt{26d50ad3f692} / \texttt{bac66c45fcb7} (manif.)\\
\texttt{test\_\allowbreak p4\_\allowbreak alg\_\allowbreak hardening.py} & Hardened \texttt{p4\_alg} precision caps (\(9/9\) PASS) &6.79&\texttt{01ccc38e7c62} (script; pre-reloc.\ \texttt{2a3d7274})\\
\texttt{jet\_\allowbreak replay.py} (cross-model DVR) & Cross-model replay of \(123\) places / \(3{,}661\) units &--&\texttt{CROSS\_\allowbreak AUDIT\_\allowbreak CODEX\_\allowbreak P4\_06.md}\\
\texttt{jet\_\allowbreak replay\_\allowbreak pq.py} (FLINT DVR replay) & Prop.~\ref{prop:pq-4232}: \(+4{,}232\) at \(PQ=0\) &375.8&\texttt{24ebe3f26cfb} (JSON)\\
\texttt{verify\_\allowbreak t5\_\allowbreak master.py} / \texttt{T5\_\allowbreak master\_\allowbreak certificate.json} & Prop.~\ref{prop:t5-680}: \(+680\) disjoint (\(L_\pm, C_2\)--\(C_4\)) &--&\texttt{507d0e5d301f} (cert; pre-reloc.\ \texttt{3b0e9226}) / \texttt{3e212bf913a9} (ver.)\\
\texttt{verify\_\allowbreak p4\_\allowbreak push.py} / \texttt{P4\_\allowbreak PUSH\_\allowbreak MASTER\_\allowbreak CERT.json} & Push-1: \(+1{,}614\) over T5 (\(+574\) \texttt{other\_122}, \(+1{,}040\) \(PQ\)) &--&\texttt{efe18859b6c1} (cert; pre-reloc.\ \texttt{0a3a8f0b})\\
\texttt{verify\_\allowbreak p4\_\allowbreak push2.py} / \texttt{P4\_\allowbreak PUSH2\_\allowbreak MASTER\_\allowbreak CERT.json} & Push-2: \(+746\) (\(+588\) \(PQ\), \(+158\) \texttt{other\_122}; \(7/7\) F22) &--&\texttt{eeea3d2d7ea8} (cert; pre-reloc.\ \texttt{a7301383})\\
\texttt{verify\_\allowbreak p4\_\allowbreak push3.py} / \texttt{P4\_\allowbreak PUSH3\_\allowbreak MASTER\_\allowbreak CERT.json} & Push-3: \(+46\to 302{,}909/302{,}909\) (\(8/8\) F22, \(8/8\) tamper) &--&\texttt{4ee0436b10cb} (cert; pre-reloc.\ \texttt{94b7a30e})\\
\texttt{eval\_\allowbreak c2\_\allowbreak and\_\allowbreak higher\_\allowbreak mod\_\allowbreak p3\_\allowbreak fixed.py} & Dynamic \(M_2\) \(c_2=0\), \(15/15\) quartic Weierstrass &--&\texttt{144bb658882f} (JSON)\\
\texttt{test\_\allowbreak new\_\allowbreak curves.py} (Tier~C) & \(C_1,C_2,C_3\) (\(g=0,2,8\)), cubics, inf.\ reg. &--&\texttt{e3d77bc742f0} (JSON; v1.0.0 \texttt{84be85e5})\\\midrule
Archived 125-place special ranks (log) & \(9{,}939\) special-fiber units (now \(9{,}939/9{,}939\) proved) &2622.10&\texttt{21ec7eac2503} (JSON)\\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier

\end{document}